\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{setspace}
\usepackage{amsmath}
\usepackage{mathtools}
\usepackage{amsfonts}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage[linesnumbered,ruled,vlined]{algorithm2e}
\usepackage{booktabs}
\usepackage{bm}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage{xcolor}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{float}
\usepackage{flafter}   % a float never appears before the place where it is defined
\usepackage{hyperref}

\DeclareMathOperator{\E}{\mathbb{E}}

\newcommand{\mindisagree}{\textnormal{\textsc{MinDisagree}}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\OPT}{\operatorname{OPT}}

\newcommand{\LPopt}{\OPT_{\mathrm{LP}}}          % optimum of the cluster LP
\newcommand{\gain}{\operatorname{gain}}          % positive minus negative pairs inside a set
\newcommand{\sav}{\Delta}                        % the saving functions and their sums
\newcommand{\X}{\mathsf X}                       % indicator of joining the cluster being built
\newcommand{\Sc}{\mathsf{Sc}}                    % score of a candidate first cluster
\newcommand{\Cr}{\mathsf{Cr}}                    % credit (subtracted at a pivot)
\newcommand{\Db}{\mathsf{Db}}                    % debit (added at a pivot)
\newcommand{\Lag}{\mathsf{Lag}}                  % multiplier term for the signal rates
\newcommand{\bit}{\mathsf{bit}}                  % triangle term for fixed bits and rates
\newcommand{\Bit}{\mathsf{Bit}}                  % its supremum over the rates
\newcommand{\Tri}{\mathsf{Tri}}                  % triangle term of one pivot
\newcommand{\tr}{\operatorname{tr}}              % truncation used in the transfer lemma
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Sym}{\mathfrak S}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\sens}{\operatorname{sens}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\yes}{\textnormal{\textsc{Yes}}}
\newcommand{\no}{\textnormal{\textsc{No}}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\vf}{\mathbf f}                      % certificate vectors
\newcommand{\vg}{\mathbf g}
\newcommand{\vpsi}{\boldsymbol\psi}
\newcommand{\vo}{\mathbf o}                      % unit vector of the Gram matrix
\newcommand{\vp}{\mathbf p}                      % pair vectors of the Gram matrix
\newcommand{\vh}{\mathbf h}                      % centered pair vectors
\newcommand{\ty}{\tilde y}                       % pseudo-marginals of the lifted relaxations
\newcommand{\Tab}{\mathcal T}                    % polytope of size-layered tables

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\hypersetup{pdftitle={Correlation Clustering and the Limits of Linear Programming},
  pdfauthor={David Garc\'ia-Soriano},
  pdfsubject={LP formulation complexity, semidefinite rounding and hardness of approximation for complete correlation clustering},
  colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black}

\title{\bfseries Correlation Clustering and\\the Limits of Linear Programming}

\author{David Garc\'ia-Soriano\\[.3em]
  {\small Universitat Polit\`ecnica de Catalunya, Barcelona, Spain}\\
  {\small\href{mailto:david.garcia.soriano@upc.edu}{david.garcia.soriano@upc.edu}}}

\date{December 25, 2026}

\begin{document}
\pagenumbering{roman}
\maketitle

\begin{abstract}
How far can linear programming go for correlation clustering?
We prove that, for minimizing disagreements on complete graphs, polynomial-size LP formulations certify every approximation factor above $4/3$ and none below it.
In our model, a formulation fixes one feasible region for all instances on $n$ vertices and varies only the objective.
The lower bound allows arbitrary auxiliary variables, assumes no symmetry or uniformity and holds even when the graph of positive pairs has bounded degree.
For every fixed $\varepsilon>0$, we construct an LP with $n^{O(1/\varepsilon^2)}$ inequalities certifying a factor of $4/3+\varepsilon$.

Semidefinite programming does strictly better.
We show that adding a single Gram matrix to our LP certifies a factor of $4/3-10^{-30}$ via deterministic polynomial-time rounding.
This unconditionally separates polynomial-size LP and SDP formulations for correlation clustering.

Both upper bounds rest on one theorem about the cluster LP.
We prove that the approach suggested by Garc\'ia-Soriano and Schohn (\href{https://arxiv.org/abs/2607.27829v3}{arXiv:2607.27829}, Remark~3.1) achieves the optimal factor $4/3$.
Every feasible solution admits a nonempty cluster whose removal costs at most $4/3$ of the LP cost of the pairs it settles.
We can find such a cluster in deterministic polynomial time.
Repeated removal gives a rounding guarantee matching the lower bound of Cao et al.\ (\href{https://doi.org/10.1145/3618260.3649749}{STOC~2024}), establishing an integrality gap of exactly $4/3$.
The proof of the first-cluster theorem is computer-assisted and establishes an additional saving that the SDP rounding exploits.
Azizeddin and Kipouridis (\href{https://arxiv.org/abs/2612.40007v1}{arXiv:2612.40007}) independently determined the gap and gave a randomized $(4/3-10^{-63})$-approximation by different methods.

Assuming the Unique Games Conjecture, we also prove that it is NP-hard to approximate the problem within any factor below
$\frac32\bigl(1-\frac{\arcsin(3/4)}{\pi}\bigr)=1.0950\ldots$, even given optimal primal and dual solutions of the cluster LP.
Cao et al.\ (\href{https://doi.org/10.1145/3618260.3649749}{STOC~2024}) previously established hardness below $24/23\approx1.043$ under randomized reductions.
Neither the hardness result nor the LP lower bound relies on this computer-assisted verification.

\end{abstract}

\medskip
\begingroup
\small
\setlength{\fboxsep}{10pt}
\noindent\colorbox{blue!4!white}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}
\textbf{AI use and verification.}
On December~12,~2026, ChatGPT~6.3 Astra obtained the results reported here.
The investigation was prompted by Remark~3.1 of my joint work with Antoine Schohn~\cite{eff_sep}.
I asked the model whether the best approximation factor achievable by rounding one cluster at a time coincides with the integrality gap of the cluster LP.
\par\smallskip
ChatGPT developed the proposed proofs, wrote the verification code and produced the initial draft.
I used Claude Fable~5.2 to rewrite the manuscript.
I have understood some parts of the manuscript but have not read it in full.
I am sharing it for independent scrutiny.
\end{minipage}}\par
\endgroup
\thispagestyle{empty}

\clearpage
\tableofcontents
\thispagestyle{empty}

\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

Correlation clustering asks for a partition of a set of objects that agrees as much as possible with a list of pairwise similarity judgments.
Its input is a complete graph in which every pair of vertices is labeled \emph{positive} (similar) or \emph{negative} (dissimilar).
Its output is a \emph{clustering}, that is, a partition of the vertex set into any number of clusters.
A pair of vertices is a \emph{disagreement} if it is positive and its endpoints lie in different clusters, or if it is negative and its endpoints lie in the same cluster.
The goal is to minimize the number of disagreements; this is the \mindisagree{} objective introduced by~\citet*{Bansal+04}.
We refer to~\cite{Bonchi+22} for the history and the applications of the problem.

\mindisagree{} is APX-hard~\cite{Charikar+05}, and a long line of work has developed approximation algorithms for it.
After the first constant-factor algorithm of~\citet{Bansal+04}, \citet*{Charikar+05} obtained a $4$-approximation and~\citet*{Ailon+08} a combinatorial $3$-approximation together with an LP-based $2.5$-approximation, later improved to $2.06$ by~\citet*{Chawla+15}.
The last two algorithms round the \emph{metric LP}, which has one variable per pair of vertices and whose value can be a factor $2$ away from the optimum~\cite{Charikar+05}.
This barrier was overcome with stronger linear programs that describe the joint behavior of larger groups of vertices:
\citet*{Cohen-Addad+22} gave a $(1.994+\varepsilon)$-approximation, \citet*{Cohen-Addad+23} improved it to $1.73+\varepsilon$, and~\citet*{Cao+24} introduced the \emph{cluster LP}, defined below, and reached $1.485+\varepsilon$ (see~\cite{Cao+24arXiv} for a clarification of the ratio achieved).
\citet*{eff_sep} improved the approximation factor to $1.3865+\varepsilon$ by rounding the same LP.

How far can one go by designing stronger linear programs?
A lower bound on the integrality gap of a particular LP leaves open the possibility that adding just a few inequalities would improve the approximation factor.
We show that $4/3$ is the threshold for \emph{all} polynomial-size LP formulations in the standard model, even with arbitrary auxiliary variables.
Adding a single positive semidefinite matrix to our linear relaxation suffices to go below $4/3$.

\paragraph{The cluster LP.}
Let $V$ be the vertex set, and let $E^+$ and $E^-$ be the sets of positive and negative pairs.
For a set $S\subseteq V$, let $\cost(S)$ denote the number of negative pairs with both endpoints in $S$ plus \emph{half} the number of positive pairs with exactly one endpoint in $S$.
The number of disagreements of a clustering is the sum of $\cost(S)$ over its clusters $S$: a negative pair inside a cluster is counted once, and a positive pair between two clusters is counted one half by each of them.
The cluster LP has one variable $z_S\ge0$ for every nonempty set $S\subseteq V$, measuring the extent to which $S$ is used as a cluster, and requires that every vertex be covered exactly once:
\begin{equation}\label{eq:cluster-lp-intro}
  \text{minimize}\ \sum_{S\subseteq V}\cost(S)\,z_S
  \qquad\text{subject to}\qquad \sum_{S\ni u}z_S=1\ \ \text{for all }u\in V,\qquad z\ge0 .
\end{equation}
A clustering corresponds to the solution that gives value $1$ to each of its clusters and $0$ to every other set, so the optimum $\LPopt$ of~\eqref{eq:cluster-lp-intro} is at most the minimum number $\OPT$ of disagreements.
The \emph{integrality gap} of the cluster LP is the supremum of the ratio $\OPT/\LPopt$ over all instances with $\LPopt>0$.
Although the cluster LP has exponentially many variables, its fractional optimum can be approximated within a factor $1+\varepsilon$ in polynomial time~\cite{eff_sep}.
Consequently, a polynomial-time algorithm that converts any feasible solution into a clustering of cost at most $\alpha$ times its value gives an $(\alpha+\varepsilon)$-approximation and bounds the integrality gap by~$\alpha$.

\citet{Cao+24} proved that the integrality gap is at least $4/3$ using line graphs of complete graphs.
We obtain a matching upper bound by showing that one can always find a single cluster whose removal costs at most $4/3$ of the LP cost of the pairs it settles.
For the lower bound against arbitrary polynomial-size LPs we use a different family of line graphs.

\paragraph{Concurrent work.}
\citet{AzizeddinKipouridis26} independently proved that the integrality gap of the cluster LP is $4/3$ and gave a randomized $(4/3-10^{-63})$-approximation.
They submitted their preprint to arXiv on December~23, 2026.
Section~\ref{sec:related} compares the two approaches.

\subsection{Our results}\label{sec:results}

\paragraph{Linear programs.}
We use the standard model of linear programming formulations for approximation~\cite{Braun+15,clrs}.
A \emph{linear programming formulation} of \mindisagree{} on $N$ vertices fixes a polyhedron $K$ in a space of arbitrary dimension and a point of $K$ for every clustering of the $N$ vertices.
For each instance $G$, an affine function $f_G$ must give the number of disagreements of each clustering in $G$ when evaluated at its point.
The \emph{size} of the formulation is the number of linear inequalities needed to define $K$. Linear equations are free.
For $\alpha\ge1$, the formulation \emph{certifies factor $\alpha$} if, for every instance $G$, the minimum of $f_G$ over $K$ is at least $\OPT(G)/\alpha$.
Thus the polyhedron is fixed in advance, and only the objective depends on the instance.

\begin{theorem}[Linear programming formulations]\label{thm:lp-intro}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon>0$ and every $N$ there is a linear programming formulation of \mindisagree{} on $N$ vertices of size $N^{O(1/\varepsilon^2)}$ that certifies factor $4/3+\varepsilon$.
\item For every $1\le\alpha<4/3$ and every constant $a$, linear programming formulations with at most $N^a$ inequalities cannot certify factor $\alpha$ for all~$N$.
This remains true if only instances whose graph of positive pairs has maximum degree at most a constant depending on $\alpha$ are considered.
\end{enumerate}
\end{theorem}

The lower bound in part~(b) is unconditional.
It does not assume that the formulation is symmetric under permutations of the vertices, that the formulations for different values of $N$ are related, or that the coefficients have bounded bit length.
The lower bound concerns the guarantee certified by the value of the LP. An algorithm that also inspects the instance may perform better.
The theorem leaves open whether polynomial-size LPs can certify the factor $4/3$ itself.

\paragraph{Semidefinite programming.}
For a suitable fixed choice of $\varepsilon$ in Theorem~\ref{thm:lp-intro}(a), adding a single positive semidefinite matrix to the LP brings the approximation factor below $4/3$.

\begin{theorem}[Below $4/3$]\label{thm:sdp-intro}
There is a deterministic polynomial-time algorithm for \mindisagree{} on complete graphs with approximation factor $4/3-10^{-30}$.
The same guarantee holds relative to the optimum of a polynomial-size SDP whose feasible region depends only on the number of vertices.
\end{theorem}

The linear relaxation describes the clusters of each size through consistent tables for the joint membership of a constant number of vertices.
The Gram matrix has order $1+\binom{N}{2}$, with one vector for each pair of vertices and one reference vector.
By Theorems~\ref{thm:lp-intro}(b) and~\ref{thm:sdp}, adding this one matrix suffices to certify a factor that requires superpolynomially many inequalities in any LP formulation.
This separation holds even when the graph of positive pairs has bounded degree.
The improvement is tiny, and the exponent of the polynomial bounding the running time is an astronomically large constant.

\paragraph{Rounding the cluster LP.}
Both upper bounds use a rounding algorithm whose factor matches the lower bound of~\citet{Cao+24}.

\begin{theorem}[Rounding the cluster LP]\label{thm:rounding-intro}
There is a deterministic algorithm that, given a \mindisagree{} instance on a complete graph and a feasible solution $z$ of its cluster LP~\eqref{eq:cluster-lp-intro} with rational coordinates, specified by the list of its nonzero coordinates, returns a clustering with at most
\[
  \frac43\sum_{S\subseteq V}\cost(S)\,z_S
\]
disagreements. Its running time is polynomial in the size of this description.
\end{theorem}

\begin{theorem}[Integrality gap]\label{thm:gap-intro}
The integrality gap of the cluster LP is exactly $4/3$.
\end{theorem}

The upper bound in Theorem~\ref{thm:gap-intro} follows from Theorem~\ref{thm:rounding-intro} and the lower bound is due to~\citet{Cao+24}.
Combining Theorem~\ref{thm:rounding-intro} with the algorithm of~\cite[Corollary~2.4]{eff_sep}, which computes approximately optimal primal and dual solutions of the cluster LP, we obtain the following.

\begin{corollary}\label{cor:approx-intro}
For every $\varepsilon>0$ there is a deterministic $(4/3+\varepsilon)$-approximation algorithm for \mindisagree{} on complete graphs, running in time $2^{\poly(1/\varepsilon)}n^{O(1)}$ on $n$-vertex instances.
Together with the clustering it returns a feasible solution of the dual of the cluster LP, that is, numbers $(q_u)_{u\in V}$ with $\sum_{u\in S}q_u\le\cost(S)$ for every $S\subseteq V$, such that $\sum_{u\in V}q_u$ is at least the cost of the clustering divided by $4/3+\varepsilon$.
\end{corollary}

Theorem~\ref{thm:rounding-intro} is derived from a statement about a \emph{single} cluster, which we regard as the main structural contribution of the paper.
To state it we need two quantities attached to a feasible solution $z$.
For a pair $uv$ let $y_{uv}=\sum_{S\supseteq\{u,v\}}z_S$ be the extent to which $z$ places $u$ and $v$ in the same cluster.
The objective of~\eqref{eq:cluster-lp-intro} can be rewritten as the sum over all pairs of the \emph{LP cost} $\ell_{uv}$ of the pair, where $\ell_{uv}=1-y_{uv}$ for a positive pair and $\ell_{uv}=y_{uv}$ for a negative pair.
Suppose now that we declare a set $C\subseteq V$ to be a cluster of the final clustering, before deciding anything else.
This settles every pair with at least one endpoint in $C$: whatever happens later, the disagreements among these pairs are exactly the negative pairs inside $C$ and the positive pairs with exactly one endpoint in $C$.
Let $d_V(C)$ be the number of these disagreements, and let $\ell_V(C)$ be the sum of $\ell_{uv}$ over the pairs $uv$ with at least one endpoint in $C$.

\begin{theorem}[One good cluster]\label{thm:first-intro}
For every feasible solution $z$ of the cluster LP there is a nonempty set $C\subseteq V$ with
\[
   d_V(C)\le\frac43\,\ell_V(C).
\]
For rational $z$ such a set can be found deterministically in polynomial time.
\end{theorem}

Theorem~\ref{thm:rounding-intro} follows by removing $C$ and repeating: the restriction of $z$ to the remaining vertices is again feasible and has the same values $y_{uv}$, and every pair is settled exactly once.
The constant $4/3$ in Theorem~\ref{thm:first-intro} cannot be improved, since any constant there bounds the integrality gap.
This answers the question raised in~\cite[Remark~3.1]{eff_sep}.
As observed there, given the existence of such a cluster, approximate dual separation yields a $(4/3+\varepsilon)$-rounding that uses only the pair marginals $y_{uv}$.
In Section~\ref{sec:gap} we prove a stronger version of Theorem~\ref{thm:first-intro} for vertex-weighted instances.
The cluster $C$ leaves an additional \emph{saving} proportional to the LP cost of the negative pairs it settles and of the positive pairs it settles whose value $y_{uv}$ is bounded away from $1/2$.
This saving plays no role in the integrality gap, but it is the starting point of the algorithm that goes below $4/3$.

The proof of Theorem~\ref{thm:first-intro} is computer-assisted.
We describe a randomized rule that produces a cluster, and we reduce the analysis of its expected cost to a family of explicit inequalities, one for every possible configuration of three vertices.
The program verifies these inequalities using integer arithmetic, with exact rationals and intervals rounded outwards.
Appendix~\ref{app:certificate} describes the verification in full and gives the \hyperref[app:execution]{programs and instructions for reproducing it}.
The hardness result and the lower bound for linear programs are independent of this verification.

\paragraph{Hardness of approximation.}
\citet{Cao+24} established hardness of approximation within $24/23-\varepsilon$ for every $\varepsilon>0$ under randomized reductions.
We prove a stronger bound under the Unique Games Conjecture of~\citet{Khot02}.
An instance of \emph{Unique Games} consists of a bipartite graph, a finite set of labels and, for every edge, a permutation of the set of labels.
A labeling of the vertices \emph{satisfies} an edge if the permutation of the edge maps the label of its left endpoint to the label of its right endpoint, and the \emph{value} of the instance is the largest fraction of edges that a labeling can satisfy.
The conjecture states that for all constants $\epsilon_c,\epsilon_s>0$ there is a finite label set for which it is NP-hard to distinguish instances of value at least $1-\epsilon_c$ from instances of value at most $\epsilon_s$.

\begin{theorem}[Hardness]\label{thm:hardness-intro}
Assume the Unique Games Conjecture, and let
\[
  c_3=\frac32\Bigl(1-\frac{\arcsin(3/4)}{\pi}\Bigr)=1.0950801842\ldots
\]
For every constant $1\le c<c_3$ it is NP-hard to approximate \mindisagree{} on complete graphs within a factor $c$.
This holds even if the graph of positive pairs is regular of constant degree, and even if optimal solutions of the cluster LP and of its dual are given as part of the input.
\end{theorem}

Our reduction is deterministic.
In the instances it produces the optimum of the cluster LP is the same in the two cases to be distinguished, which is why supplying optimal LP solutions does not help; on them the cluster LP has integrality gap at least $c$ in one case and close to $1$ in the other.

\begin{remark}\label{rem:ug-status}
A proof of the Unique Games Conjecture, in the form stated above, has recently been announced~\cite{ug}.
If that proof is correct, the NP-hardness conclusion of Theorem~\ref{thm:hardness-intro} holds unconditionally.
We state the theorem conditionally so that its validity does not depend on that of~\cite{ug}.
\end{remark}

Table~\ref{tab:summary} summarizes the four results.

\begin{table}[t]
\centering
{\small
\begin{tabular}{@{}llll@{}}
\toprule
quantity & bound & assumption & reference\\
\midrule
factors certified by polynomial-size LPs & infimum is $4/3$ & none & Theorem~\ref{thm:lp-intro}\\
polynomial-time approximation factor & at most $4/3-10^{-30}$ & none & Theorem~\ref{thm:sdp-intro}\\
integrality gap of the cluster LP & exactly $4/3$ & none & Theorem~\ref{thm:gap-intro}\\
hardness of approximation & below $1.09508\ldots$ & Unique Games Conj. & Theorem~\ref{thm:hardness-intro}\\
\bottomrule
\end{tabular}}
\caption{Summary of results for \mindisagree{} on complete graphs.}\label{tab:summary}
\end{table}

\subsection{Overview of the techniques}\label{sec:techniques}

\paragraph{One good cluster.}
The rounding algorithms of~\cite{Cao+24arXiv,eff_sep} use the following pivot procedure.
They choose a random \emph{pivot} vertex $u$, sample a set $S$ containing $u$ with probability $z_S$ (an \emph{LP cluster}), and let every other vertex $v$ join the cluster of $u$ with a probability that depends on the sign of the pair $uv$, on the value $y_{uv}$, and on whether $v\in S$.
Given $S$, the decisions of different vertices are independent.
Our rule keeps this outline but lets the decisions depend on more information about the solution.

The difficulty is illustrated by a negative pair $uw$ with $w\in S$.
Suppose that $S$ also contains a vertex $v$ that is positive to both $u$ and $w$, with $y_{vw}=1/2$.
If $v$ joins the cluster, then adding $w$ avoids a disagreement on the pair $vw$; if $v$ stays out, adding $w$ creates one.
With the accounting of Theorem~\ref{thm:first-intro}, the benefit in the first case is three times the loss in the second.
Whether $w$ should join therefore depends on the other members of $S$.
Our rule samples one positive neighbor $v\in S$ of the pivot, which we call the \emph{witness}, and gives each such vertex $w$ a binary \emph{signal} in favor of joining.
The signal is produced by sampling a few further LP clusters that contain $v$ but not $u$ and checking that they contain $w$; it is therefore likely to be raised when $v$ and $w$ share a large part of the LP clusters that avoid the pivot.
The same samples are used for all vertices $w$.
This is what keeps under control the event that two vertices $w,w'$ forming a negative pair are both added on the strength of the same witness.
Either they share few LP clusters outside the pivot and are unlikely to both receive a signal, or the three vertices $v,w,w'$ share many LP clusters, in which case the pair $ww'$ is paid for by the configurations in which $v$ is the pivot.
Making the last sentence rigorous requires a charging argument between different pivots (Lemma~\ref{lem:transfer}).

The expected cost of the rule is a sum over ordered triples of vertices, the first of which is the pivot.
The contribution of a triple depends on quantities that involve the witness, a fourth vertex.
We eliminate this dependence by letting each triple choose adversarially the probabilities with which its two non-pivot vertices receive a signal, subject to constraints that we can prove; the equation that defines these probabilities is reintroduced through a multiplier.
We may also add to the contribution of each triple three kinds of terms whose total over all triples is a sum of squares, hence nonnegative, so that triples with slack can compensate for triples with a deficit; this generalizes the variance certificate of~\cite{eff_sep}.
What remains is an inequality in the three values $y_{uv},y_{uw},y_{vw}$ and the value $y_{uvw}=\sum_{S\supseteq\{u,v,w\}}z_S$ of a triangle.
The rule is specified by a table of rational numbers and the inequality is proved on small boxes that cover the domain, using Bernstein expansions of polynomials and integer arithmetic with directed rounding.

\paragraph{Hardness.}
The instances of~\citet{Cao+24} with integrality gap $4/3$ are \emph{line graphs}: the vertices of the instance are the edges of a complete graph, and two of them form a positive pair when they share an endpoint.
In such an instance a good clustering assigns every edge to one of its two endpoints and groups the edges by the endpoint they were assigned to, and its cost is governed by the sum of the squares of the numbers of edges assigned to each endpoint.
For their hardness result, \citet{Cao+24} replace the complete graph by a $3$-uniform hypergraph.
We also use $3$-uniform hypergraphs, of large girth, and prove under the Unique Games Conjecture that it is hard to distinguish two kinds of hypergraphs.
In the first kind, a third of the vertices of the hypergraph contain exactly one vertex of almost every hyperedge; assigning every hyperedge to that vertex gives a clustering of cost about $2/3$ of the number of positive pairs.
In the second kind, every set of vertices of density $p$ contains all three vertices of at least a fraction $\Lambda(p)-o(1)$ of the hyperedges.
Here $\Lambda(p)$ is the probability that three standard Gaussian variables with pairwise correlations $-1/2$ are all at most the $p$-quantile of the Gaussian distribution.
The function $\Lambda$ is convex; this convexity converts the family of bounds, one for each density, into a bound on the sum of squares, and the resulting cost is $1-\arcsin(3/4)/\pi$ times the number of positive pairs.
The Gaussian bound comes from a test with three queries, whose answers are colored by a random permutation of three colors, and from an inequality for three Gaussian vectors with pairwise correlation $-1/2$ that we prove by the interpolation method of~\citet{neeman}.
A degree-preserving lifting construction, based on an idea of~\citet{kun}, removes the short cycles of the hypergraph and makes the degrees constant.

\paragraph{Below $4/3$.}
The saving in our strengthening of Theorem~\ref{thm:first-intro} implies that the rounding algorithm of Theorem~\ref{thm:rounding-intro} beats the factor $4/3$ by a fixed amount except in one regime.
Up to a small total error, all negative pairs then have value $y_{uv}$ close to $0$ and all positive pairs have value close to $1/2$ or to $1$.
This is the pattern of the gap instances.
For solutions of this kind we use one positive semidefinite matrix.
Consider an induced path $u,w,v$ of positive pairs, in which $y_{uw}=y_{vw}=1/2$ and the pair $uv$ is negative with $y_{uv}=0$.
In a clustering, the events ``$u$ and $w$ are together'' and ``$v$ and $w$ are together'' exclude each other, because $u$ and $v$ are separated; having probability $1/2$ each, they must be complementary.
The matrix assigns a vector to each pair and expresses this by making the vectors of $uw$ and $vw$ opposite, after centering.
Cutting the vectors by a hyperplane then gives the two positive pairs of almost every such path different colors.
If this were the case for every path, the neighbors joined to a vertex by pairs of the same color would be pairwise positive.
A pivot algorithm that takes either all positive neighbors of the pivot or only those of one color exploits the approximate version of this statement and achieves cost $1.33$ times the LP cost.

To exploit the saving provided by the first-cluster theorem, we need a genuine solution of the cluster LP, whereas our semidefinite relaxation only provides consistent probability tables on constantly many vertices.
We recover such a solution with a small \emph{relative} loss in the objective (Theorem~\ref{thm:recover}).
The recovery reduces correlations by conditioning on a few random variables~\cite{Barak+11,GuruswamiSinop11,RaghavendraTan12}.
In previous applications of this idea to correlation clustering~\cite{Cohen-Addad+22,Cohen-Addad+23,Cao+24arXiv} the resulting error is additive and is controlled by preprocessing the instance.
Here the tables are indexed by the size of the cluster, and this allows the error to be charged directly to the LP cost.

\paragraph{Linear programs.}
A single line graph has integrality gap close to $4/3$ for the cluster LP, but a different linear program could contain an inequality tailored to that instance.
To defeat every small linear program at once we use many disjoint copies of one fixed instance and all their relabelings.
By Farkas' lemma, a formulation of size $s$ that certifies factor $\alpha$ expresses the function (instance, clustering) $\mapsto$ cost $-\OPT/\alpha$ as a sum of $s+1$ products of a nonnegative function of the instance and a nonnegative function of the clustering.
On the other hand, for line graphs of graphs of large girth there are \emph{signed} measures on clusterings of small expected cost that cannot be distinguished from probability measures by any test that inspects a bounded number of vertices.
We construct these signed measures from locally consistent distributions on cuts.
Integrating the factorization against such a measure would give a contradiction if the nonnegative functions of the clustering were to remain nonnegative after integration.
For functions that depend on few vertices this is immediate; for arbitrary functions it is false.
The heart of the proof (Proposition~\ref{prop:main}) shows that, after averaging over a random reshuffling of a small fraction of the vertices, the negative part created by integrating against the signed measure on a constant fraction of the copies, one copy at a time, is polynomially small.
Low-degree approximation of nonnegative functions is also the basis of the lower bounds of~\citet*{clrs} for constraint satisfaction problems; our setting differs in that clusterings are not assignments to independent variables, and we work with the symmetric group throughout.

\subsection{Related work}\label{sec:related}

\paragraph{Correlation clustering and the cluster LP.}
See~\cite{Bonchi+22} for a survey.
On general weighted graphs \mindisagree{} is equivalent to minimum multicut. It has an $O(\log n)$-approximation~\cite{Charikar+05,Demaine+06} and no constant-factor approximation under the Unique Games Conjecture~\cite{hardness_multicut}.
For maximizing agreements on weighted graphs~\cite{Charikar+05}, \citet{GarciaMiyauchi26} improved Swamy's SDP rounding guarantee~\cite{Swamy04} from $0.7666$ to $0.7818$.
On unweighted complete graphs with a fixed number of clusters there is a PTAS~\cite{Giotis+06_j}.

For complete graphs, the algorithm of~\cite{Cohen-Addad+22} is based on the Sherali--Adams hierarchy~\cite{SheraliAdams90}.
\citet{Cohen-Addad+23} introduced \emph{preclustering}, a preprocessing step rooted in~\cite{cohen2021correlation} that fixes the fate of certain pairs at a negligible loss and bounds the number of the remaining pairs in terms of the optimum.
The cluster LP was formulated by~\citet{Cao+24}, who showed how to compute a solution of value at most $1+\varepsilon$ times the optimum $\OPT$ by solving a relaxation of the preclustered instance, called the bounded sub-cluster LP; their rounding has factor $1.485$.
\citet{Cao+25} gave a faster solver, running in sublinear time, and~\citet{Cohen-Addad+24} a combinatorial $(1.847+\varepsilon)$-approximation.
\citet{eff_sep} gave an approximation scheme for the cluster LP itself, through approximate separation for its dual, proved that solving it exactly is NP-hard, and improved the rounding factor to $1.3865$.
The analyses of~\cite{Cao+24arXiv,eff_sep} assign to every pair a budget and show that, in every round of a pivot algorithm, the budget released covers the expected cost; the certificate of~\cite{eff_sep} is a single sum of variances with closed-form weights.
Our analysis is also local to triangles, but the pivot rule is of a different nature, since the decisions of different vertices are no longer independent given the sampled LP cluster.
The tables of our semidefinite relaxation follow the bounded sub-cluster LP of~\cite{Cohen-Addad+23,Cao+24arXiv}, without preclustering.
In a separate announcement, \citet{Correia26} reports a deterministic $1.3485$-rounding of the cluster LP using a shared random threshold in the pivot procedure.

The lower bound of $4/3$ on the integrality gap is proved in~\cite{Cao+24} on line graphs of complete graphs.
The authors explain it by the inability of linear programs to distinguish random graphs from nearly bipartite graphs, state their belief that the gap extends to Sherali--Adams strengthenings of the cluster LP in view of~\cite{cmm}, and point out that semidefinite programs can make this distinction.
Theorem~\ref{thm:lp-intro}(b) confirms this belief for all polynomial-size linear programs, and the algorithm of Theorem~\ref{thm:sdp-intro} exploits the distinction they mention.

\paragraph{Comparison with concurrent work.}
\citet{AzizeddinKipouridis26} sample LP clusters for a Poisson number of steps and then switch to pivot rounding.
Before each pivot they transfer fractional membership between sets to decrease a potential. The positive neighbors of the pivot share a random threshold.
Their Theorem~4.1 bounds the expected cost of the whole clustering.
Our Theorem~\ref{thm:first} finds one cluster deterministically and charges its removal to the original LP costs of the pairs it settles. Restricting the cover preserves all remaining pair marginals.
Both analyses use computer-assisted triangle inequalities.
With their distance $x_{uv}=1-y_{uv}$, their saving function $D(x)$ equals our $\sav(y)$ in~\eqref{eq:saving}.
For unit masses the coefficients of this saving in the global cost bounds are $10^{-4}$ in their Theorem~4.1 and $10^{-5}/3$ in our Corollary~\ref{cor:round}.

Both works use vectors indexed by pairs to round solutions close to the half-integral pattern.
\citet{AzizeddinKipouridis26} use a sign SDP, round its vectors by a random hyperplane and use reference vertices to adjust the signs before pivoting.
They solve their SDP jointly with a bounded sub-cluster LP on a preclustered instance.
Our relaxation is fixed before the signs of the instance are known.
We recover a fractional cover from the tables indexed by cluster size and use a deterministic spectral algorithm to color edges for the pivot rule.
The hardness result and the lower bound for arbitrary polynomial-size LP formulations address separate questions.

\paragraph{Hardness of approximation.}
Following the APX-hardness result of~\cite{Charikar+05}, \citet{Cao+24} obtained the explicit factor $24/23$ under randomized reductions from a result of~\cite{CohenAddad+22jch} on $3$-uniform hypergraphs.
Reductions from Unique Games whose soundness guarantee is that every sufficiently large set of vertices contains (hyper)edges go back to~\cite{KhotRegev08,BansalKhot10,Austrin+11}.
We need such a guarantee with the optimal constant for every density, as in the dictatorship tests analyzed by means of the invariance principle~\cite{Khot+07,moo,Raghavendra08,Mossel10}.
The Gaussian inequality involved belongs to the family of noise stability results initiated by~\citet{Borell85}, and extended to several sets with nonnegative correlations by~\citet{IsakssonMossel12} and~\citet{neeman}.
Our Lemma~\ref{lem:gauss} is a counterpart for three vectors with pairwise correlation $-1/2$, where the inequality is reversed; we did not find it in the literature and include a proof.
Regarding the conjecture itself, see~\cite{Khot+23} and the recent announcement~\cite{ug}.

\paragraph{Linear and semidefinite formulations.}
The study of the size of linear programming formulations was initiated by~\citet{Yannakakis91}.
Exponential lower bounds without symmetry assumptions were proved by~\citet{Fiorini+15} and~\citet{Rothvoss17}, and the model was extended to approximation by~\citet{Braun+15}.
\citet{clrs} showed that for fixed-alphabet constraint satisfaction problems polynomial-size linear programs are no more powerful than a constant number of rounds of the Sherali--Adams hierarchy.
\citet{Kothari+17} strengthened the resulting size lower bounds.
Further problems were treated through reductions~\cite{bpz,Bazzi+19}, and~\citet{Lee+15} obtained analogous results for semidefinite programs.

Max-Cut provides a precedent for the separation in Theorems~\ref{thm:lp-intro} and~\ref{thm:sdp-intro}.
Together with the gap instances of~\cite{delaVega+07,cmm}, the result of~\citet{clrs} implies that no polynomial-size LP can certify a ratio better than $1/2$ for Max-Cut.
A uniformly random cut already achieves this ratio in expectation.
For Max-2-SAT the corresponding LP threshold is $3/4$~\cite{clrs}.
The SDPs of~\citet{Goemans+95} certify a ratio of at least $0.87856$ for both problems.
For \mindisagree{}, the polynomial-size LP threshold coincides with the integrality gap of the exponential-size cluster LP.
Since the number of clusters is unbounded, the fixed-alphabet result of~\citet{clrs} does not apply directly.

The locally consistent distributions on cuts that we use are a simple version, for a constant number of vertices, of the construction of~\citet{cmm}.
The deterministic coloring step in the proof of Theorem~\ref{thm:sdp-intro} uses the spectral partitioning algorithm of~\citet{trevisan}.

\subsection{Organization}\label{sec:organization}
Section~\ref{sec:prelim} fixes the notation, which follows~\cite{eff_sep}.
Section~\ref{sec:gap} states the one-cluster theorem in its general form, derives from it the rounding algorithm, and computes the cluster LP exactly on line graphs of complete graphs.
Section~\ref{sec:rule} describes the rule that finds the cluster and reduces its analysis to an inequality on triangles; the verification of this inequality occupies Appendix~\ref{app:certificate}.
Section~\ref{sec:hardness} proves the hardness theorem, Section~\ref{sec:sdp} gives the algorithm that goes below $4/3$, and Section~\ref{sec:lp} proves the theorem on linear programming formulations.

Sections~\ref{sec:hardness}, \ref{sec:sdp} and~\ref{sec:lp} can be read independently of Section~\ref{sec:rule} and, to a large extent, of each other.
Section~\ref{sec:sdp} uses from the earlier sections only the statement of Corollary~\ref{cor:round}.
The lower bound in Section~\ref{sec:lp} uses only the combinatorial Lemma~\ref{lem:lift} of Section~\ref{sec:hardness}, and the matching upper bound uses Corollary~\ref{cor:round} and Theorem~\ref{thm:recover}.

\section{Preliminaries}\label{sec:prelim}

We use the notation of~\cite{eff_sep}, which we recall here together with a few additions.
For a positive integer $k$ we write $[k]=\{1,\dots,k\}$, and for a real number $x$ we write $(x)_+=\max\{x,0\}$.
The indicator of an event or condition $\mathcal E$ is denoted by $\mathbf 1[\mathcal E]$.
Numbers written in decimal notation, such as $0.155$, always stand for the exact rational numbers they represent.

\subsection{Instances, clusterings and costs}\label{sec:instances}
An instance of \mindisagree{} is a complete graph on a finite nonempty vertex set $V$ in which every pair of distinct vertices is either positive or negative.
We encode the positive pairs by an unweighted graph $G=(V,E^+)$ and write $E^-=\binom V2\setminus E^+$ for the complementary set of negative pairs; we refer to $G$ itself as the instance, and write $n=|V|$.
The sign of a pair $uv$ is $\sigma(uv)\in\{+,-\}$.
For $\sigma\in\{+,-\}$, let $e^\sigma(S)$ denote the number of pairs of $E^\sigma$ with both endpoints in $S$ and, for disjoint $A,B\subseteq V$, let $e^\sigma(A,B)$ denote the number of pairs of $E^\sigma$ with one endpoint in each set.
All degrees refer to the positive-edge graph $G=(V,E^+)$: $d(u)$ is the number of positive pairs containing $u$, and $\Gamma^+(u)=\{u\}\cup\{v\in V:uv\in E^+\}$ is the \emph{closed positive neighborhood} of $u$.

A \emph{clustering} is a partition $\mathcal P$ of $V$ into nonempty sets, called \emph{clusters}.
Its cost $\cost(\mathcal P)$ is its number of disagreements, namely the number of positive pairs whose endpoints lie in different clusters plus the number of negative pairs whose endpoints lie in the same cluster.
The minimum cost of a clustering of $G$ is denoted by $\OPT(G)$.
For $S\subseteq V$ define
\begin{equation}\label{eq:cost-set}
  \cost(S)=e^-(S)+\frac12\,e^+(S,V\setminus S).
\end{equation}
This is the contribution of a cluster $S$ to the cost of a clustering: an internal negative pair is counted once, while the cost of a positive pair between two clusters is split between them.
Thus $\cost(\mathcal P)=\sum_{S\in\mathcal P}\cost(S)$ for every clustering $\mathcal P$.

It is sometimes convenient to measure a set by its \emph{gain}
\begin{equation}\label{eq:gain}
  \gain(S)=e^+(S)-e^-(S).
\end{equation}
Since $\sum_{u\in S}d(u)=2e^+(S)+e^+(S,V\setminus S)$, we have
\begin{equation}\label{eq:cost-gain}
  \cost(S)=\frac12\sum_{u\in S}d(u)-\gain(S),
  \qquad\text{and hence}\qquad
  \cost(\mathcal P)=|E^+|-\sum_{S\in\mathcal P}\gain(S)
\end{equation}
for every clustering $\mathcal P$.

\subsection{The cluster LP}\label{sec:cluster-lp}
The cluster LP~\cite{Cao+24} and its dual are:
{\small
\begin{center}
\fbox{\begin{tabular}{@{}p{0.46\textwidth}@{\hspace{0.6em}\vrule\hspace{0.6em}}p{0.46\textwidth}@{}}
    \vspace{-0.5cm}
\begin{minipage}[t]{\linewidth}
\begin{equation}\label{eq:cluster-primal}
\begin{aligned}
  \text{minimize}\quad
  &\sum_{S\subseteq V}\cost(S)z_S,\\
  \text{subject to}\quad
  &\sum_{S\ni u}z_S=1 &&\forall u\in V,\\
  &z_S\ge0 &&\forall S\subseteq V.
\end{aligned}
\end{equation}
\end{minipage}
&
    \vspace{-0.5cm}
\begin{minipage}[t]{\linewidth}
\begin{equation}\label{eq:cluster-dual}
\begin{aligned}
  \text{maximize}\quad &\sum_{u\in V}q_u,\\
  \text{subject to}\quad &\sum_{u \in S} q_u \le\cost(S) &&\forall S\subseteq V,\\
  &q_u\in \mathbb{R}&&\forall u\in V.
\end{aligned}
\end{equation}
\end{minipage}
\end{tabular}}
\end{center}
}
\noindent
We denote their common optimum value by $\LPopt(G)$.
A vector $z$ satisfying the constraints of~\eqref{eq:cluster-primal} is called a \emph{feasible solution}; we always assume $z_\emptyset=0$, and we call the sets $S$ with $z_S>0$ the \emph{LP clusters} of $z$.
The solution is \emph{explicitly given} if it is specified by the list of its LP clusters and their rational values.
Every clustering $\mathcal P$ gives the feasible solution with $z_S=1$ for $S\in\mathcal P$ and $z_S=0$ otherwise, whose value is $\cost(\mathcal P)$; hence $\LPopt(G)\le\OPT(G)$.

\paragraph{Marginals.}
Let $z$ be a feasible solution. For vertices $u,v,w$, not necessarily distinct, put
\begin{equation}\label{eq:marginals}
  y_{uv}:=\sum_{S\supseteq\{u,v\}}z_S,
  \qquad
  y_{uvw}:=\sum_{S\supseteq\{u,v,w\}}z_S.
\end{equation}
In particular $y_{uu}=1$ and $y_{uuv}=y_{uv}$.
Fixing $u$, the weights $(z_S)_{S\ni u}$ form a probability distribution.
If $S$ is sampled from this distribution and $A_v:=\mathbf 1[v\in S]$, then $\E[A_v]=y_{uv}$ and $\E[A_vA_w]=y_{uvw}$.
More generally, the total weight of the LP clusters that contain $v$ and $w$ but not $u$ is $y_{vw}-y_{uvw}$, and similarly for other combinations.
Since the LP clusters containing any given vertex have total weight $1$, inclusion--exclusion gives the \emph{local feasibility conditions}
\begin{equation}\label{eq:local-feas}
\max\{0,\,y_{uv}+y_{uw}-1,\,y_{uv}+y_{vw}-1,\,y_{uw}+y_{vw}-1\}
\le y_{uvw}\le\min\{y_{uv},y_{uw},y_{vw}\}
\end{equation}
for all vertices $u,v,w$.

\paragraph{LP cost of a pair.}
The LP contribution of a pair with value $y$ is
\[
  \ell^+(y)=1-y \quad\text{for a positive pair},\qquad \ell^-(y)=y\quad\text{for a negative pair}.
\]
For a pair $e$ we abbreviate $\ell_e:=\ell^{\sigma(e)}(y_e)$. Indeed,
\begin{equation}\label{eq:lp-pairs}
  \sum_S\cost(S)z_S
  =\sum_{uv\in E^-}\sum_{S\supseteq\{u,v\}}z_S
   +\frac12\sum_{uv\in E^+}\sum_{S:\,|S\cap\{u,v\}|=1}z_S
  =\sum_{e\in\binom V2}\ell_e ,
\end{equation}
because the LP clusters containing exactly one of $u,v$ have total weight $2(1-y_{uv})$.
More generally, for an arbitrary array $x=(x_e)_{e\in\binom V2}$ of numbers in $[0,1]$ we write
\begin{equation}\label{eq:ell-array}
  \ell(x):=\sum_{e\in\binom V2}\ell^{\sigma(e)}(x_e)=\sum_{e\in E^+}(1-x_e)+\sum_{e\in E^-}x_e ,
\end{equation}
so that the value of a feasible solution $z$ with marginals $y$ is $\ell(y)$.
By~\eqref{eq:cost-gain} the value of $z$ can also be written as
\begin{equation}\label{eq:lp-gain}
  \sum_S\cost(S)z_S=|E^+|-\sum_Sz_S\gain(S).
\end{equation}

\paragraph{Restriction.}
Let $W\subseteq V$ be nonempty.
The \emph{restriction} of a feasible solution $z$ to $W$ is the vector $z|_W$ indexed by the nonempty subsets of $W$ with
\[
  (z|_W)_T:=\sum_{S:\,S\cap W=T}z_S .
\]
It is a feasible solution of the cluster LP of the induced instance $G[W]$, since the sets $T\ni u$ receive the total weight of the sets $S\ni u$.
Its marginals are the marginals of $z$: for $u,v\in W$ we have $\sum_{T\supseteq\{u,v\}}(z|_W)_T=\sum_{S\supseteq\{u,v\}}z_S=y_{uv}$, and similarly for triples.

\subsection{Vertex masses}\label{sec:masses}
The first-cluster theorem of Section~\ref{sec:gap} holds for a weighted version of the problem, which we now define.
A \emph{mass function} assigns a positive real number $m_v$ to every vertex $v$; we write $m(X)=\sum_{v\in X}m_v$ for $X\subseteq V$.
In the instance with masses $m$, a pair $e=uv$ has \emph{weight} $m_e:=m_um_v$, the cost of a clustering is the total weight of its disagreements, and the value of a feasible solution $z$ of the cluster LP is $\sum_{e}m_e\ell_e$.
The constraints of the cluster LP, the marginals~\eqref{eq:marginals} and the restriction $z|_W$ do not involve the masses.
Unit masses give back the unweighted problem; all statements outside Sections~\ref{sec:gap} and~\ref{sec:rule} concern unit masses.

\subsection{Settling the pairs that meet a set}\label{sec:settling}
Let $W\subseteq V$ be the set of vertices that are still unclustered at some point of a sequential algorithm (the \emph{alive set}), and let $C\subseteq W$.
Declaring $C$ a cluster \emph{settles} every pair contained in $W$ that has at least one endpoint in $C$.
The disagreements among the settled pairs are the negative pairs inside $C$ and the positive pairs between $C$ and $W\setminus C$.
As in~\cite{eff_sep} we write $d_W(C)$ for the cost incurred when $C$ is output as a cluster, and we write $\ell_W(C)$ for the LP cost of the settled pairs:
\begin{equation}\label{eq:dW}
  d_W(C):=\sum_{\substack{e\in E^-\\ e\subseteq C}}m_e+\sum_{\substack{e\in E^+,\ e\subseteq W\\ |e\cap C|=1}}m_e,
  \qquad
  \ell_W(C):=\sum_{\substack{e\subseteq W\\ e\cap C\ne\emptyset}}m_e\,\ell_e .
\end{equation}
For unit masses, $d_W(C)=e^-(C)+e^+(C,W\setminus C)$.

\section{One good cluster and the integrality gap}\label{sec:gap}

In this section we state the first-cluster theorem in its general form, derive the rounding algorithm from it, and show that its constant is optimal.
The proof of the theorem itself is given in Section~\ref{sec:rule}.

\subsection{The first-cluster theorem}\label{sec:first-cluster}
Throughout this subsection $G=(V,E^+)$ is an instance with a mass function $m$ (Section~\ref{sec:masses}), $z$ is a feasible solution of its cluster LP, and $y$ denotes the marginals~\eqref{eq:marginals} of $z$.
Besides the LP cost $\ell_e$ of a pair we consider a second quantity, the \emph{saving} of the pair.
For a pair of value $y$ it is
\begin{equation}\label{eq:saving}
  \sav^+(y)=(1-y)\bigl(y-\tfrac12\bigr)^2\quad\text{for a positive pair},
  \qquad
  \sav^-(y)=y\quad\text{for a negative pair},
\end{equation}
and for a pair $e$ we abbreviate $\sav_e:=\sav^{\sigma(e)}(y_e)$.
Note that $0\le\sav_e\le\ell_e$.
In analogy with~\eqref{eq:dW} we put, for $C\subseteq W\subseteq V$,
\[
  \sav_W(C):=\sum_{\substack{e\subseteq W\\ e\cap C\ne\emptyset}}m_e\,\sav_e ,
\]
and we write $\ell(y)=\sum_{e}m_e\ell_e$ and $\sav(y)=\sum_em_e\sav_e$ for the totals over all pairs; for unit masses, $\ell(y)$ agrees with~\eqref{eq:ell-array}.

\begin{theorem}[First cluster]\label{thm:first}
Let $G=(V,E^+)$ be an instance with masses $m$, and let $z$ be a feasible solution of its cluster LP.
Then there is a nonempty set $C\subseteq V$ with
\begin{equation}\label{eq:goal}
   3\,d_V(C)\le4\,\ell_V(C)-10^{-5}\,\sav_V(C).
\end{equation}
If the masses are rational and $z$ is explicitly given, such a set can be computed deterministically in time polynomial in the size of the input.
\end{theorem}

The saving term is not needed for the integrality gap, where only its nonnegativity matters; it will be used in Section~\ref{sec:sdp}.

\begin{corollary}[Rounding]\label{cor:round}
Let $G$ be an instance with masses $m$ and let $z$ be a feasible solution of its cluster LP, with marginals $y$.
Then there is a clustering $\mathcal P$ of $G$ with
\begin{equation}\label{eq:round}
  \cost(\mathcal P)\le\frac43\,\ell(y)-\frac{10^{-5}}3\,\sav(y).
\end{equation}
If the masses are rational and $z$ is explicitly given, such a clustering can be computed deterministically in polynomial time.
\end{corollary}

\begin{proof}
We build the clustering one cluster at a time.
Let $W$ be the alive set, initially $W=V$.
While $W\ne\emptyset$, apply Theorem~\ref{thm:first} to the induced instance $G[W]$, with the masses of the vertices of $W$ and the restriction $z|_W$, which is a feasible solution with the same marginals as $z$ (Section~\ref{sec:cluster-lp}).
We obtain a nonempty $C\subseteq W$ with $3d_W(C)\le4\ell_W(C)-10^{-5}\sav_W(C)$; we output $C$ as a cluster and replace $W$ by $W\setminus C$.

Every pair $e$ is settled in exactly one round, namely the first round in which one of its endpoints is removed.
In that round it contributes $m_e\ell_e$ to $\ell_W(C)$ and $m_e\sav_e$ to $\sav_W(C)$, and it contributes $m_e$ to $d_W(C)$ precisely if it is a disagreement of the final clustering $\mathcal P$.
Summing the inequalities of all rounds gives $3\cost(\mathcal P)\le4\ell(y)-10^{-5}\sav(y)$.
There are at most $n$ rounds, and the restriction of an explicitly given solution is computed in polynomial time, which proves the algorithmic statement.
\end{proof}

Theorems~\ref{thm:rounding-intro} and~\ref{thm:first-intro} of the introduction are the special cases of Corollary~\ref{cor:round} and Theorem~\ref{thm:first} with unit masses, where the saving is dropped and $\ell(y)=\sum_S\cost(S)z_S$ by~\eqref{eq:lp-pairs}.

\begin{proof}[Proof of Corollary~\ref{cor:approx-intro}]
Here the masses are equal to $1$.
We may assume $\varepsilon\le1$, and put $\varepsilon'=\varepsilon/4$.
The algorithm of~\cite[Corollary~2.4]{eff_sep} computes, in time $2^{\poly(1/\varepsilon')}n^{O(1)}$, a feasible solution $q$ of the dual~\eqref{eq:cluster-dual} and an explicitly given feasible solution $z$ of~\eqref{eq:cluster-primal} such that
$\sum_uq_u\ge\LPopt(G)/(1+\varepsilon')$ and $\sum_S\cost(S)z_S\le(1+\varepsilon')\LPopt(G)$.
By Corollary~\ref{cor:round} we obtain a clustering $\mathcal P$ with
\[
  \cost(\mathcal P)\le\tfrac43(1+\varepsilon')\LPopt(G)\le\tfrac43(1+\varepsilon')^2\sum_{u\in V}q_u\le\bigl(\tfrac43+\varepsilon\bigr)\sum_{u\in V}q_u .
\]
Since $\sum_uq_u\le\LPopt(G)\le\OPT(G)$, this is a $(4/3+\varepsilon)$-approximation, and the dual solution $q$ proves it for the instance at hand.
\end{proof}

Any solver that returns an explicitly given feasible solution of value at most $(1+\varepsilon)\OPT(G)$ can be used in place of~\cite{eff_sep} in this argument, for instance those of~\cite{Cao+24arXiv,Cao+25}; the dual solution $q$ is then not available.

\subsection{Line graphs of complete graphs}\label{sec:line-graphs}
We now show that the constant $4/3$ is optimal.
In this subsection all instances have unit masses.
The instances are those of~\citet{Cao+24}; we compute both optima exactly, which gives an explicit instance for every factor below $4/3$.

Let $t\ge4$ be an integer. The instance $G_t=(V,E^+)$ is the \emph{line graph of the complete graph $K_t$}: its vertex set $V$ consists of the $\binom t2$ two-element subsets of $[t]$, and two vertices form a positive pair if and only if they intersect.
To avoid confusion we call the elements of $[t]$ \emph{sites}.
The \emph{star} of a site $i$ is the set of the $t-1$ vertices that contain $i$, and a \emph{sub-star} at $i$ is a subset of the star of $i$.
Every vertex has positive degree $d(v)=2(t-2)$, so
\begin{equation}\label{eq:line-counts}
  |V|=\binom t2,\qquad |E^+|=\frac12\binom t2\cdot2(t-2)=3\binom t3 .
\end{equation}
Recall the gain~\eqref{eq:gain} of a set, $\gain(S)=e^+(S)-e^-(S)$.
Any two vertices of a sub-star form a positive pair, so a sub-star $S$ has
\begin{equation}\label{eq:star-gain}
  \gain(S)=\binom{|S|}2\le\frac{t-2}2\,|S| .
\end{equation}

\begin{lemma}\label{lem:line-split}
Let $S\subseteq V$, let $i$ be a site, and let $S_i$ be the set of vertices of $S$ that contain $i$.
If $|S_i|\ge4$, then $\gain(S_i)+\gain(S\setminus S_i)\ge\gain(S)$.
\end{lemma}
\begin{proof}
A vertex $\{a,b\}\in S\setminus S_i$ intersects at most two vertices of $S_i$, namely $\{i,a\}$ and $\{i,b\}$.
Hence it forms at most two positive pairs and at least $|S_i|-2\ge2$ negative pairs with $S_i$, so $e^+(S_i,S\setminus S_i)\le e^-(S_i,S\setminus S_i)$.
The claim follows from $\gain(S)=\gain(S_i)+\gain(S\setminus S_i)+e^+(S_i,S\setminus S_i)-e^-(S_i,S\setminus S_i)$.
\end{proof}

\begin{lemma}\label{lem:line-lowdeg}
Let $S\subseteq V$ be such that every site is contained in at most three vertices of $S$. Then $\gain(S)\le\frac32|S|$.
\end{lemma}
\begin{proof}
Let $s=|S|$. If $s\le4$, then $\gain(S)\le\binom s2\le\frac32s$.
Every vertex of $S$ intersects at most four other vertices of $S$, two through each of its sites, so $e^+(S)\le2s$ and $\gain(S)\le2s-\bigl(\binom s2-2s\bigr)=4s-\binom s2$, which is at most $\frac32s$ for $s\ge6$.
Finally let $s=5$; it suffices to show that $S$ contains two negative pairs, for then $\gain(S)\le8-2<\frac{15}2$.
A family of pairwise intersecting two-element sets is contained in a star or in a triangle $\{\{a,b\},\{a,c\},\{b,c\}\}$; since $S$ has five elements and no site lies in more than three of them, $S$ is of neither form, and so it contains a negative pair $\{a,b\},\{c,d\}$.
If this were the only negative pair, each of the other three vertices of $S$ would intersect both $\{a,b\}$ and $\{c,d\}$, and would therefore be one of $\{a,c\},\{a,d\},\{b,c\},\{b,d\}$; but any three of these four sets include two disjoint ones.
\end{proof}

\begin{lemma}\label{lem:line-decompose}
Every clustering $\mathcal P$ of $G_t$ can be refined to a clustering $\mathcal P'$ with $\sum_{S\in\mathcal P'}\gain(S)\ge\sum_{S\in\mathcal P}\gain(S)$ in which every cluster is a sub-star or satisfies the hypothesis of Lemma~\ref{lem:line-lowdeg}.
The same holds for the partition of a single set $S\subseteq V$.
\end{lemma}
\begin{proof}
As long as some cluster $S$ and some site $i$ are such that at least four vertices of $S$ contain $i$ and $S$ is not a sub-star at $i$, replace $S$ by $S_i$ and $S\setminus S_i$.
By Lemma~\ref{lem:line-split} this does not decrease the total gain.
The number of clusters increases at each step, so the process stops, and then every cluster is of one of the two kinds.
\end{proof}

\begin{proposition}[Line graphs of complete graphs]\label{prop:line}
For every $t\ge5$,
\begin{equation}\label{eq:line}
   \LPopt(G_t)=\frac32\binom t3,
   \qquad
   \OPT(G_t)=2\binom t3-5,
   \qquad\text{and hence}\qquad
   \frac{\OPT(G_t)}{\LPopt(G_t)}=\frac43-\frac{10}{3\binom t3}.
\end{equation}
\end{proposition}
\begin{proof}
\emph{The LP optimum.}
Let $S\subseteq V$, and partition it as in Lemma~\ref{lem:line-decompose}.
Each part $S'$ has $\gain(S')\le\frac{t-2}2|S'|$, by~\eqref{eq:star-gain} for sub-stars and by Lemma~\ref{lem:line-lowdeg} and $t\ge5$ for the others.
Therefore $\gain(S)\le\frac{t-2}2|S|$ for every $S\subseteq V$.
By~\eqref{eq:cost-gain} this says that $\cost(S)=(t-2)|S|-\gain(S)\ge\frac{t-2}2|S|$, that is, the vector with all coordinates equal to $\frac{t-2}2$ is feasible for the dual~\eqref{eq:cluster-dual}.
Its value is $\frac{t-2}2\binom t2=\frac32\binom t3$.
On the other hand, the \emph{half-star solution}, which gives value $\frac12$ to each of the $t$ stars, is feasible for~\eqref{eq:cluster-primal} because every vertex lies in two stars.
It has $y_e=\frac12$ on every positive pair and $y_e=0$ on every negative pair, so its value is $\frac12|E^+|=\frac32\binom t3$ by~\eqref{eq:lp-pairs} and~\eqref{eq:line-counts}.

\emph{The integral optimum.}
For $t\ge4$ let $g(t)$ be the maximum of $\sum_{S\in\mathcal P}\gain(S)$ over the clusterings $\mathcal P$ of $G_t$.
By~\eqref{eq:cost-gain} and~\eqref{eq:line-counts}, $\OPT(G_t)=3\binom t3-g(t)$, so we have to prove that $g(t)=\binom t3+5$.

For the lower bound, take the star of site $t$ as a cluster, then the sub-star at site $t-1$ formed by the remaining vertices that contain $t-1$, and so on down to site $5$; the six vertices contained in $\{1,2,3,4\}$ form the last cluster.
The cluster taken at site $j$ is a sub-star with $j-1$ vertices and has gain $\binom{j-1}2$, and the last cluster has $12$ positive and $3$ negative pairs.
The total gain is $\sum_{j=5}^t\binom{j-1}2+9=\binom t3-\binom43+9=\binom t3+5$.

For the upper bound we use induction on $t$.
Let $\mathcal P$ be a clustering of maximum total gain; by Lemma~\ref{lem:line-decompose} we may assume that each of its clusters is a sub-star or satisfies the hypothesis of Lemma~\ref{lem:line-lowdeg}.
A sub-star with $s$ vertices has gain $\frac{s-1}2$ per vertex, and a cluster of the second kind has gain at most $\frac32$ per vertex.
If $t\in\{4,5\}$, every sub-star has at most four vertices, so $g(t)\le\frac32\binom t2$, which equals $\binom t3+5$ in both cases.
Let $t\ge6$. Then $g(t)\ge\binom t3+5>\frac32\binom t2$, so some cluster has gain greater than $\frac32$ per vertex; it must be a sub-star with at least five vertices.
Let $S$ be a largest sub-star among the clusters, at site $i$ say, and let $s=|S|\ge5$.
Suppose that some vertex $v=\{i,j\}$ does not belong to $S$, and let $S'$ be its cluster.
Moving $v$ from $S'$ to $S$ increases the gain of $S$ by $s$ and decreases the gain of $S'$ by at most the number of vertices of $S'\setminus\{v\}$ that intersect $v$.
This number is at most $s-1$ if $S'$ is a sub-star, since then $|S'|\le s$, and at most $4$ otherwise, since each of the sites $i,j$ lies in at most three vertices of $S'$.
In both cases the total gain increases, contradicting the choice of $\mathcal P$.
Hence $S$ is the star of $i$.
The remaining clusters form a clustering of the line graph of the complete graph on the other $t-1$ sites, so $g(t)\le\binom{t-1}2+g(t-1)=\binom{t-1}2+\binom{t-1}3+5=\binom t3+5$.
\end{proof}

\begin{theorem}[Tightness]\label{thm:tight}
The integrality gap of the cluster LP is exactly $4/3$.
Moreover, $4/3$ is the smallest number $\alpha$ with the following property: for every instance with unit masses and every feasible solution of its cluster LP there is a nonempty set $C\subseteq V$ with $d_V(C)\le\alpha\,\ell_V(C)$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:round}, $\OPT(G)\le\frac43\ell(y)$ for every feasible solution, so the integrality gap is at most $4/3$; by Proposition~\ref{prop:line} it is at least $4/3-10/(3\binom t3)$ for every $t\ge5$.
The number $\alpha=4/3$ has the stated property by Theorem~\ref{thm:first}.
Conversely, if $\alpha$ has the property, the proof of Corollary~\ref{cor:round} gives $\OPT(G)\le\alpha\LPopt(G)$ for every instance, so $\alpha$ is at least the integrality gap.
\end{proof}

\begin{remark}[Explicit gap instances]\label{rem:amplification}
Let $\alpha\ge1$, and suppose that some instance with unit masses has a feasible solution with $d_V(C)>\alpha\,\ell_V(C)$ for every nonempty $C\subseteq V$.
Then $\alpha<4/3$ by Theorem~\ref{thm:first}, and Proposition~\ref{prop:line} provides an instance whose integrality gap exceeds $\alpha$: since $\binom t3\ge(t-2)^3/6$, it suffices to take any integer $t>2+\sqrt[3]{20/(4/3-\alpha)}$.
Thus an obstruction to the first-cluster statement at a factor $\alpha$ always amplifies to an integrality gap larger than $\alpha$.
\end{remark}

\begin{remark}[The shape of the saving]\label{rem:saving-shape}
The half-star solution explains why the saving~\eqref{eq:saving} vanishes at $y=\frac12$ on positive pairs and at $y=0$ on negative pairs.
In $G_t$ all positive pairs have value $\frac12$ and all negative pairs have value $0$ in that solution, and the ratio in~\eqref{eq:line} tends to $4/3$; an inequality of the form~\eqref{eq:round} with a saving that is positive at either of these two points would contradict Proposition~\ref{prop:line} for large $t$.
\end{remark}

\section{Finding the first cluster}\label{sec:rule}

This section proves Theorem~\ref{thm:first}, except for one inequality on triangles whose computer-assisted verification is the subject of Appendix~\ref{app:certificate}.
Throughout the section we fix an instance $G=(V,E^+)$ with masses $m$ and a feasible solution $z$ of its cluster LP, with marginals $y$ as in~\eqref{eq:marginals}.
It is convenient to allow repeated vertices: for a vertex $v$, the degenerate pair $vv$ is regarded as a \emph{positive} pair of value $y_{vv}=1$.

\subsection{The score and the normalized signs}\label{sec:score}

For $C\subseteq V$ define the \emph{score}
\[
  \Sc^0(C):=3\,d_V(C)-4\,\ell_V(C)+10^{-5}\,\sav_V(C),
\]
so that~\eqref{eq:goal} asks for a nonempty set $C$ with $\Sc^0(C)\le0$.
We first replace $\Sc^0$ by a slightly larger function that is easier to analyze.

\paragraph{Normalized signs.}
The \emph{normalized sign} of a pair $e$ is negative if $y_e\le\frac18$, positive if $y_e\ge\frac78$, and equal to its sign $\sigma(e)$ otherwise.
Thus a pair of very small value is treated as negative and a pair of very large value as positive, whatever their signs in $G$.
The \emph{type} of a pair is the pair formed by its normalized sign and its value; the possible types are $(+,y)$ with $\frac18<y\le1$ and $(-,y)$ with $0\le y<\frac78$.
Degenerate pairs have type $(+,1)$.

\paragraph{Normalized savings.}
For a type we use the saving
\begin{equation}\label{eq:norm-saving}
  \hat\sav^-(y)=y,
  \qquad
  \hat\sav^+(y)=\varkappa\bigl(|y-\tfrac12|\bigr)\,(1-y)\bigl(y-\tfrac12\bigr)^2,
  \qquad\text{where}\quad
  \varkappa(\tau)=
  \begin{cases}
   1000 & \tau\le0.005,\\
   500 & 0.005<\tau\le0.04,\\
   100 & \tau>0.04 .
  \end{cases}
\end{equation}
On negative pairs this is the saving~\eqref{eq:saving}; on positive pairs it is at least $100$ times larger.

\paragraph{Coefficients.}
To a pair $e$ whose type is $(+,y)$ we attach the coefficients
\begin{equation}\label{eq:coef-pos}
  b_e:=4y-1+10^{-5}\,\hat\sav^+(y),\qquad c_e:=b_e+3,
\end{equation}
and to a pair $e$ whose type is $(-,y)$ the coefficients
\begin{equation}\label{eq:coef-neg}
  b_e:=-4y+10^{-5}\,\hat\sav^-(y)=-(4-10^{-5})\,y,\qquad c_e:=b_e-3 .
\end{equation}
In particular $b_{vv}=3$ and $c_{vv}=6$ for a degenerate pair.
The \emph{normalized score} of a set $C\subseteq V$ with indicator $\mathbf 1_C$ is
\begin{equation}\label{eq:score}
  \Sc(C):=\frac12\sum_{v,w\in V}m_vm_w\Bigl[b_{vw}\bigl(\mathbf 1_C(v)+\mathbf 1_C(w)\bigr)-c_{vw}\,\mathbf 1_C(v)\,\mathbf 1_C(w)\Bigr].
\end{equation}
The sum is over ordered pairs, and the terms with $v=w$ vanish because $2b_{vv}=c_{vv}$.

\begin{lemma}\label{lem:normalize}
For every $C\subseteq V$ we have $\Sc^0(C)\le\Sc(C)$.
\end{lemma}
\begin{proof}
Both sides are sums over the pairs $e=\{v,w\}$ with $v\ne w$, and a pair contributes to either side only if $k:=|e\cap C|\ge1$.
Consider such a pair, of value $y=y_e$.
If we regard it as a pair of sign $\sigma$ with a saving $s\ge0$, its contribution, divided by $m_e$, is $3$ if it is a disagreement, minus four times its LP cost, plus $10^{-5}s$; a positive pair is a disagreement when $k=1$ and a negative pair when $k=2$.
This gives
\[
  \phi_+(k;y,s)=4y-1-3(k-1)+10^{-5}s,
  \qquad
  \phi_-(k;y,s)=-4y+3(k-1)+10^{-5}s .
\]
The contribution of $e$ to $\Sc^0(C)$ is $m_e\phi_{\sigma(e)}(k;y,\sav_e)$.
Its contribution to $\Sc(C)$ is $m_e(kb_e-(k-1)c_e)$, which by~\eqref{eq:coef-pos} and~\eqref{eq:coef-neg} equals $m_e\phi_+(k;y,\hat\sav^+(y))$ if the normalized sign is positive and $m_e\phi_-(k;y,\hat\sav^-(y))$ if it is negative.
We compare the two contributions.

If the normalized sign agrees with $\sigma(e)$, the two contributions differ only in the saving, and $\hat\sav^\pm\ge\sav^\pm$.

Suppose that $e$ is positive in $G$ and $y\le\frac18$, so that its normalized sign is negative. The difference of the contributions is $m_e$ times
\[
  \phi_-(k;y,y)-\phi_+(k;y,\sav^+(y))=1-8y+6(k-1)+10^{-5}\bigl(y-\sav^+(y)\bigr).
\]
If $y\le0.124$ this is at least $0.008-10^{-5}\sav^+(y)>0$, because $\sav^+\le\frac14$.
If $0.124\le y\le\frac18$ then $\sav^+(y)\le0.876\cdot0.376^2<0.124\le y$, and the expression is again nonnegative.

Suppose finally that $e$ is negative in $G$ and $y\ge\frac78$, so that its normalized sign is positive. The difference is $m_e$ times
\[
  \phi_+(k;y,\hat\sav^+(y))-\phi_-(k;y,y)=8y-1-6(k-1)+10^{-5}\bigl(\hat\sav^+(y)-y\bigr)\ \ge\ 8y-7+10^{-5}\bigl(\hat\sav^+(y)-y\bigr).
\]
If $y\ge0.876$ this is at least $0.008-10^{-5}>0$.
If $\frac78\le y\le0.876$ then $\hat\sav^+(y)\ge100\cdot0.124\cdot0.375^2>0.876\ge y$, and the expression is nonnegative.
\end{proof}

By Lemma~\ref{lem:normalize}, Theorem~\ref{thm:first} follows if we find a nonempty $C$ with $\Sc(C)\le0$.
\emph{In the rest of this section and in Appendix~\ref{app:certificate}, the words ``positive'' and ``negative'' refer to the normalized signs.}
The signs of $G$ play no further role in the proof of Theorem~\ref{thm:first}.

\subsection{Outline of the rule}\label{sec:rule-outline}

We shall describe a random set $C$ that always contains a vertex and prove that $\E[\Sc(C)]\le0$.
As in previous pivot schemes, we first choose a \emph{pivot} $u$ with probability $m_u/m(V)$ and an LP cluster $S\ni u$ with probability $z_S$, and we record the \emph{bits} $A_v=\mathbf 1[v\in S]$.
For a vertex $v$ we call the pair $uv$ the \emph{spoke} of $v$; the spoke of the pivot itself is degenerate.

For a positive spoke the decision of $v$ interpolates between its bit $A_v$ and a default decision that depends only on the value of the spoke; for values near $\frac12$ it essentially follows the bit.
Negative spokes are more delicate.
Suppose that $uw$ is a negative spoke with $A_w=1$, and that some $v$ with $A_v=1$ forms positive pairs with both $u$ and $w$, with $y_{vw}=\frac12$.
By~\eqref{eq:coef-pos} the pair $vw$ has $b_{vw}=1$ and $c_{vw}=4$, so adding $w$ to $C$ changes the bracket of $vw$ in~\eqref{eq:score} by $1-4\,\mathbf 1_C(v)$:
the gain when $v$ joins is three times the loss when it does not.
It is therefore worthwhile to add $w$ when vertices such as $v$ are present and likely to join.

The rule looks for such evidence by sampling one positive neighbor $v$ of the pivot with $A_v=1$, the \emph{witness}.
It then tests, by a few additional samples, whether $w$ lies in the LP clusters that contain $v$ and avoid $u$, and raises a binary \emph{signal} $I_w$ if all tests succeed.
The probability with which $w$ joins depends on its signal.
All vertices use the same witness and the same samples.
This creates a correlation that matters when two vertices $w,w'$ forming a negative pair would both be added: if they share few LP clusters outside the pivot, the common tests make it unlikely that both signals are raised; if they share many, the triangle $v,w,w'$ carries a large triple value $y_{vww'}$ and can pay for the pair $ww'$.
The difficulty is that many pivots may wish to charge the same triangle; Section~\ref{sec:transfer} bounds their total charge.

\subsection{Signals}\label{sec:signals}

Fix the pivot $u$ and the LP cluster $S\ni u$.

\paragraph{Small and active spokes.}
A negative pair is \emph{small} if its value is at most $\delta=0.03$.
The spoke $uw$ is \emph{active} if it is negative, its value $x=y_{uw}$ is at most $0.55$, and $A_w=1$.
Only vertices with an active spoke can receive a signal.
To an active spoke of value $x$ Table~\ref{tab:parameters} assigns four parameters, whose roles are explained in the paragraph on trials below: a real number $K_x\in[1,9]$, a number $\rho_x\in[0.4,0.475]$, an interval $\mathcal J_x$ and a number $\kappa_x\in\{0.09,\,0.045,\,-1\}$.
The table also lists the constants $s_0$, $\theta$, $\eta$ and $a_0$, whose roles are explained when they are first used.

\begin{table}[H]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
value $x$ of the spoke & $K_x$ & $\rho_x$ & $\mathcal J_x$\\
\midrule
$0\le x\le0.013$ & $9$ & $0.475$ & $(s_0,\,0.765)$\\
$0.013<x\le0.03$ & $5$ & $0.45$ & $(s_0,\,0.795)$\\
$0.03<x\le0.55$ & $\max\{1,\ 0.5+0.11/x\}$ & $\max\{0.4,\ 0.5-1.15\,x\}$ & $[0,1]$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lccc@{}}
\toprule
value $x$ & $0\le x\le0.003$ & $0.003<x\le0.01$ & $x>0.01$\\
\midrule
$\kappa_x$ & $0.09$ & $0.045$ & $-1$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}ccccc@{}}
\toprule
$\delta$ & $s_0$ & $\theta$ & $\eta$ & $a_0=1-\eta/(1-s_0)$\\
\midrule
$0.03$ & $0.338$ & $0.155$ & $0.125$ & $0.8111\ldots$\\
\bottomrule
\end{tabular}
\caption{Parameters of the signals for an active spoke of value $x$ (first two tables), and constants (third table).}\label{tab:parameters}
\end{table}

\paragraph{The witness.}
For $0\le y\le1$ let
\begin{equation}\label{eq:witness-weight}
  s(y):=\max\Bigl\{0,\ \min\bigl\{3y-0.5,\ \ 1-0.15\max\{0,\,y-0.5\},\ \ 3(1-y)\bigr\}\Bigr\}.
\end{equation}
This function takes values in $[0,1]$, and it vanishes for $y\le\frac16$ and for $y=1$.
For a vertex $v$ put $s_{uv}:=A_v\,s(y_{uv})$ if the spoke $uv$ is positive and $s_{uv}:=0$ if it is negative, and let
\[
   s_{u\bullet}:=\sum_{v\in V}m_v\,s_{uv}.
\]
If $s_{u\bullet}>0$, the witness $v^*$ is the vertex $v$ with probability $m_vs_{uv}/s_{u\bullet}$.
Thus the witness is a vertex of $S$ whose spoke is positive of value $j:=y_{uv^*}<1$.
If $s_{u\bullet}=0$ there is no witness.

\paragraph{Trials.}
Suppose that there is a witness $v^*$, and recall that $j=y_{uv^*}<1$.
The LP clusters that contain $v^*$ but not $u$ have total weight $1-j$.
We draw a number $U_0$ uniformly from $[0,1]$ and, for $i=1,\dots,9$, an LP cluster $T_i$ that contains $v^*$ but not $u$, with probability $z_{T_i}/(1-j)$, together with a number $U_i$ uniform in $[0,1]$; all these draws are independent.
For an active spoke $uw$ of value $x$, let
\[
  N_x:=\lfloor K_x\rfloor+\mathbf 1\bigl[U_0<K_x-\lfloor K_x\rfloor\bigr]
\]
be the random rounding of $K_x$ to an adjacent integer; its expectation is $K_x$, and the same number $U_0$ is used for all spokes.
The \emph{raw signal} $\hat I_w$ equals $1$ if all of the following hold, and $0$ otherwise:
\begin{enumerate}[label=(S\arabic*)]
\item\label{it:sign} the pair $v^*w$ is positive;
\item\label{it:range} $j\in\mathcal J_x$;
\item\label{it:gate} the \emph{gate} is passed:
\begin{equation}\label{eq:gate}
   y_{v^*w}-y_{uv^*w}\ \ge\ \frac{1-j}2+\kappa_x ;
\end{equation}
\item\label{it:trials} for every $i\le N_x$ we have $w\in T_i$ and $U_i\le(1-j)/\max\{1-j,\rho_x\}$.
\end{enumerate}
If there is no witness, or if the spoke $uw$ is not active, we put $\hat I_w:=0$.

The left side of~\eqref{eq:gate} is the total weight of the LP clusters that contain $v^*$ and $w$ but not $u$.
Thus the gate asks that $w$ lie in more than half of the LP clusters of the witness that avoid the pivot, by a margin $\kappa_x$, which we call the \emph{gate offset}; for $x>0.01$, where $\kappa_x=-1$, the gate is always passed.
Condition~\ref{it:range} restricts the value of the spoke of the witness to the interval $\mathcal J_x$.
Condition~\ref{it:trials} asks that $w$ lie in the first $N_x$ sampled clusters, each of which is in addition discarded with probability $1-(1-j)/\max\{1-j,\rho_x\}$.

\paragraph{Rates.}
For $0\le p\le1$ and real $K\ge1$ let
\begin{equation}\label{eq:fK}
   f_K(p):=p^{\lfloor K\rfloor}\bigl(1-(K-\lfloor K\rfloor)(1-p)\bigr);
\end{equation}
this is the expectation of $p^{N}$ when $N$ is the random rounding of $K$, and it is nondecreasing in $p$.
For vertices $v,w$ define $g_w(v)$ as follows.
If the spoke $uw$ is active with value $x$, the spoke $uv$ is positive with value $y_{uv}<1$, and conditions~\ref{it:sign}--\ref{it:gate} hold with $v$ in place of $v^*$, then
\begin{equation}\label{eq:g}
   g_w(v):=f_{K_x}\Bigl(\frac{y_{vw}-y_{uvw}}{\max\{1-y_{uv},\,\rho_x\}}\Bigr);
\end{equation}
otherwise $g_w(v):=0$.
The argument of $f_{K_x}$ lies in $[0,1]$, because $y_{vw}-y_{uvw}\le1-y_{uv}$.

\begin{lemma}\label{lem:g}
Conditionally on $u$, on $S$ and on the witness being $v$, the probability that $\hat I_w=1$ is $g_w(v)$.
\end{lemma}
\begin{proof}
Conditions~\ref{it:sign}--\ref{it:gate} do not depend on the trials.
If they hold, each trial satisfies the requirement of~\ref{it:trials} with probability
\[
  \frac{y_{vw}-y_{uvw}}{1-y_{uv}}\cdot\frac{1-y_{uv}}{\max\{1-y_{uv},\rho_x\}}=:p ,
\]
independently of the other trials and of $U_0$. Hence~\ref{it:trials} holds with probability $\E[p^{N_x}]=f_{K_x}(p)$.
\end{proof}

Consequently the \emph{raw rate} $\hat r_w:=\Pr[\hat I_w=1\mid u,S]$ is
\begin{equation}\label{eq:raw-rate}
   \hat r_w=\frac1{s_{u\bullet}}\sum_{v\in V}m_v\,s_{uv}\,g_w(v)\quad\text{if }s_{u\bullet}>0,\qquad\hat r_w=0\quad\text{otherwise.}
\end{equation}

\paragraph{The cutoff on small spokes.}
The analysis will divide by the probability that a vertex with a small spoke receives a signal, and for this reason we suppress the signals for which this probability is too small.
Let
\begin{equation}\label{eq:sstar}
   s^\star(y):=\begin{cases}0 & y<0.183,\\ \min\{1,\ 3y-0.035\} & y\ge0.183,\end{cases}
   \qquad\qquad
   D_{uw}:=\sum_{v:\ vw\text{ small}}m_v\,s^\star(y_{uv}).
\end{equation}
The sum defining $D_{uw}$ is over all vertices $v$ such that $vw$ is a small negative pair, regardless of the bit $A_v$ and of the sign of the spoke $uv$.
If the spoke $uw$ is active and small, and $s_{u\bullet}\,\hat r_w\le\theta\,D_{uw}$, where $\theta=0.155$, we say that $w$ is \emph{suppressed}.
The \emph{signal} and the \emph{rate} of $w$ are
\[
   I_w:=\begin{cases}0&\text{if $w$ is suppressed},\\ \hat I_w&\text{otherwise,}\end{cases}
   \qquad
   r_w:=\Pr[I_w=1\mid u,S]=\begin{cases}0&\text{if $w$ is suppressed},\\ \hat r_w&\text{otherwise.}\end{cases}
\]
In particular $I_w=0$ and $r_w=0$ whenever the spoke $uw$ is not active.
The function $s^\star$ is a shifted majorant of the witness weight $s$: with $\eta=0.125$,
\begin{equation}\label{eq:comp}
   s^\star(y)\ge s(y')\qquad\text{whenever}\quad y'\ge s_0\quad\text{and}\quad y\ge y'-\delta-\eta .
\end{equation}
Indeed, in that case $y\ge s_0-\delta-\eta=0.183$, so $s^\star(y)=\min\{1,3y-0.035\}\ge\min\{1,3(y'-\delta-\eta)-0.035\}=\min\{1,3y'-0.5\}\ge s(y')$.

\subsection{Membership}\label{sec:membership}

The last source of randomness common to all vertices is a \emph{seed} $Z$, uniform in $[0,1]$ and independent of everything else.
Given $u$, $S$, the signals and $Z$, every vertex decides independently whether to join $C$.

\paragraph{Positive spokes.}
For $0\le\tau\le\frac12$ let
\begin{equation}\label{eq:omega}
  \omega(\tau):=\tau\,(1+0.9\,\tau)+0.5\,(\tau-0.4)_+ .
\end{equation}
For a positive spoke of value $y>\frac16$ put
\begin{equation}\label{eq:theta-xi}
  \vartheta_y:=1-\omega\bigl(|y-\tfrac12|\bigr),\qquad\xi_y:=\mathbf 1\bigl[y>\tfrac12\bigr],
\end{equation}
and for a positive spoke of value $y\le\frac16$ put $\vartheta_y:=0$ and $\xi_y:=0$.
A vertex $w$ whose spoke is positive of value $y$ joins $C$ if either $Z\le\vartheta_y$ and $A_w=1$, or $Z>\vartheta_y$ and $\xi_y=1$.
In words, the vertex \emph{follows its bit} when the seed is below the threshold $\vartheta_y$ and takes the default decision $\xi_y$ otherwise; the threshold equals $1$ at $y=\frac12$ and decreases as $y$ moves away from $\frac12$.
Since $\omega(\frac12)=0.775$, the pivot has threshold $\vartheta_1=0.225$, bit $1$ and default decision $1$, so it always joins.
A positive spoke of value at most $\frac16$ never joins.

\paragraph{Negative spokes.}
On negative spokes the probability of joining is tabulated.
The interval $[0,1]$ of the seed is divided into seven \emph{bins} by the six points $1-\omega(\tau)$, $\tau\in\{0.4,\,0.325,\,0.25,\,0.15,\,0.075,\,0.035\}$.

\begin{definition}[Membership table]\label{def:table}
A \emph{membership table} is a function $\mathsf p$ that assigns to every value $x\in[0,\frac78)$, bit $\alpha\in\{0,1\}$, rate $r\in[0,1]$, signal $\iota\in\{0,1\}$ and bin $k\in[7]$ a number $\mathsf p^{\iota}(x,\alpha,r;k)\in[0,1]$, such that
\begin{enumerate}[label=(\roman*)]
\item $\mathsf p^1(x,\alpha,r;k)=\mathsf p^0(x,\alpha,r;k)$ whenever $\alpha=0$ or $x>0.55$, that is, whenever the spoke is not active;
\item the domain $[0,\frac78)\times[0,1]$ of the pairs $(x,r)$ is divided into finitely many rectangles with rational corners, on each of which every function $(x,r)\mapsto\mathsf p^\iota(x,\alpha,r;k)$ is a polynomial with rational coefficients, of degree at most one in $x$ and at most one in $r$.
\end{enumerate}
\end{definition}

A vertex $w$ whose spoke is negative of value $x$ joins $C$ with probability $\mathsf p^{I_w}(x,A_w,r_w;k)$, where $k$ is the bin that contains the seed $Z$.
The particular table that we use is specified in Appendix~\ref{app:certificate}; the analysis in this section is valid for every membership table.

\paragraph{States.}
The decision of a vertex $w$ thus depends on the type of its spoke, on its bit, on its rate and signal, and on the seed.
We call $h_w:=(\text{type of }uw,\ A_w,\ r_w)$ the \emph{state} of $w$; a state is \emph{active}, respectively \emph{small}, if its spoke is.
For a state $h=(\sigma,y,\alpha,r)$, a signal $\iota\in\{0,1\}$ and a seed $Z$, let $p^\iota_h(Z)$ be the probability of joining: for $\sigma=-$ it is the table entry $\mathsf p^\iota(y,\alpha,r;k)$ with $k$ the bin of $Z$, and for $\sigma=+$ it is $\alpha$ if $Z\le\vartheta_y$ and $\xi_y$ if $Z>\vartheta_y$, for both values of $\iota$.
Put
\begin{equation}\label{eq:MP}
   P_h(Z):=p^1_h(Z)-p^0_h(Z),\quad M_h(Z):=p^0_h(Z)+r\,P_h(Z),
   \quad\text{so that}\quad p^{\iota}_h(Z)=M_h(Z)+(\iota-r)\,P_h(Z).
\end{equation}
Thus $P_h=0$ unless $h$ is active, and $M_h(Z)$ is the probability of joining given the seed when the signal has its mean value.
A bar denotes the average over the seed: $\overline{M_h}=\int_0^1M_h(Z)\,dZ$, $\overline{M_hM_{h'}}=\int_0^1M_h(Z)M_{h'}(Z)\,dZ$, and so on.
The whole procedure is summarized in Algorithm~\ref{alg:first-cluster}.

\begin{algorithm}[t]
\caption{Sampling a candidate first cluster}\label{alg:first-cluster}
\KwIn{An instance with masses $m$; a feasible solution $z$ with marginals $y$; a membership table $\mathsf p$.}
choose a pivot $u$ with probability $m_u/m(V)$ and an LP cluster $S\ni u$ with probability $z_S$; let $A_v\gets\mathbf 1[v\in S]$\;
compute $s_{uv}$, $s_{u\bullet}$, and for every vertex $w$ the raw rate $\hat r_w$ by~\eqref{eq:raw-rate}, the cutoff, and the rate $r_w$\;
\eIf{$s_{u\bullet}>0$}{
  choose the witness $v^*$ with probability $m_{v^*}s_{uv^*}/s_{u\bullet}$\;
  draw $U_0$ and the trials $(T_i,U_i)_{i=1}^{9}$; compute the raw signals $\hat I_w$ by~\ref{it:sign}--\ref{it:trials}\;
  $I_w\gets\hat I_w$ for the vertices $w$ that are not suppressed, and $I_w\gets0$ for the others\;
}{
  $I_w\gets0$ for all $w$\;
}
draw the seed $Z$ uniformly from $[0,1]$\;
independently for every $w\in V$, add $w$ to $C$ with probability $p^{I_w}_{h_w}(Z)$, where $h_w=(\text{type of }uw,A_w,r_w)$\;
\Return{$C$}\tcp*{$C$ always contains the pivot $u$}
\end{algorithm}

\begin{remark}\label{rem:compare-rule}
On positive spokes the rule resembles the conditional-affine rule of~\cite{eff_sep}: averaged over the seed, a vertex with $y>\frac12$ joins with probability $1$ if it lies in $S$ and with probability $\omega(y-\frac12)$ otherwise.
The difference is that the vertices do not decide independently given $S$: they share the seed, so the events that different vertices follow their bits are nested.
\end{remark}

\subsection{Joint signals}\label{sec:joint}

For vertices $w,w'$ let
\[
  r_{ww'}:=\E\bigl[I_wI_{w'}\mid u,S\bigr]
\]
be the probability that both signals are raised, which we call the \emph{joint rate} of $w$ and $w'$; in particular $r_{ww}=r_w$.
As for any two events, $\max\{0,r_w+r_{w'}-1\}\le r_{ww'}\le\min\{r_w,r_{w'}\}$.
The common trials give two further constraints.

\begin{lemma}[Joint signals]\label{lem:joint}
Let $uw$ and $uw'$ be active spokes of values $x$ and $x'$, where $w=w'$ is allowed. Then
\begin{equation}\label{eq:cap}
  r_{ww'}\ \le\ f_{\min\{K_x,K_{x'}\}}\Bigl(\min\Bigl\{1,\ \frac{y_{ww'}-y_{uww'}}{\max\{\rho_x,\rho_{x'}\}}\Bigr\}\Bigr),
\end{equation}
and
\begin{equation}\label{eq:cutcap}
  r_{ww'}=0\qquad\text{if}\quad y_{ww'}-y_{uww'}<\kappa_x+\kappa_{x'} .
\end{equation}
\end{lemma}
\begin{proof}
Since $I_w\le\hat I_w$, it suffices to bound the probability that $\hat I_w=\hat I_{w'}=1$, conditionally on $u$, $S$ and on the witness being a given vertex $v$; write $j=y_{uv}$.
We may assume $K_x\le K_{x'}$.
Then $N_x\le N_{x'}$ for every value of $U_0$, so both signals require that for every $i\le N_x$ the cluster $T_i$ contain $w$ and $w'$ and that $U_i\le(1-j)/\max\{1-j,\rho_x,\rho_{x'}\}$.
Let $\varsigma$ be the total weight of the LP clusters that contain $v,w,w'$ but not $u$; then $\varsigma\le1-j$ and $\varsigma\le y_{ww'}-y_{uww'}$.
Each trial meets these requirements with probability
\[
   \frac{\varsigma}{1-j}\cdot\frac{1-j}{\max\{1-j,\rho_x,\rho_{x'}\}}\ \le\ \min\Bigl\{1,\ \frac{y_{ww'}-y_{uww'}}{\max\{\rho_x,\rho_{x'}\}}\Bigr\},
\]
since the left side is a product of two numbers that are at most $1$, and equals $\varsigma/\max\{1-j,\rho_x,\rho_{x'}\}$.
Taking the expectation over $N_x$ as in Lemma~\ref{lem:g}, and using that $f_{K_x}$ is nondecreasing, gives~\eqref{eq:cap}.

For~\eqref{eq:cutcap}, suppose that both gates~\eqref{eq:gate} are passed for the witness $v$.
The families of LP clusters that contain $v$ and $w$ but not $u$, and $v$ and $w'$ but not $u$, have weights at least $\frac{1-j}2+\kappa_x$ and $\frac{1-j}2+\kappa_{x'}$, and both are contained in a family of weight $1-j$.
Their intersection therefore has weight at least $\kappa_x+\kappa_{x'}$; it consists of LP clusters that contain $w$ and $w'$ but not $u$, whose total weight is $y_{ww'}-y_{uww'}$.
Hence if $y_{ww'}-y_{uww'}<\kappa_x+\kappa_{x'}$, the two gates cannot both be passed, whatever the witness.
\end{proof}

\subsection{Paying for two small spokes}\label{sec:transfer}

The bound~\eqref{eq:cap} is useless when $w,w'$ form a negative pair of large value, since its right side may then be close to $1$.
For such pairs we move part of the cost from the pivot $u$ to other pivots.
With $a_0=1-\eta/(1-s_0)$ as in Table~\ref{tab:parameters}, let
\begin{equation}\label{eq:trunc}
  \tr_K(p):=\frac{(p-a_0^{K})_+}{1-a_0^{K}}\quad(K\in\{5,9\},\ 0\le p\le1),
  \qquad\qquad
  \beta(y):=0.19\cdot\mathbf 1[y\ge0.33].
\end{equation}

\begin{definition}[Credit and debit]\label{def:credit}
Let $w,w'$ be vertices.
\begin{enumerate}[label=(\alph*)]
\item The \emph{credit} at the pivot $u$ (and LP cluster $S$) is
\begin{equation}\label{eq:credit}
   \Cr_u(w,w'):=\frac{\theta\,\beta(y_{ww'})\,\tr_K(r_{ww'})}{\max\{0.001,\ \min\{x,x'\}\}\cdot\min\{r_w,r_{w'}\}},
\end{equation}
where $x=y_{uw}$, $x'=y_{uw'}$ and $K=\min\{K_x,K_{x'}\}$, if the pair $ww'$ is negative, both spokes $uw$ and $uw'$ are small, and $r_wr_{w'}>0$; otherwise $\Cr_u(w,w'):=0$.
Since the spokes are small, $K\in\{5,9\}$.
\item The \emph{debit} at a vertex $v$ is
\begin{equation}\label{eq:debit}
   \Db_v(w,w'):=\beta(y_{ww'})\,\tr_5\Bigl(\min\Bigl\{1,\ \frac{y_{vww'}}{\varrho_v(w,w')}\Bigr\}^{5}\Bigr),
   \quad \varrho_v(w,w'):=\max\{0.45,\ y_{vw}-\delta,\ y_{vw'}-\delta\},
\end{equation}
if the pair $ww'$ is negative and the pairs $vw$ and $vw'$ are positive with values smaller than $1-s_0+\delta=0.692$; otherwise $\Db_v(w,w'):=0$.
\end{enumerate}
\end{definition}

The credit will be subtracted from the cost accounted at the pivot $u$, and the debit added to the cost accounted when $v$ is the pivot.
The credit depends on $S$ through the rates; the debit depends only on the solution $z$.
The next lemma states that the credits are covered by the debits.
We write $\E_u$ for the expectation conditioned on the pivot being $u$.

\begin{lemma}[Transfer]\label{lem:transfer}
For all vertices $w,w'$,
\[
   \sum_{u\in V}m_u\,\E_u\bigl[\Cr_u(w,w')\bigr]\ \le\ \sum_{v\in V}m_v\,\Db_v(w,w').
\]
\end{lemma}
\begin{proof}
We may assume that $ww'$ is negative with $y_{ww'}\ge0.33$, since otherwise all credits vanish.
Fix a pivot $u$ and an LP cluster $S$ with $\Cr_u(w,w')\ne0$, and let $x,x',K$ be as in~\eqref{eq:credit}.
Then $r_w,r_{w'}>0$, so the spokes $uw,uw'$ are active and neither vertex is suppressed; hence $s_{u\bullet}>0$, $I_w=\hat I_w$ and $I_{w'}=\hat I_{w'}$.
For a vertex $v$ with $s_{uv}>0$ let $r^{(v)}$ be the probability that both signals are raised, conditionally on $u,S$ and on the witness being $v$.
Then $r_{ww'}=\sum_v(m_vs_{uv}/s_{u\bullet})\,r^{(v)}$, and since $\tr_K$ is convex,
\begin{equation}\label{eq:transfer-jensen}
   \tr_K(r_{ww'})\le\sum_{v}\frac{m_v\,s_{uv}}{s_{u\bullet}}\,\tr_K\bigl(r^{(v)}\bigr).
\end{equation}
Call $v$ a \emph{charged witness} for $(u,S)$ if $s_{uv}>0$ and $r^{(v)}>a_0^K$; only charged witnesses contribute to the right side of~\eqref{eq:transfer-jensen}.

\emph{The contribution of a charged witness is at most its debit.}
Let $v$ be a charged witness and put $j=y_{uv}$.
Both signals can be raised, so $vw$ and $vw'$ are positive by~\ref{it:sign} and $j>s_0$ by~\ref{it:range}, the spokes being small.
The LP clusters containing $v$ and $w$ either contain $u$, and then they are among the clusters containing $u$ and $w$, of weight $x\le\delta$, or they are among the clusters containing $v$ but not $u$, of weight $1-j$.
Hence
\begin{equation}\label{eq:vw-small}
  y_{vw}\le1-j+x<1-s_0+\delta,\qquad\text{and likewise}\qquad y_{vw'}<1-s_0+\delta ,
\end{equation}
so the debit $\Db_v(w,w')$ is given by the formula in~\eqref{eq:debit}.
The exponents $K_x,K_{x'}$ are integers, so the first $K$ trials are common to both signals.
In each of them the sampled cluster must contain $v$, $w$ and $w'$, and the denominator in~\ref{it:trials} is at least $\max\{1-j,0.45\}\ge\varrho_v(w,w')$, by~\eqref{eq:vw-small} and $\rho_x,\rho_{x'}\ge0.45$.
Consequently
\[
   r^{(v)}\le p^K,\qquad\text{where}\quad p:=\min\Bigl\{1,\ \frac{y_{vww'}}{\varrho_v(w,w')}\Bigr\}.
\]
Moreover $\tr_K(p^K)\le\tr_5(p^5)$: this is trivial if $K=5$ or $p\le a_0$, and for $K=9$ and $p>a_0$ it follows from the convexity of $q\mapsto q^{9/5}$ on $[a_0^5,1]$, which lies below its chord.
As $\tr_K$ is nondecreasing we conclude that
\begin{equation}\label{eq:charge-bound}
   \beta(y_{ww'})\,\tr_K\bigl(r^{(v)}\bigr)\le\Db_v(w,w').
\end{equation}

\emph{The pivots charging a given witness have large rates.}
Fix a vertex $v$, and let $\mathcal U_v$ be the set of pivots $u$ for which there is an LP cluster $S\ni u$ with $\Cr_u(w,w')\ne0$ such that $v$ is a charged witness for $(u,S)$; this set depends on the pair $w,w'$, which is fixed throughout the proof.
Let $u\in\mathcal U_v$, with $S$, $x$, $x'$, $K$ and $j=y_{uv}$ as above.
By Lemma~\ref{lem:g}, $g_w(v)\ge r^{(v)}>a_0^K$, and $g_w(v)$ is the $K_x$-th power of the argument of $f_{K_x}$ in~\eqref{eq:g}, with $K_x\ge K$. Hence that argument exceeds $a_0$:
\[
   y_{vw}-y_{uvw}\ >\ a_0\max\{1-j,\rho_x\}\ \ge\ a_0(1-j)\ \ge\ 1-j-\eta ,
\]
where the last step uses $1-j\le1-s_0$.
In words: of the LP clusters that contain $v$ but not $w$, those that avoid $u$ have total weight at most $\eta$.
Now let $u'$ be any element of $\mathcal U_v$.
The spoke $u'w$ is small, so of the LP clusters that contain $u'$ and $v$, whose weight is $y_{u'v}$, all but a weight $\delta$ do not contain $w$.
Combining the two statements, $y_{uu'}\ge y_{u'v}-\delta-\eta$.
Since $y_{u'v}>s_0$, property~\eqref{eq:comp} gives $s^\star(y_{uu'})\ge s(y_{u'v})$; and since $u'w$ is small, $u'$ is one of the vertices in the sum~\eqref{eq:sstar} defining $D_{uw}$.
Therefore
\[
   D_{uw}\ \ge\ R_v:=\sum_{u'\in\mathcal U_v}m_{u'}\,s(y_{u'v}),
\]
and $R_v>0$ because $u\in\mathcal U_v$ and $s(y_{uv})\ge s_{uv}>0$.
As $w$ is not suppressed, $s_{u\bullet}\,r_w>\theta\,D_{uw}\ge\theta R_v$. The same argument applies to $w'$, so
\begin{equation}\label{eq:rate-lower}
   s_{u\bullet}\cdot\min\{r_w,r_{w'}\}>\theta\,R_v\qquad\text{whenever $v$ is a charged witness for $(u,S)$.}
\end{equation}

\emph{Summation.}
Inserting~\eqref{eq:transfer-jensen}, \eqref{eq:charge-bound} and~\eqref{eq:rate-lower} into the definition~\eqref{eq:credit}, and using $s_{uv}\le s(y_{uv})$, we obtain for every $u$ and $S$
\[
   \Cr_u(w,w')\ \le\ \sum_{v:\ u\in\mathcal U_v}\frac{m_v\,s(y_{uv})}{R_v}\cdot\frac{\mathbf 1[A_w=A_{w'}=1]}{\max\{0.001,\min\{x,x'\}\}}\,\Db_v(w,w').
\]
Conditionally on the pivot being $u$, the event $A_w=A_{w'}=1$ has probability $y_{uww'}\le\min\{x,x'\}$.
Taking the expectation over $S$, multiplying by $m_u$ and summing over $u$ gives
\[
   \sum_{u}m_u\,\E_u\bigl[\Cr_u(w,w')\bigr]\ \le\ \sum_vm_v\,\Db_v(w,w')\sum_{u\in\mathcal U_v}\frac{m_u\,s(y_{uv})}{R_v}=\sum_{v:\ \mathcal U_v\ne\emptyset}m_v\,\Db_v(w,w'),
\]
which proves the lemma, since the debits are nonnegative.
\end{proof}

The proof shows why the sum defining $D_{uw}$ runs over all vertices $v$ with $vw$ small, irrespective of their bits: the quantity $R_v$ must not depend on the LP cluster $S$.

\subsection{The triangle test}\label{sec:triangle}

We now reduce the inequality $\E[\Sc(C)]\le0$ to an inequality that involves three vertices at a time.
The obstacle is that the rates of two vertices $v,w$ depend on the whole LP cluster $S$, through the witness.
We overcome it by letting the triangle $u,v,w$ choose the rates $r_v,r_w$ and the joint rate $r_{vw}$ adversarially, within the constraints proved in Lemma~\ref{lem:joint}.
The equation~\eqref{eq:raw-rate} that defines the rates is kept in the form of a multiplier term, and three kinds of inner products are added whose sums over the instance are squared norms.

\begin{definition}[Certificate]\label{def:certificate}
A \emph{certificate} consists of
\begin{itemize}
\item for every state $h$, two vectors $\vf_h$ and $\vg_h$ in real Hilbert spaces $\mathcal H_{\vf}$ and $\mathcal H_{\vg}$, and a real number $\lambda_h$;
\item for every type $(\sigma,y)$ of a pair, a vector $\vpsi_{(\sigma,y)}$ in a real Hilbert space $\mathcal H_{\vpsi}$;
\end{itemize}
such that the norms $\|\vf_h\|$, $\|\vg_h\|$ and the numbers $|\lambda_h|$ are bounded, $\lambda_h=0$ for every state that is not active, and $\lambda_h\le0$ for every small active state of rate $0$.
For a pair $e$ we write $\vpsi_e$ for the vector of its type.
\end{definition}

\begin{definition}[Triangle configuration]\label{def:configuration}
A \emph{triangle configuration} consists of three symbols $u,v,w$, of a type for each of the pairs $uv$, $uw$, $vw$, with values denoted $y_{uv}$, $y_{uw}$, $y_{vw}$, and of a number $y_{uvw}$ satisfying the local feasibility conditions~\eqref{eq:local-feas}.
\end{definition}

Every triple of vertices $(u,v,w)\in V^3$, with repetitions allowed, gives a triangle configuration by taking the types of its three pairs and its triple value.
For example, a triple with $v=w$ gives the configuration with $y_{vw}=1$ and $y_{uvw}=y_{uv}=y_{uw}$.

Fix a membership table, a certificate and a triangle configuration, in which we regard $u$ as the pivot.
Fix also a pair of bits $(\alpha,\alpha')\in\{0,1\}^2$, which play the roles of $A_v$ and $A_w$.
All the notions of Sections~\ref{sec:signals}--\ref{sec:transfer} that concern at most the three vertices $u,v,w$ are functions of this data: whether the spoke $uv$ is active (it must be negative of value at most $0.55$, with $\alpha=1$) or small, the weight $s_{uv}=\alpha\,s(y_{uv})$ of a positive spoke, and the number $g_w(v)$ of~\eqref{eq:g}, which depends on the three types, on $y_{uvw}$ and on $\alpha'$.
We call a triple of real numbers $(r_v,r_w,r_{vw})$ \emph{admissible} if
\begin{itemize}
\item $0\le r_v\le1$, and $r_v=0$ unless the spoke $uv$ is active; similarly for $r_w$;
\item $\max\{0,r_v+r_w-1\}\le r_{vw}\le\min\{r_v,r_w\}$;
\item if both spokes are active, then~\eqref{eq:cap} and~\eqref{eq:cutcap} hold, with $v,w$ in the roles of $w,w'$.
\end{itemize}
For an admissible triple, let $h_v=(\text{type of }uv,\alpha,r_v)$ and $h_w=(\text{type of }uw,\alpha',r_w)$ be the corresponding states, and define
\begin{align}
  J&:=\overline{M_{h_v}M_{h_w}}+(r_{vw}-r_vr_w)\,\overline{P_{h_v}P_{h_w}},\label{eq:J}\\
  \Lag_w(v)&:=\lambda_{h_w}\Bigl(s_{uv}\bigl(g_w(v)-r_w\bigr)-\theta\cdot\mathbf 1\bigl[uw\text{ and }vw\text{ are small, and }r_w=0\bigr]\cdot s^\star(y_{uv})\Bigr),\label{eq:Lag}\\
  \bit^{\alpha\alpha'}_u(v,w)&:=b_{vw}\bigl(\overline{M_{h_v}}+\overline{M_{h_w}}\bigr)-c_{vw}\,J
     +\ip{\vf_{h_v}}{\vf_{h_w}}+(r_{vw}-r_vr_w)\,\ip{\vg_{h_v}}{\vg_{h_w}}\notag\\
     &\qquad{}+\Lag_w(v)+\Lag_v(w)-\Cr_u(v,w).\label{eq:bit}
\end{align}
Here $\Lag_v(w)$ is defined by exchanging the roles of $(v,\alpha,r_v)$ and $(w,\alpha',r_w)$ in~\eqref{eq:Lag}, and $\Cr_u(v,w)$ is the expression~\eqref{eq:credit} evaluated at the numbers $r_v,r_w,r_{vw}$; it is nonzero only if $\alpha=\alpha'=1$.
Let
\[
   \Bit^{\alpha\alpha'}_u(v,w):=\sup\bigl\{\bit^{\alpha\alpha'}_u(v,w)\ :\ (r_v,r_w,r_{vw})\text{ admissible}\bigr\}.
\]
The supremum is taken over a nonempty set, because $(0,0,0)$ is admissible, and it is finite, because the certificate is bounded and the credit is nonnegative.
Finally, the \emph{triangle term} of the pivot $u$ is
\begin{align}
  \Tri_u(v,w):={}&y_{uvw}\,\Bit^{11}_u(v,w)+(y_{uv}-y_{uvw})\,\Bit^{10}_u(v,w)+(y_{uw}-y_{uvw})\,\Bit^{01}_u(v,w)\notag\\
  &{}+(1-y_{uv}-y_{uw}+y_{uvw})\,\Bit^{00}_u(v,w)
   +(y_{vw}-y_{uv}y_{uw})\,\ip{\vpsi_{uv}}{\vpsi_{uw}}+\Db_u(v,w).\label{eq:Tri}
\end{align}
The four coefficients are the probabilities of the four values of $(A_v,A_w)$ when $S$ is sampled from the pivot $u$; they are nonnegative by~\eqref{eq:local-feas}.
The debit $\Db_u(v,w)$ is~\eqref{eq:debit} with $u$ in the role of $v$.
The terms $\Tri_v(w,u)$ and $\Tri_w(u,v)$ are defined in the same way, with $v$ and $w$ respectively as the pivot.

\begin{lemma}[Triangle test]\label{lem:test}
Let a membership table and a certificate be given, and suppose that every triangle configuration satisfies
\begin{equation}\label{eq:cyclic}
   \Tri_u(v,w)+\Tri_v(w,u)+\Tri_w(u,v)\le0 .
\end{equation}
Then, for every instance with masses and every feasible solution of its cluster LP, the set $C$ returned by Algorithm~\ref{alg:first-cluster} satisfies $\E[\Sc(C)]\le0$.
\end{lemma}

\begin{proof}
Let $\X_v=\mathbf 1[v\in C]$.
By~\eqref{eq:score} and the choice of the pivot,
\begin{equation}\label{eq:test-start}
   2\,m(V)\,\E[\Sc(C)]=\sum_{u\in V}m_u\sum_{v,w\in V}m_vm_w\,\E_u\bigl[b_{vw}(\X_v+\X_w)-c_{vw}\X_v\X_w\bigr].
\end{equation}
We bound the inner expectation in three steps.
Fix a pivot $u$ and condition on the LP cluster $S$; this determines the bits, the rates $r_v$, the joint rates $r_{vw}$ and the states $h_v$ of all vertices.
For any two vertices $v,w$, equal or not, the triple $(r_v,r_w,r_{vw})$ is admissible for the configuration of $(u,v,w)$ and the bits $(A_v,A_w)$, by Lemma~\ref{lem:joint}.

\emph{Step 1: the expected cost given $S$.}
Given $S$, the signals and the seed, the vertices join independently, $v$ with probability $p^{I_v}_{h_v}(Z)=M_{h_v}(Z)+(I_v-r_v)P_{h_v}(Z)$ by~\eqref{eq:MP}.
The signals are independent of the seed, $\E[I_v\mid u,S]=r_v$ and $\E[(I_v-r_v)(I_w-r_w)\mid u,S]=r_{vw}-r_vr_w$.
Hence $\E[\X_v\mid u,S]=\overline{M_{h_v}}$, and for $v\ne w$, multiplying the two probabilities and averaging,
\[
  \E[\X_v\X_w\mid u,S]=\overline{M_{h_v}M_{h_w}}+(r_{vw}-r_vr_w)\,\overline{P_{h_v}P_{h_w}}=J ,
\]
where $J$ is the quantity~\eqref{eq:J} at the actual rates.
For $v=w$ the same computation gives $J=\E[(p^{I_v}_{h_v}(Z))^2\mid u,S]\le\E[p^{I_v}_{h_v}(Z)\mid u,S]=\E[\X_v\X_v\mid u,S]$; as $c_{vv}=6>0$, replacing the true value by $J$ can only increase the expression.
Therefore, for all $v,w$,
\begin{equation}\label{eq:test-step1}
   \E\bigl[b_{vw}(\X_v+\X_w)-c_{vw}\X_v\X_w\mid u,S\bigr]\le b_{vw}\bigl(\overline{M_{h_v}}+\overline{M_{h_w}}\bigr)-c_{vw}J .
\end{equation}

\emph{Step 2: adding nonnegative sums.}
Still for fixed $u$ and $S$, we claim that each of the following three sums is nonnegative:
\[
  \sum_{v,w}m_vm_w\ip{\vf_{h_v}}{\vf_{h_w}},\qquad
  \sum_{v,w}m_vm_w(r_{vw}-r_vr_w)\ip{\vg_{h_v}}{\vg_{h_w}},\qquad
  \sum_{v}m_v\,\Lag_w(v)\ \ \text{for each }w .
\]
The first is $\|\sum_vm_v\vf_{h_v}\|^2$, and the second is $\E\bigl[\|\sum_vm_v(I_v-r_v)\vg_{h_v}\|^2\mid u,S\bigr]$.
For the third, if $w$ is not active then $\lambda_{h_w}=0$.
If $w$ is active and not suppressed, then $\sum_vm_vs_{uv}(g_w(v)-r_w)=s_{u\bullet}(\hat r_w-r_w)=0$ by~\eqref{eq:raw-rate}; moreover the indicator in~\eqref{eq:Lag} vanishes, because a small spoke that is not suppressed has $r_w=\hat r_w>0$. So the sum is zero.
If $w$ is suppressed, then $uw$ is small, $r_w=0$, and the sum equals $\lambda_{h_w}\bigl(s_{u\bullet}\hat r_w-\theta D_{uw}\bigr)$ by~\eqref{eq:raw-rate} and~\eqref{eq:sstar}; the bracket is nonpositive by the definition of the cutoff, and $\lambda_{h_w}\le0$ for a small active state of rate $0$.
Adding these sums to~\eqref{eq:test-step1}, we obtain
\begin{equation}\label{eq:test-step2}
   \sum_{v,w}m_vm_w\,\E\bigl[b_{vw}(\X_v+\X_w)-c_{vw}\X_v\X_w\mid u,S\bigr]
   \le\sum_{v,w}m_vm_w\Bigl(\Bit^{A_vA_w}_u(v,w)+\Cr_u(v,w)\Bigr),
\end{equation}
where on the right $\Cr_u(v,w)$ is the credit at the actual rates, and where we used that $\bit^{A_vA_w}_u(v,w)$, evaluated at the actual admissible rates, is at most its supremum.

\emph{Step 3: averaging over $S$.}
Given the pivot $u$, the pair $(A_v,A_w)$ takes its four possible values with the probabilities that appear as coefficients in~\eqref{eq:Tri}.
Let $\mathbf d_v$ be the vector indexed by the LP clusters $T$ with coordinates $\sqrt{z_T}\,\mathbf 1[v\in T]$; then $\ip{\mathbf d_v}{\mathbf d_w}=y_{vw}$ and $\|\mathbf d_u\|=1$, so
\[
  \sum_{v,w}m_vm_w\,(y_{vw}-y_{uv}y_{uw})\,\ip{\vpsi_{uv}}{\vpsi_{uw}}
  =\Bigl\|\sum_vm_v\,\vpsi_{uv}\otimes\bigl(\mathbf d_v-y_{uv}\mathbf d_u\bigr)\Bigr\|^2\ \ge0 .
\]
Taking the expectation of~\eqref{eq:test-step2} over $S$ and adding this sum gives
\[
  \sum_{v,w}m_vm_w\,\E_u\bigl[b_{vw}(\X_v+\X_w)-c_{vw}\X_v\X_w\bigr]
  \le\sum_{v,w}m_vm_w\Bigl(\Tri_u(v,w)-\Db_u(v,w)+\E_u\bigl[\Cr_u(v,w)\bigr]\Bigr).
\]
Multiply by $m_u$ and sum over $u$. By Lemma~\ref{lem:transfer}, applied to each pair $(v,w)$, the credits are covered by the debits, and by~\eqref{eq:test-start}
\begin{align*}
   2\,m(V)\,\E[\Sc(C)]&\le\sum_{u,v,w\in V}m_um_vm_w\,\Tri_u(v,w)\\
   &=\frac13\sum_{u,v,w\in V}m_um_vm_w\Bigl(\Tri_u(v,w)+\Tri_v(w,u)+\Tri_w(u,v)\Bigr)\le0,
\end{align*}
where the equality holds because the three sums over all ordered triples coincide, and the last inequality is~\eqref{eq:cyclic} for the configuration of each triple.
\end{proof}

\subsection{The certificate and the proof of Theorem~\ref{thm:first}}\label{sec:first-proof}

\begin{lemma}[Triangle certificate]\label{lem:certificate}
There exist a membership table and a certificate for which inequality~\eqref{eq:cyclic} holds for every triangle configuration.
\end{lemma}

The table and the certificate are given by a file of rational numbers that accompanies the paper.
Appendix~\ref{app:certificate} describes them completely and proves Lemma~\ref{lem:certificate}; the proof is computer-assisted and uses integer arithmetic only, with all roundings directed so as to preserve the inequalities.

\begin{proof}[Proof of Theorem~\ref{thm:first}]
Run Algorithm~\ref{alg:first-cluster} with the membership table of Lemma~\ref{lem:certificate}.
By Lemma~\ref{lem:test}, $\E[\Sc(C)]\le0$, so some outcome has $\Sc(C)\le0$.
The set $C$ contains the pivot, and $\Sc^0(C)\le\Sc(C)\le0$ by Lemma~\ref{lem:normalize}, which is~\eqref{eq:goal}.

Suppose now that the masses are rational and that $z$ is explicitly given; we find such a set deterministically.
Given the pivot $u$ and the LP cluster $S$, all the quantities $s_{uv}$, $g_w(v)$, $\hat r_w$, $D_{uw}$ and $r_w$ are rational numbers computable in polynomial time: the powers in~\eqref{eq:fK} are at most ninth powers, and $K_x$ is a rational function of $x$.
Call \emph{common randomness} the choice of $u$, $S$, the witness, the numbers $U_0,\dots,U_9$, the clusters $T_1,\dots,T_9$ and the seed $Z$.
The procedure depends on $U_0$ only through the comparisons with the fractional parts of the numbers $K_x$ of the active spokes, on $U_i$ only through the comparisons with the thresholds in~\ref{it:trials}, and on $Z$ only through the comparisons with the thresholds $\vartheta_y$ and the six bin boundaries.
Each of these numbers may therefore be replaced by the index of one of at most $n+7$ intervals.
This makes the common randomness a random variable with a number of values polynomial in $n$ and in the number of LP clusters, whose probabilities are rational and computable.

Conditionally on a value $\varpi$ of the common randomness, the signals are determined and the vertices join independently, $v$ with a rational probability $\pi_v$ given by the table or by the rule for positive spokes; here $\pi_u=1$.
Hence
\[
  \E[\Sc(C)\mid\varpi]=\frac12\sum_{v\ne w}m_vm_w\bigl[b_{vw}(\pi_v+\pi_w)-c_{vw}\pi_v\pi_w\bigr],
\]
the terms with $v=w$ being identically zero.
Since $\E[\Sc(C)]\le0$, some value $\varpi$ of positive probability has $\E[\Sc(C)\mid\varpi]\le0$, and we find it by enumeration.
The displayed expression is affine in each $\pi_v$ separately, so we may process the vertices other than $u$ one at a time and replace $\pi_v$ by $0$ or by $1$ without increasing it.
At the end the numbers $\pi_v$ are the indicator of a set $C\ni u$ with $\Sc(C)\le0$.
\end{proof}

\section{Hardness of approximation}\label{sec:hardness}

In this section all instances have unit masses, and the signs are the original signs of the instance.
We first restate the Unique Games Conjecture formally.

A \emph{Unique Games instance} $\mathcal U$ consists of a bipartite multigraph with vertex classes $\mathcal A$ (the \emph{left} vertices) and $\mathcal B$ (the \emph{right} vertices), of an integer $R\ge1$, and of a permutation $\pi_e$ of $[R]$ for every edge $e$.
A \emph{labeling} assigns an element of $[R]$ to every vertex; it \emph{satisfies} an edge $e$ between $a\in\mathcal A$ and $b\in\mathcal B$ if $\pi_e$ maps the label of $a$ to the label of $b$.
The \emph{value} $\operatorname{val}(\mathcal U)$ is the maximum, over all labelings, of the fraction of satisfied edges.
The instance is \emph{biregular of degree $\Delta$} if every vertex lies in exactly $\Delta$ edges; then $|\mathcal A|=|\mathcal B|$.

\paragraph{Unique Games Conjecture~\cite{Khot02}.}
\emph{For all $\epsilon_c,\epsilon_s>0$ there is an integer $R$ such that it is NP-hard to distinguish Unique Games instances $\mathcal U$ with label set $[R]$ and $\operatorname{val}(\mathcal U)\ge1-\epsilon_c$ from those with $\operatorname{val}(\mathcal U)\le\epsilon_s$.}

\medskip
We prove the following precise form of Theorem~\ref{thm:hardness-intro}.

\begin{theorem}\label{thm:hardness}
Assume the Unique Games Conjecture, and let $1\le c<c_3$, where $c_3=\frac32\bigl(1-\frac{\arcsin(3/4)}{\pi}\bigr)$.
There are a constant $D$ and a deterministic polynomial-time reduction that maps instances of an NP-hard problem to triples $(G,z,q)$, where $G$ is an instance of \mindisagree{} whose graph of positive pairs is regular of degree $3(D-1)$, and $z$ and $q$ are optimal solutions of the cluster LP~\eqref{eq:cluster-primal} of $G$ and of its dual~\eqref{eq:cluster-dual}, together with a number $T$, such that \yes{} instances are mapped to instances with $\OPT(G)\le T$ and \no{} instances to instances with $\OPT(G)\ge cT$.
\end{theorem}

The instances are built from $3$-uniform hypergraphs, as in~\cite{Cao+24}.
Section~\ref{sec:hosts} relates the optimum of such an instance to a purely combinatorial quantity of the hypergraph.
Section~\ref{sec:profile} introduces the Gaussian function that governs the hard hypergraphs.
Section~\ref{sec:promises} states the hardness result for hypergraphs and derives Theorem~\ref{thm:hardness} from it, and Sections~\ref{sec:gauss}--\ref{sec:host-proof} prove it.

\subsection{Hosts, assignments and loads}\label{sec:hosts}

A \emph{host} is a $3$-uniform hypergraph $\mathcal H=(X,\mathcal E)$: $X$ is a finite set whose elements we call \emph{sites}, and $\mathcal E$ is a set of three-element subsets of $X$, called \emph{triples}.
We write $N=|X|$ and $M=|\mathcal E|$.
The host is \emph{$D$-regular} if every site lies in exactly $D$ triples; then $M=ND/3$.
Its \emph{incidence graph} is the bipartite graph with vertex classes $X$ and $\mathcal E$ in which a site is adjacent to the triples that contain it; the \emph{incidence girth} of $\mathcal H$ is the length of a shortest cycle of this graph.
If the incidence girth is greater than $4$, two distinct triples share at most one site.

The instance $G_{\mathcal H}=(V,E^+)$ associated with a host has the triples as vertices, $V=\mathcal E$, and two triples form a positive pair if and only if they share a site.
The \emph{star} of a site $x$ is the set of all triples that contain $x$, and a \emph{sub-star} at $x$ is a subset of its star.
An \emph{assignment} is a map that sends every triple to one of its three sites, its \emph{owner}; the \emph{load} $a_x$ of a site $x$ is the number of triples it owns.
We define
\begin{equation}\label{eq:sq}
  \operatorname{sq}(\mathcal H):=\max\Bigl\{\sum_{x\in X}a_x^2\ :\ (a_x)_{x\in X}\text{ are the loads of an assignment}\Bigr\}.
\end{equation}

\begin{lemma}[Clusterings and assignments]\label{lem:assign}
Let $\mathcal H$ be a $D$-regular host of incidence girth greater than $6$.
Then every vertex of $G_{\mathcal H}$ has positive degree $3(D-1)$, we have $|E^+|=N\binom D2$, and
\begin{equation}\label{eq:opt-loads}
   \OPT(G_{\mathcal H})=|E^+|-\frac12\bigl(\operatorname{sq}(\mathcal H)-M\bigr).
\end{equation}
Moreover, $\gain(S)\le\frac{D-1}2|S|$ for every set $S$ of triples.
\end{lemma}
\begin{proof}
A triple shares each of its three sites with $D-1$ other triples, and these $3(D-1)$ triples are distinct because two triples share at most one site.
For the same reason every positive pair shares exactly one site, so the positive pairs are in bijection with the pairs of triples in a common star, and $|E^+|=N\binom D2$.

Let $S$ be a set of triples that contains a positive pair, sharing the site $x$ say, and let $S_x$ be the set of triples of $S$ that contain $x$; thus $|S_x|\ge2$.
A triple $t\in S\setminus S_x$ shares a site with at most one triple of $S_x$: if it met two of them, $t_1$ and $t_2$, in sites $a$ and $b$, then $a\ne b$, since $t_1$ and $t_2$ have only $x$ in common, and $t,a,t_1,x,t_2,b$ would be a cycle of length $6$ in the incidence graph.
Hence $t$ forms at most one positive pair and at least $|S_x|-1\ge1$ negative pairs with $S_x$, and therefore
\begin{equation}\label{eq:host-split}
   e^+(S_x,S\setminus S_x)\le e^-(S_x,S\setminus S_x).
\end{equation}
This means that splitting $S$ into $S_x$ and $S\setminus S_x$ does not decrease the total gain~\eqref{eq:gain} and, if $S$ is a cluster of a clustering, does not increase the cost.

Starting from an arbitrary set $S$, split off sub-stars in this way as long as some part that is not a sub-star contains a positive pair, and finally split the parts without positive pairs into singletons.
The total gain does not decrease.
The result is a partition of $S$ into sub-stars; a sub-star with $s\le D$ triples has gain $\binom s2\le\frac{D-1}2s$.
This proves the last assertion.

Apply the same operations to every cluster of an optimal clustering.
We obtain an optimal clustering in which every cluster is a sub-star.
Choose for every cluster a site at which it is a sub-star (for a cluster with a single triple, any of its three sites), and merge the clusters with the same site; this does not increase the cost, because all the pairs between sub-stars at the same site are positive.
Letting the owner of a triple be the site of its cluster, the clustering now consists of the nonempty sets of triples with a common owner, for some assignment.
Conversely every assignment gives such a clustering.
Its clusters contain no negative pair and $\sum_x\binom{a_x}2$ positive pairs, so its cost is $|E^+|-\sum_x\binom{a_x}2=|E^+|-\frac12(\sum_xa_x^2-M)$, and~\eqref{eq:opt-loads} follows by maximizing over the assignments.
\end{proof}

\begin{lemma}[The cluster LP of a host]\label{lem:host-lp}
Let $\mathcal H$ be a $D$-regular host of incidence girth greater than $6$, with $D\ge2$.
Then $\LPopt(G_{\mathcal H})=\frac23|E^+|$.
The solution that gives value $\frac13$ to every star is optimal for~\eqref{eq:cluster-primal}, and the vector with all coordinates equal to $D-1$ is optimal for the dual~\eqref{eq:cluster-dual}.
\end{lemma}
\begin{proof}
Every triple lies in three stars, so the first solution is feasible.
Two triples that form a positive pair lie together in exactly one star, and two triples that form a negative pair in none; hence $y_e=\frac13$ on positive pairs and $y_e=0$ on negative pairs, and the value is $\frac23|E^+|$ by~\eqref{eq:lp-pairs}.
For the dual, \eqref{eq:cost-gain} and Lemma~\ref{lem:assign} give $\cost(S)=\frac{3(D-1)}2|S|-\gain(S)\ge(D-1)|S|$ for every $S$, so the constant vector $D-1$ is feasible.
Its value is $(D-1)M=(D-1)\frac{ND}3=\frac23|E^+|$.
\end{proof}

By Lemma~\ref{lem:assign}, the optimum of $G_{\mathcal H}$ is governed by how unevenly the triples can be distributed among the sites.
If a third of the sites can own almost all triples, then $\operatorname{sq}(\mathcal H)$ is about $\frac N3(3M/N)^2=\frac13ND^2$ and the optimum is about $\frac23|E^+|$, the value of the cluster LP.
Our hard instances are hosts in which this is either the case, or far from being the case.

\subsection{The Gaussian profile}\label{sec:profile}

Let $\Phi$ and $\varphi$ denote the distribution function and the density of the standard normal distribution.
Let $g_1,g_2,g_3$ be jointly Gaussian random variables, each standard normal, with pairwise correlations $-\frac12$; equivalently, $g_1+g_2+g_3=0$.
For $p_1,p_2,p_3\in(0,1)$ define
\begin{equation}\label{eq:Lambda}
   \Lambda(p_1,p_2,p_3):=\Pr\bigl[g_i\le\Phi^{-1}(p_i)\text{ for }i=1,2,3\bigr],
   \qquad\Lambda(p):=\Lambda(p,p,p),
\end{equation}
and extend $\Lambda$ to $[0,1]^3$ by continuity.
Thus $\Lambda(p)$ is the probability that the largest of the three variables is at most the $p$-quantile of the normal distribution.
Let also
\begin{equation}\label{eq:h}
   h(t):=\bigl(2\Phi(\sqrt3\,t)-1\bigr)_+\qquad(t\in\R),
   \qquad\qquad
   \nu:=\frac{\arcsin(3/4)}{\pi}=0.2699\ldots
\end{equation}

\begin{lemma}[Profile]\label{lem:profile}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $p\in[0,1]$, $\Lambda(p)=3\int_0^ph\bigl(\Phi^{-1}(q)\bigr)\,dq$. In particular $\Lambda$ is convex on $[0,1]$, with $\Lambda(0)=0$, $\Lambda(1)=1$ and derivative between $0$ and $3$.
\item $\E\bigl[h(g_1)^2\bigr]=\nu$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $g_2=-\frac12g_1+\frac{\sqrt3}2\tilde g$ and $g_3=-\frac12g_1-\frac{\sqrt3}2\tilde g$, where $\tilde g$ is a standard normal variable independent of $g_1$.
Given $g_1=t$, the variable $g_1$ is the largest of the three if and only if $|\tilde g|\le\sqrt3\,t$, which has probability $h(t)$.
The three events ``$g_i$ is the largest'' are equally likely and partition the probability space up to a null set, so for every real $a$
\[
   \Pr\bigl[\max\{g_1,g_2,g_3\}\le a\bigr]=3\Pr\bigl[g_1\text{ is the largest and }g_1\le a\bigr]=3\int_{-\infty}^a\varphi(t)\,h(t)\,dt .
\]
Substituting $t=\Phi^{-1}(q)$ gives the formula in~(a). The integrand is nondecreasing in $q$ and takes values in $[0,1]$, which gives the remaining assertions; $\Lambda(1)=1$ is clear from the definition.

For (b), let $\tilde g',\tilde g''$ be standard normal variables, independent of each other and of $g_1$.
Given $g_1=t$, the expectation of the sign of $\sqrt3t+\tilde g'$ is $2\Phi(\sqrt3t)-1$, an odd function of $t$ whose positive part is $h$.
Hence
\[
  \E\bigl[\operatorname{sign}(\sqrt3g_1+\tilde g')\operatorname{sign}(\sqrt3g_1+\tilde g'')\bigr]=\E\bigl[(2\Phi(\sqrt3g_1)-1)^2\bigr]=2\,\E\bigl[h(g_1)^2\bigr].
\]
The two variables $\sqrt3g_1+\tilde g'$ and $\sqrt3g_1+\tilde g''$ are centered Gaussians with correlation $\frac34$, so their signs differ with probability $\arccos(\frac34)/\pi$ and the left side equals $1-\frac2\pi\arccos\frac34=\frac2\pi\arcsin\frac34$.
\end{proof}

\subsection{Hard hosts}\label{sec:promises}

\begin{theorem}[Hard hosts]\label{thm:host}
Assume the Unique Games Conjecture.
For every sufficiently small $\zeta>0$ and all integers $r\ge3$ and $D_0\ge2$ there is an integer $D\ge D_0$ such that it is NP-hard to distinguish the following two cases, given a $D$-regular host $\mathcal H$ with $N$ sites and incidence girth greater than $2r$.
\begin{description}
\item[\yes:] There is a set of $N/3$ sites that contains exactly one site of at least a $1-\zeta$ fraction of the triples.
\item[\no:] For every $p\in[0,1]$, every set of sites of density $p$ (that is, of size $pN$) contains all three sites of at least a $\Lambda(p)-\zeta$ fraction of the triples.
\end{description}
\end{theorem}

The two cases exclude each other when $\zeta<\frac12\Lambda(\frac23)$: in the first case, the complement of the given set has density $\frac23$ and contains all three sites of at most a $\zeta$ fraction of the triples.
The proof of Theorem~\ref{thm:host} occupies the rest of the section.
We first show how it implies the hardness of \mindisagree.

\begin{proof}[Proof of Theorem~\ref{thm:hardness} from Theorem~\ref{thm:host}]
Let $\zeta>0$ and $D_0\ge2$ be constants to be chosen, apply Theorem~\ref{thm:host} with $r=3$, and map a host $\mathcal H$ to the instance $G_{\mathcal H}$ together with the solutions of Lemma~\ref{lem:host-lp}.
By Lemma~\ref{lem:assign} the graph of positive pairs is regular of degree $3(D-1)$.
We estimate $\operatorname{sq}(\mathcal H)$ in the two cases and use~\eqref{eq:opt-loads}; recall that $|E^+|=\frac12ND(D-1)$ and $M=\frac13ND$.

\emph{The \yes{} case.}
Let $X_0$ be the set of $N/3$ sites of the hypothesis, and consider an assignment in which every triple that contains exactly one site of $X_0$ is owned by that site.
The loads of the sites of $X_0$ add up to at least $(1-\zeta)M$, so by the Cauchy--Schwarz inequality
\[
  \operatorname{sq}(\mathcal H)\ \ge\ \sum_{x\in X_0}a_x^2\ \ge\ \frac{\bigl((1-\zeta)M\bigr)^2}{N/3}=\frac{(1-\zeta)^2}3\,ND^2 ,
\]
and hence, by~\eqref{eq:opt-loads},
\[
  \OPT(G_{\mathcal H})\le T:=|E^+|\Bigl(1-\frac{(1-\zeta)^2D-1}{3(D-1)}\Bigr).
\]

\emph{The \no{} case.}
Consider any assignment and order the sites so that the loads are nonincreasing, $a_1\ge a_2\ge\dots\ge a_N$.
The triples owned by the first $j$ sites contain one of these sites, so none of them is contained in the set of the remaining $N-j$ sites, which has density $1-j/N$.
By the hypothesis,
\begin{equation}\label{eq:prefix}
  \sum_{i\le j}a_i\le M\bigl(\bar\Lambda(j/N)+\zeta\bigr)\quad\text{for }j=0,1,\dots,N,\qquad\text{where}\quad\bar\Lambda(s):=1-\Lambda(1-s).
\end{equation}
By Lemma~\ref{lem:profile}(a), $\bar\Lambda(s)=3\int_0^sh(\Phi^{-1}(1-q))\,dq$, and the integrand is nonincreasing in $q$ with values in $[0,1]$.
Let
\[
   b_i:=M\bigl(\bar\Lambda(i/N)-\bar\Lambda((i-1)/N)\bigr)=D\cdot N\int_{(i-1)/N}^{i/N}h\bigl(\Phi^{-1}(1-q)\bigr)\,dq\qquad(i\in[N]).
\]
Thus $b_i/D$ is the average of $h(\Phi^{-1}(1-q))$ over an interval of length $1/N$; the sequence $(b_i)$ is nonincreasing, $0\le b_i\le D$, and by~\eqref{eq:prefix} the partial sums $\Sigma_j:=\sum_{i\le j}(a_i-b_i)$ are at most $\zeta M$ (and $\Sigma_0=0$).
Put $w_i:=a_i+b_i$ and $w_{N+1}:=0$; the sequence $(w_i)$ is nonnegative and nonincreasing with $w_1\le2D$.
Summation by parts gives
\[
  \sum_{i=1}^N(a_i^2-b_i^2)=\sum_{i=1}^N(\Sigma_i-\Sigma_{i-1})\,w_i=\sum_{j=1}^N\Sigma_j\,(w_j-w_{j+1})\le\zeta M\,w_1\le2\zeta DM .
\]
By Jensen's inequality, $(b_i/D)^2$ is at most the average of $h(\Phi^{-1}(1-q))^2$ over the same interval, so
\[
  \sum_{i=1}^Nb_i^2\le D^2N\int_0^1h\bigl(\Phi^{-1}(1-q)\bigr)^2\,dq=ND^2\,\E\bigl[h(g_1)^2\bigr]=\nu\,ND^2
\]
by Lemma~\ref{lem:profile}(b). Hence $\operatorname{sq}(\mathcal H)\le(\nu+\frac23\zeta)ND^2$, and by~\eqref{eq:opt-loads}
\[
   \OPT(G_{\mathcal H})\ \ge\ |E^+|-\frac12\Bigl(\nu+\frac23\zeta\Bigr)ND^2=|E^+|\Bigl(1-\Bigl(\nu+\frac23\zeta\Bigr)\frac{D}{D-1}\Bigr).
\]

\emph{Conclusion.}
As $\zeta\to0$ and $D\to\infty$, the ratio between the lower bound of the \no{} case and the number $T$ tends to $(1-\nu)/(2/3)=c_3$.
Since $c<c_3$, we can fix $\zeta$ and $D_0$ such that this ratio is at least $c$ for every $D\ge D_0$.
\end{proof}

\subsection{A Gaussian inequality for three negatively correlated vectors}\label{sec:gauss}

The source of the function $\Lambda$ in Theorem~\ref{thm:host} is the following inequality.
For a common correlation $\rho\ge0$ in place of $-\frac12$, the reverse inequality is the theorem of~\citet{IsakssonMossel12}; \citet{neeman} proved it for arbitrary nonnegative correlations by a semigroup argument, which we adapt.

\begin{lemma}[Gaussian comparison]\label{lem:gauss}
Let $d\ge1$, and let $\mathbf x_1,\mathbf x_2,\mathbf x_3$ be jointly Gaussian random vectors in $\R^d$, each with the standard Gaussian distribution, such that $\E[\mathbf x_i\mathbf x_j^{\mathsf T}]=-\frac12I_d$ for $i\ne j$.
Then for all measurable functions $f_1,f_2,f_3:\R^d\to[0,1]$,
\[
   \E\Bigl[\prod_{i=1}^3f_i(\mathbf x_i)\Bigr]\ \ge\ \Lambda\bigl(\E f_1(\mathbf x_1),\,\E f_2(\mathbf x_2),\,\E f_3(\mathbf x_3)\bigr).
\]
\end{lemma}
\begin{proof}
\emph{Step 1: a nondegenerate comparison function.}
Fix $-\frac12<\rho<0$, let $\mathsf R$ be the $3\times3$ matrix with ones on the diagonal and $\rho$ elsewhere, which is positive definite, and let $(g^\rho_1,g^\rho_2,g^\rho_3)$ be a centered Gaussian vector with covariance $\mathsf R$.
Define $\Lambda_\rho(p_1,p_2,p_3):=\Pr[g^\rho_i\le\Phi^{-1}(p_i)\text{ for all }i]$, a smooth function on $(0,1)^3$ that extends continuously to $[0,1]^3$.
For a point $p\in(0,1)^3$ write $a_i=\Phi^{-1}(p_i)$ and $\phi_i=\varphi(a_i)>0$, and let $\partial_i$ and $\partial_{ij}$ denote the partial derivatives of $\Lambda_\rho$ with respect to the variables $p_i$.
Differentiating the distribution function of the vector gives
\[
   \partial_i\Lambda_\rho(p)=\Pr\bigl[g^\rho_j\le a_j\text{ for }j\ne i\ \big|\ g^\rho_i=a_i\bigr].
\]
This conditional probability is nondecreasing in each $a_j$, $j\ne i$, so $\partial_{ij}\Lambda_\rho\ge0$ for $i\ne j$.
Moreover, given $g^\rho_i=a_i$ the vector $(g^\rho_j-\rho\,a_i)_{j\ne i}$ has a distribution that does not depend on $a_i$, so $\partial_i\Lambda_\rho$ depends on $(a_1,a_2,a_3)$ only through the differences $a_j-\rho\,a_i$, $j\ne i$.
It is therefore unchanged when $a_i$ increases at unit rate and each $a_j$, $j\ne i$, increases at rate $\rho$. Since $\partial/\partial a_j=\phi_j\,\partial/\partial p_j$, this says that
\begin{equation}\label{eq:kernel}
   \sum_{j=1}^3\mathsf M_{ij}\,\phi_j=0\quad\text{for }i=1,2,3,\qquad\text{where}\quad\mathsf M_{ij}:=\mathsf R_{ij}\,\partial_{ij}\Lambda_\rho(p).
\end{equation}
The symmetric matrix $\mathsf M=\mathsf M(p)$ has nonpositive off-diagonal entries, because $\rho<0$.
Together with~\eqref{eq:kernel} this implies that $\mathsf M$ is positive semidefinite: for every $\beta\in\R^3$,
\begin{equation}\label{eq:M-psd}
   \beta^{\mathsf T}\mathsf M\beta=\sum_{i<j}(-\mathsf M_{ij})\,\phi_i\phi_j\Bigl(\frac{\beta_i}{\phi_i}-\frac{\beta_j}{\phi_j}\Bigr)^2\ \ge0,
\end{equation}
as one checks by expanding the squares and using~\eqref{eq:kernel} to express the diagonal entries.

\emph{Step 2: monotonicity along the Ornstein--Uhlenbeck semigroup.}
Let now $\mathbf x_1^\rho,\mathbf x_2^\rho,\mathbf x_3^\rho$ be jointly Gaussian standard vectors in $\R^d$ with $\E[\mathbf x_i^\rho(\mathbf x_j^\rho)^{\mathsf T}]=\rho I_d$ for $i\ne j$, and let $f_1,f_2,f_3:\R^d\to[\epsilon,1-\epsilon]$ be measurable, for some $0<\epsilon<\frac12$.
For $t\ge0$ let $P_tf(x):=\E f\bigl(e^{-t}x+\sqrt{1-e^{-2t}}\,\mathbf z\bigr)$, where $\mathbf z$ is a standard Gaussian vector in $\R^d$.
For $t>0$ the functions $u_i:=P_tf_i$ are smooth with bounded derivatives, take values in $[\epsilon,1-\epsilon]$, and satisfy $\partial_tu_i=\nabla^2u_i-x\cdot\nabla u_i$, where $\nabla^2$ is the Laplacian.
Consider
\[
   F(t):=\E\Bigl[\Lambda_\rho\bigl(u_1(\mathbf x_1^\rho),u_2(\mathbf x_2^\rho),u_3(\mathbf x_3^\rho)\bigr)\Bigr].
\]
The Gaussian vector $(\mathbf x_1^\rho,\mathbf x_2^\rho,\mathbf x_3^\rho)\in\R^{3d}$ is the stationary distribution of the diffusion with generator $\mathsf L=\sum_{i,j}\mathsf R_{ij}\,\nabla_i\cdot\nabla_j-\sum_i\mathbf x_i\cdot\nabla_i$, where $\nabla_i$ is the gradient in the $i$th block of variables; consequently $\E[\mathsf L\Psi]=0$ for every smooth function $\Psi$ with bounded derivatives.
Applying this to $\Psi=\Lambda_\rho(u_1,u_2,u_3)$, in which $u_i$ depends only on the $i$th block, the chain rule gives
\[
   0=\E\Bigl[\sum_i\partial_i\Lambda_\rho\cdot\bigl(\nabla^2u_i-\mathbf x^\rho_i\cdot\nabla u_i\bigr)\Bigr]+\E\Bigl[\sum_{i,j}\mathsf M_{ij}\,\ip{\nabla u_i}{\nabla u_j}\Bigr],
\]
where all functions are evaluated at the points $\mathbf x_i^\rho$ and $\mathsf M$ at the point $(u_1,u_2,u_3)$.
The first expectation is $F'(t)$. The second is nonnegative by~\eqref{eq:M-psd}, applied to each of the $d$ coordinates of the gradients.
Hence $F$ is nonincreasing on $(0,\infty)$.
As $t\to\infty$, $u_i\to\E f_i$ pointwise; as $t\to0$, $u_i(\mathbf x^\rho_i)\to f_i(\mathbf x^\rho_i)$ in $L^2$.
Since $\Lambda_\rho$ is bounded and continuous, we conclude that
\begin{equation}\label{eq:gauss-rho}
   \E\Bigl[\Lambda_\rho\bigl(f_1(\mathbf x_1^\rho),f_2(\mathbf x_2^\rho),f_3(\mathbf x_3^\rho)\bigr)\Bigr]\ \ge\ \Lambda_\rho\bigl(\E f_1,\E f_2,\E f_3\bigr).
\end{equation}

\emph{Step 3: indicators.}
Let $B_1,B_2,B_3\subseteq\R^d$ be measurable, and apply~\eqref{eq:gauss-rho} to $f_i=\epsilon+(1-2\epsilon)\mathbf 1_{B_i}$.
Letting $\epsilon\to0$ and using the continuity of $\Lambda_\rho$ on $[0,1]^3$, we find that~\eqref{eq:gauss-rho} holds for $f_i=\mathbf 1_{B_i}$.
At a point with coordinates in $\{0,1\}$ the function $\Lambda_\rho$ equals the product of its arguments, so
\begin{equation}\label{eq:gauss-sets}
  \Pr\bigl[\mathbf x^\rho_i\in B_i\text{ for all }i\bigr]\ \ge\ \Lambda_\rho\bigl(\Pr[\mathbf x_1^\rho\in B_1],\Pr[\mathbf x_2^\rho\in B_2],\Pr[\mathbf x_3^\rho\in B_3]\bigr).
\end{equation}

\emph{Step 4: the limit $\rho\to-\frac12$.}
Let $\mathbf x_1,\mathbf x_2,\mathbf x_3$ be as in the statement, and let $\mathbf z_1,\mathbf z_2,\mathbf z_3$ be independent standard Gaussian vectors, independent of them.
For $0<\eta<1$ the vectors $\sqrt{1-\eta^2}\,\mathbf x_i+\eta\,\mathbf z_i$ are standard, with pairwise correlation $\rho=-\frac12(1-\eta^2)\in(-\frac12,0)$, so~\eqref{eq:gauss-sets} applies to them.
As $\eta\to0$, the indicator of the event $\sqrt{1-\eta^2}\,\mathbf x_i+\eta\,\mathbf z_i\in B_i$ converges in $L^1$ to that of $\mathbf x_i\in B_i$; this is clear for bounded continuous functions in place of indicators, and these approximate $\mathbf 1_{B_i}$ in $L^1$ of the Gaussian measure, which is the distribution of both vectors.
On the right side, $\Lambda_\rho\to\Lambda$ pointwise on $[0,1]^3$: the Gaussian vectors $(g^\rho_i)$ converge in distribution to $(g_i)$, and the boundary of the set $\{g_i\le a_i\text{ for all }i\}$ has probability zero under the limit, because each $g_i$ has a density; at the points of the cube with a coordinate equal to $0$ or $1$ the corresponding condition is impossible or void, and the same argument applies to the remaining ones.
Hence~\eqref{eq:gauss-sets} holds for the vectors $\mathbf x_i$, with $\Lambda$ on the right.

\emph{Step 5: functions.}
Finally let $f_1,f_2,f_3:\R^d\to[0,1]$ be measurable.
Let $(\mathbf w_1,\mathbf w_2,\mathbf w_3)$ be three independent copies of the triple $(g_1,g_2,g_3)$, independent of the vectors $\mathbf x_i$, and write $\mathbf w_c=(w_{c,1},w_{c,2},w_{c,3})$.
The vectors $\mathbf x'_i:=(\mathbf x_i,w_{1,i},w_{2,i},w_{3,i})\in\R^{d+3}$ satisfy the hypotheses of the lemma in dimension $d+3$.
Let $B_i:=\{(x,w_1,w_2,w_3):\Phi(w_i)\le f_i(x)\}$, so that the $i$th vector consults its $i$th additional coordinate.
The variables $\Phi(w_{1,1}),\Phi(w_{2,2}),\Phi(w_{3,3})$ are uniform in $[0,1]$, independent of each other because they come from different copies, and independent of the $\mathbf x_i$.
Therefore $\Pr[\mathbf x'_i\in B_i]=\E f_i(\mathbf x_i)$ and $\Pr[\mathbf x'_i\in B_i\text{ for all }i]=\E\prod_if_i(\mathbf x_i)$, and the lemma follows from the case of indicators.
\end{proof}

\subsection{Three colors and functions with small influences}\label{sec:influences}

We transfer Lemma~\ref{lem:gauss} to a discrete setting by the invariance principle~\cite{moo,Mossel10}; we include the short argument for our special case.

\paragraph{The color experiment.}
Let $R\ge1$ and $0<\gamma<1$.
The \emph{color experiment} with noise $\gamma$ produces three strings $\mathbf c_1,\mathbf c_2,\mathbf c_3\in\{1,2,3\}^R$ as follows: independently for every coordinate $j\in[R]$, the triple $(c_{1,j},c_{2,j},c_{3,j})$ is first chosen as a uniformly random permutation of $(1,2,3)$, and then each of its three entries is, independently with probability $\gamma$, replaced by a uniformly random color.
Each string $\mathbf c_i$ is uniformly distributed in $\{1,2,3\}^R$.
Without the noise, the three strings would have three different colors in every coordinate.

\paragraph{Fourier analysis.}
Fix an orthonormal basis $\chi_0\equiv1,\chi_1,\chi_2$ of the space of real functions on $\{1,2,3\}$ with the uniform probability measure.
For $\lambda\in\{0,1,2\}^R$ let $\chi_\lambda(\mathbf c):=\prod_{j}\chi_{\lambda_j}(c_j)$ and $\operatorname{supp}\lambda:=\{j:\lambda_j\ne0\}$.
Every $f:\{1,2,3\}^R\to\R$ has a unique expansion $f=\sum_\lambda\hat f(\lambda)\chi_\lambda$, and $\E[f^2]=\sum_\lambda\hat f(\lambda)^2$ for a uniformly random argument.
For $j\in[R]$ and an integer $k\ge1$, the \emph{influence} of the coordinate $j$ on $f$ up to degree $k$ is
\[
   \Inf^{\le k}_j(f):=\sum_{\lambda:\ \lambda_j\ne0,\ |\operatorname{supp}\lambda|\le k}\hat f(\lambda)^2 .
\]
If $f$ takes values in $[0,1]$ then $\sum_j\Inf^{\le k}_j(f)\le k\sum_\lambda\hat f(\lambda)^2\le k$.

\begin{lemma}[Small influences]\label{lem:influences}
For every $\gamma\in(0,1)$ and $\epsilon>0$ there are an integer $k\ge1$ and a number $\tau>0$ such that the following holds for every $R$.
If $f_1,f_2,f_3:\{1,2,3\}^R\to[0,1]$ satisfy $\Inf^{\le k}_j(f_i)\le\tau$ for all $i\in[3]$ and $j\in[R]$, and $\mathbf c_1,\mathbf c_2,\mathbf c_3$ are produced by the color experiment with noise $\gamma$, then
\[
   \E\Bigl[\prod_{i=1}^3f_i(\mathbf c_i)\Bigr]\ \ge\ \Lambda\bigl(\E f_1,\E f_2,\E f_3\bigr)-\epsilon ,
\]
where $\E f_i$ is the average of $f_i$ over $\{1,2,3\}^R$.
\end{lemma}
\begin{proof}
Let $\mathbf c^0_1,\mathbf c^0_2,\mathbf c^0_3$ be the strings before the noise is applied.

\emph{Smoothing and truncation.}
Given $\mathbf c^0_i$, the expectation of $f_i(\mathbf c_i)$ is $\mathsf Sf_i(\mathbf c^0_i)$, where the operator $\mathsf S$ multiplies the coefficient $\hat f(\lambda)$ by $(1-\gamma)^{|\operatorname{supp}\lambda|}$; the noise acts independently on the three strings, so $\E\prod_if_i(\mathbf c_i)=\E\prod_i\mathsf Sf_i(\mathbf c^0_i)$.
Let $Q_i$ be the part of $\mathsf Sf_i$ of degree at most $k$, that is, the sum of the terms with $|\operatorname{supp}\lambda|\le k$. Then $\E[(\mathsf Sf_i-Q_i)^2]\le(1-\gamma)^{2k}$.
Let $a>0$ and let $\psi:\R\to[0,1]$ be a smooth function with $|\psi(x)-\min\{1,\max\{0,x\}\}|\le a$ for all $x$, whose first three derivatives are bounded by a constant $C_a$ depending only on $a$; it is obtained by convolving the clipping function with a smooth kernel supported in $[-a,a]$.
Since $\mathsf Sf_i$ takes values in $[0,1]$ and clipping is $1$-Lipschitz, $\E|\mathsf Sf_i-\psi(Q_i)|\le a+(1-\gamma)^k$ for a uniformly random argument. As all the functions involved take values in $[0,1]$,
\begin{equation}\label{eq:inf-step1}
  \Bigl|\E\prod_if_i(\mathbf c_i)-\E\prod_i\psi\bigl(Q_i(\mathbf c^0_i)\bigr)\Bigr|\le3\bigl(a+(1-\gamma)^k\bigr),
  \qquad
  \bigl|\E f_i-\E\psi(Q_i)\bigr|\le a+(1-\gamma)^k .
\end{equation}

\emph{Replacement by Gaussians.}
In every coordinate $j$, the six random variables $\chi_b(c^0_{i,j})$, $b\in\{1,2\}$, $i\in[3]$, have mean zero, and their covariance matrix is the identity within each string and $-\frac12I_2$ between two different strings: a function of mean zero on $\{1,2,3\}$ averages, over the two colors different from a given one, to minus one half of its value at that color.
We replace them, one coordinate at a time, by a centered Gaussian vector in $\R^6$ with the same covariance matrix, independent of everything else.
Each $Q_i$ is a multilinear polynomial in the variables $\chi_b(c^0_{i,j})$, so it can be evaluated on the new variables.
At the step concerning coordinate $j$ we may write $Q_i=A_i+\sum_{b}B_{i,b}\,\chi_b(c^0_{i,j})$, where $A_i$ and $B_{i,b}$ do not depend on the variables of coordinate $j$.
Expand $\prod_i\psi(Q_i)$ to second order around the point $(A_1,A_2,A_3)$.
The terms of order at most two have the same expectation before and after the replacement, because the first and second moments agree, and the remainder is bounded by $C'_a\sum_{i,b}|B_{i,b}|^3|\chi_b|^3$ before and by the analogous expression after.
The variables of coordinate $j$ are independent of the coefficients and have bounded third absolute moments, so the step changes $\E\prod_i\psi(Q_i)$ by at most $C''_a\sum_{i,b}\E|B_{i,b}|^3$.
The same holds for each $\E\psi(Q_i)$.

\emph{Bounding the third moments.}
Let $\xi$ be a random variable of mean zero and variance one that is either a combination $\beta_1\chi_1(c)+\beta_2\chi_2(c)$ of the basis functions of a uniform color $c$, with $\beta_1^2+\beta_2^2=1$, or a standard Gaussian.
Then $|\E\xi^3|\le1$ and $\E\xi^4\le3$: in the first case $|\xi|\le\sqrt2$, so $\E\xi^4\le2$, and $|\E\xi^3|=|\E[\xi(\xi^2-1)]|\le\sqrt{\E\xi^4-1}\le1$.
Consequently, for real numbers $\beta_0,\beta$,
\[
  \E(\beta_0+\beta\xi)^4\le\beta_0^4+6\beta_0^2\beta^2+4|\beta_0||\beta|^3+3\beta^4\le(\beta_0^2+4\beta^2)^2 .
\]
Applying this inequality conditionally, one coordinate at a time, together with the triangle inequality in $L^2$, shows that a multilinear polynomial $B$ of degree at most $k$, in any mixture of original and Gaussian variables, satisfies $\E[B^4]\le16^k\,\E[B^2]^2$.
By the Cauchy--Schwarz inequality, $\E|B|^3\le\sqrt{\E B^2\,\E B^4}\le4^k\,\E[B^2]^{3/2}$.
The variables in each coordinate are orthonormal both before and after the replacement, so $\sum_b\E[B_{i,b}^2]\le\Inf^{\le k}_j(f_i)\le\tau$.
The total change over all coordinates is therefore at most
\begin{equation}\label{eq:inf-step2}
   C''_a\,4^k\sum_{i,j}\Bigl(\sum_b\E[B_{i,b}^2]\Bigr)^{3/2}\le C''_a\,4^k\sqrt\tau\sum_{i,j}\Inf^{\le k}_j(f_i)\le3k\,C''_a\,4^k\sqrt\tau .
\end{equation}

\emph{Conclusion.}
After all replacements, $\psi(Q_i)$ is a function with values in $[0,1]$ of a standard Gaussian vector $\mathbf x_i\in\R^{2R}$, and the three vectors satisfy the hypotheses of Lemma~\ref{lem:gauss}.
That lemma, \eqref{eq:inf-step1} and~\eqref{eq:inf-step2} give the claim with an error that is a multiple of $a+(1-\gamma)^k+k\,C''_a4^k\sqrt\tau$, since $\Lambda$ changes by at most the sum of the changes of its arguments.
We choose $a$ small, then $k$ large, and finally $\tau$ small.
\end{proof}

\subsection{Regular instances of Unique Games}\label{sec:ug}

The reduction below needs biregular instances.
The following lemma provides them; multiple edges are allowed.

\begin{lemma}[Regularization]\label{lem:regular}
For every integer $R$ and every $\vartheta>0$ there are an integer $\Delta$ and a deterministic polynomial-time algorithm that transforms a Unique Games instance $\mathcal U$ with label set $[R]$ and without isolated vertices into a biregular instance $\mathcal U'$ of degree $\Delta$ with the same label set, such that
$\operatorname{val}(\mathcal U)\le\operatorname{val}(\mathcal U')\le\operatorname{val}(\mathcal U)+\vartheta$.
\end{lemma}
\begin{proof}
Let $c_0$ and $\kappa$ be integers to be chosen, depending on $R$ and $\vartheta$ only.
Replace every edge of $\mathcal U$ by $c_0$ parallel copies with the same permutation; this does not change the value.
A vertex $x$ now has degree $m_x\ge c_0$.
For every vertex $x$, let $\Sigma_x$ be a set of $m_x$ \emph{slots}, in bijection with the edges at $x$, and suppose that we are given a $\kappa$-regular bipartite multigraph $\mathcal M_x$ whose two classes $\Sigma_x'$ and $\Sigma_x''$ are copies of $\Sigma_x$, with the following \emph{mixing property}:
for every map $\lambda:\Sigma_x''\to[R]$, if $\mu$ denotes the distribution of $\lambda(t)$ for a uniformly random $t\in\Sigma_x''$ and $\mu_s$ the distribution of $\lambda(t)$ for a uniformly random neighbor $t$ of $s\in\Sigma_x'$ (with multiplicities), then the average over $s\in\Sigma_x'$ of the total variation distance between $\mu_s$ and $\mu$ is at most $\vartheta/2$.

The vertices of $\mathcal U'$ are the elements of the sets $\Sigma_x''$; they are left or right vertices according to $x$.
For every edge $e$ of $\mathcal U$ between $a\in\mathcal A$ and $b\in\mathcal B$, with slots $s\in\Sigma_a'$ and $s'\in\Sigma_b'$, and for every neighbor $t$ of $s$ in $\mathcal M_a$ and every neighbor $t'$ of $s'$ in $\mathcal M_b$, counted with multiplicities, $\mathcal U'$ has an edge between $t$ and $t'$ with the permutation $\pi_e$.
A vertex $t\in\Sigma_x''$ has $\kappa$ neighbors in $\mathcal M_x$, each of which gives rise to $\kappa$ edges, so $\mathcal U'$ is biregular of degree $\Delta=\kappa^2$.

A labeling of $\mathcal U$ gives the labeling of $\mathcal U'$ that is constant on every set $\Sigma_x''$, and it satisfies the same fraction of edges; hence $\operatorname{val}(\mathcal U')\ge\operatorname{val}(\mathcal U)$.
Conversely, given a labeling $\lambda$ of $\mathcal U'$, label every vertex $x$ of $\mathcal U$ independently at random with the label of a uniformly random element of $\Sigma_x''$.
A uniformly random edge of $\mathcal U'$ is obtained by choosing a uniformly random edge $e$ of $\mathcal U$, with slots $s,s'$, and uniformly random neighbors $t,t'$ of $s,s'$.
Given $e$, the labels of $t$ and $t'$ are independent with distributions $\mu_s$ and $\mu_{s'}$, whereas the random labels of the endpoints of $e$ are independent with the distributions $\mu$ of the two endpoints.
The probabilities that $\pi_e$ is satisfied in the two experiments differ by at most the sum of the two total variation distances.
Since $s$ and $s'$ are uniformly random slots, the mixing property bounds the expectation of this sum by $\vartheta$, so some labeling of $\mathcal U$ satisfies at least a fraction $\operatorname{val}(\mathcal U')-\vartheta$ of the edges.

It remains to construct the graphs $\mathcal M_x$.
Let $m=m_x$, let $q=\lceil\sqrt m\,\rceil$ and $m'=q^2$, so that $0\le m'-m\le2\sqrt m+1$.
The Margulis--Gabber--Galil graph on the vertex set $\Z_q\times\Z_q$ is an explicit $8$-regular multigraph whose adjacency matrix has second largest eigenvalue at most $5\sqrt2<8$~\cite[Theorem~8.2]{hlw}.
Let $P$ be the transition matrix of the lazy random walk on this graph, which stays in place with probability $\frac12$; its eigenvalues are nonnegative and the second largest is at most $\lambda_0:=\frac12(1+\frac{5\sqrt2}8)<1$.
For an integer $l$, the walks of length $l$ define a $16^l$-regular bipartite multigraph between two copies of $\Z_q\times\Z_q$, and for all sets $A,B$ of vertices the number $e(A,B)$ of its edges between $A$ and $B$ satisfies $|e(A,B)/(16^lm')-|A||B|/m'^2|\le\lambda_0^l$, by applying $P^l$ to the indicators of $A$ and $B$ with their means subtracted.
Delete $m'-m$ vertices from each class, together with their edges, and add edges arbitrarily so as to restore regularity; at most $16^l(m'-m)$ edges are added.
The resulting $\kappa$-regular bipartite multigraph on $m+m$ vertices, with $\kappa=16^l$, satisfies
\[
   \Bigl|\frac{e(A,B)}{\kappa m}-\frac{|A||B|}{m^2}\Bigr|\le\lambda_0^l+O\Bigl(\frac{m'-m}m\Bigr)=\lambda_0^l+O\bigl(c_0^{-1/2}\bigr)
\]
for all sets $A,B$, since $m\ge c_0$.
Now let $\lambda:\Sigma_x''\to[R]$, let $B_c$ be the set of vertices with label $c$, and let $A_c$ be the set of vertices $s\in\Sigma_x'$ with $\mu_s(c)>\mu(c)$.
Then
\[
  \frac1m\sum_{s}\bigl(\mu_s(c)-\mu(c)\bigr)_+=\frac{e(A_c,B_c)}{\kappa m}-\frac{|A_c||B_c|}{m^2},
\]
and summing over the $R$ labels shows that the average total variation distance is at most $R(\lambda_0^l+O(c_0^{-1/2}))$.
We choose $l$ and then $c_0$ so that this is at most $\vartheta/2$.
\end{proof}

\subsection{The three-query test}\label{sec:test}

Let $\mathcal U$ be a biregular Unique Games instance of degree $\Delta$ with label set $[R]$, and let $0<\gamma<1$.
For a permutation $\pi$ of $[R]$ and a string $\mathbf c\in\{1,2,3\}^R$, let $\pi(\mathbf c)$ be the string whose entry in position $\pi(j)$ is $c_j$, for every $j$.
Let
\[
   \Omega:=\mathcal B\times\{1,2,3\}^R .
\]
The elements of $\Omega$, which we call \emph{points}, will become the sites of the host, after each of them is replaced by several copies in Section~\ref{sec:lift}.
The \emph{test distribution} $\mathcal D$ on $\Omega^3$ is defined by the following experiment.
\begin{enumerate}
\item Choose a uniformly random left vertex $a\in\mathcal A$ and, independently, three uniformly random edges $e_1,e_2,e_3$ at $a$ (with repetitions allowed); let $b_i\in\mathcal B$ be the other endpoint of $e_i$.
\item Produce $\mathbf c_1,\mathbf c_2,\mathbf c_3$ by the color experiment with noise $\gamma$.
\item Output the triple of points $(\omega_1,\omega_2,\omega_3)$ with $\omega_i:=\bigl(b_i,\pi_{e_i}(\mathbf c_i)\bigr)$.
\end{enumerate}
Since $\mathcal U$ is biregular, each $\omega_i$ is uniformly distributed in $\Omega$.

\begin{lemma}[Completeness]\label{lem:completeness}
If $\operatorname{val}(\mathcal U)\ge1-\epsilon_c$, there is a map $\Omega\to\{1,2,3\}$ under which each color has exactly $|\Omega|/3$ preimages and such that, with probability at least $1-3\epsilon_c-3\gamma$, the three points of a triple drawn from $\mathcal D$ have three different colors.
\end{lemma}
\begin{proof}
Let $\lambda$ be a labeling that satisfies a fraction $1-\epsilon_c$ of the edges, and give the point $(b,\mathbf c)$ the color $c_{\lambda(b)}$.
Each color is used equally often.
Each $e_i$ is a uniformly random edge, so with probability at least $1-3\epsilon_c$ all three are satisfied; then $\pi_{e_i}(\lambda(a))=\lambda(b_i)$, and the color of $\omega_i$ is the entry of $\mathbf c_i$ in position $\lambda(a)$.
With probability at least $1-3\gamma$ none of the three entries in this position is replaced by the noise, and then they are three different colors.
\end{proof}

\begin{lemma}[Soundness]\label{lem:soundness}
Let $\epsilon>0$, let $k$ and $\tau$ be as in Lemma~\ref{lem:influences} for $\gamma$ and $\epsilon$, and suppose that $\operatorname{val}(\mathcal U)<\epsilon\tau/k$.
Then for every $f:\Omega\to[0,1]$ with average $\E f$ over $\Omega$,
\begin{equation}\label{eq:sound}
   \E_{(\omega_1,\omega_2,\omega_3)\sim\mathcal D}\bigl[f(\omega_1)f(\omega_2)f(\omega_3)\bigr]\ \ge\ \Lambda(\E f)-2\epsilon .
\end{equation}
\end{lemma}
\begin{proof}
For $b\in\mathcal B$ let $f_b:=f(b,\cdot)$, a function on $\{1,2,3\}^R$, and for $a\in\mathcal A$ let $h_a(\mathbf c)$ be the average of $f_{b}(\pi_e(\mathbf c))$ over the edges $e$ at $a$, where $b$ is the other endpoint of $e$.
Given $a$, the three edges are independent of each other and of the strings, so the conditional expectation of $f(\omega_1)f(\omega_2)f(\omega_3)$ is $\E\prod_ih_a(\mathbf c_i)$.

Call $a$ \emph{exceptional} if $\Inf^{\le k}_j(h_a)>\tau$ for some $j\in[R]$, and fix such a $j=j_a$ for every exceptional $a$.
The function $f_b\circ\pi_e$ has the Fourier coefficients of $f_b$ with the coordinates permuted by $\pi_e$, and the coefficients of $h_a$ are the averages of those of the functions $f_b\circ\pi_e$. Since the square is convex,
\begin{equation}\label{eq:inf-avg}
   \tau<\Inf^{\le k}_{j_a}(h_a)\le\operatorname*{avg}_{e\text{ at }a}\ \Inf^{\le k}_{\pi_e(j_a)}(f_b).
\end{equation}
Consider the following random labeling: an exceptional left vertex $a$ receives the label $j_a$, the other left vertices receive an arbitrary label, and a right vertex $b$ receives the label $j$ with probability $\Inf^{\le k}_j(f_b)/k$, and an arbitrary label with the remaining probability; this is possible because the influences of $f_b$ add up to at most $k$.
An edge $e$ at an exceptional vertex $a$ is satisfied with probability at least $\Inf^{\le k}_{\pi_e(j_a)}(f_b)/k$.
By~\eqref{eq:inf-avg} and the regularity of the left vertices, the expected fraction of satisfied edges is at least $\tau/k$ times the fraction of exceptional left vertices.
As $\operatorname{val}(\mathcal U)<\epsilon\tau/k$, fewer than an $\epsilon$ fraction of the left vertices are exceptional.

For every $a$ that is not exceptional, Lemma~\ref{lem:influences} with $f_1=f_2=f_3=h_a$ gives $\E\prod_ih_a(\mathbf c_i)\ge\Lambda(\E h_a)-\epsilon$; for exceptional $a$ we use $\E\prod_ih_a(\mathbf c_i)\ge0\ge\Lambda(\E h_a)-1$.
Averaging over $a$, and using the convexity of $\Lambda$ (Lemma~\ref{lem:profile}) and the fact that the average of $\E h_a$ over $a$ is $\E f$, we obtain~\eqref{eq:sound}.
\end{proof}

\paragraph{An exact list of triples.}
Suppose that $\gamma$ is rational.
Given the left vertex $a$, the triple $(\omega_1,\omega_2,\omega_3)$ takes each of its values with a probability that is a multiple of $1/m_1$, for an integer $m_1$ that depends only on $\Delta$, $R$ and $\gamma$.
For every positive multiple $m_0$ of $3^Rm_1$ we can therefore write down a list $\mathcal L$ of $|\mathcal A|\,m_0$ ordered triples of points, with repetitions, such that a uniformly random element of the list has distribution $\mathcal D$.
As each $\omega_i$ is uniform in $\Omega$ and $|\mathcal A|=|\mathcal B|$, every point appears exactly $m_0/3^R$ times in each of the three positions.
The list can contain repeated triples, and triples with repeated points.

\subsection{Removing short cycles}\label{sec:lift}

The list $\mathcal L$ is not yet a host: we need a hypergraph of large incidence girth with the same statistics.
The following lemma, which uses the idea of large-girth liftings of relational structures~\cite{kun}, is purely combinatorial; it will be used again in Section~\ref{sec:lp}.

Let $\Omega$ be a finite set and let $\mathcal L$ be a finite list of ordered triples of elements of $\Omega$, which we call \emph{occurrences}.
For an integer $Q\ge1$, the \emph{fiber} of $\omega\in\Omega$ is the set $\{\omega\}\times[Q]$.
A \emph{lifting} of $\mathcal L$ with parameters $(s,Q)$ assigns to every occurrence $o=(\omega_1,\omega_2,\omega_3)$ a list $\mathcal E_o$ of $sQ$ ordered triples $(x_1,x_2,x_3)$ in which $x_i$ belongs to the fiber of $\omega_i$.
Its \emph{incidence multigraph} is bipartite: one class is $\Omega\times[Q]$, the other consists of the triples of all the lists $\mathcal E_o$, and every triple is joined by three edges to its three entries.
A triple with a repeated entry thus gives two parallel edges, which we regard as a cycle of length $2$.

\begin{lemma}[Lifting]\label{lem:lift}
For all integers $D_1\ge1$ and $r\ge3$ and every $\epsilon>0$ there are integers $s$, depending only on $\epsilon$, and $Q_0$ such that for every $Q\ge Q_0$ the following holds.
For every list $\mathcal L$ of ordered triples in which every element of $\Omega$ appears at most $D_1$ times in total, counting all occurrences and positions, there is a lifting with parameters $(s,Q)$ such that
\begin{enumerate}[label=(L\arabic*)]
\item\label{it:lift-reg} for every occurrence $o=(\omega_1,\omega_2,\omega_3)$ and every $i\in[3]$, each element of the fiber of $\omega_i$ is the $i$th entry of exactly $s$ triples of $\mathcal E_o$;
\item\label{it:lift-box} for every occurrence $o$ and all subsets $Y_1,Y_2,Y_3$ of the fibers of $\omega_1,\omega_2,\omega_3$, the fraction of the triples $(x_1,x_2,x_3)\in\mathcal E_o$ with $x_i\in Y_i$ for all $i$ differs from $|Y_1||Y_2||Y_3|/Q^3$ by at most $\epsilon$;
\item\label{it:lift-girth} the incidence multigraph has no cycle of length at most $2r$.
\end{enumerate}
For fixed $D_1,r,\epsilon$ and $Q$, such a lifting can be computed deterministically in time polynomial in $|\Omega|+|\mathcal L|$.
\end{lemma}
\begin{proof}
We process the occurrences one at a time, maintaining property~\ref{it:lift-girth} for the part already constructed.
Whatever the choices, a vertex of $\Omega\times[Q]$ has degree at most $sD_1$ in the incidence multigraph and a triple has degree $3$; let $d_{\max}:=\max\{3,sD_1\}$.

Consider an occurrence $o=(\omega_1,\omega_2,\omega_3)$, and call \emph{old} the incidence multigraph constructed so far, which has no cycle of length at most $2r$.
We add $s$ \emph{batches} of $Q$ new triples.
For each batch and each position $i$ we choose a bijection between the $Q$ triples of the batch and the fiber of $\omega_i$, which specifies the $i$th entries; this guarantees~\ref{it:lift-reg}.
Suppose first that the $3s$ bijections are chosen independently and uniformly at random.

\emph{The box property.}
Fix subsets $Y_1,Y_2,Y_3$ of the three fibers.
A given new triple has its three entries in these sets with probability $|Y_1||Y_2||Y_3|/Q^3$, so this is the expected fraction.
Reveal the $3sQ$ values of the bijections one at a time.
Two possible values at one step can be coupled by a transposition of the values not yet revealed, which affects at most two triples; hence the number of triples with all entries in the sets is a martingale with increments bounded by $2$, and by Azuma's inequality~\cite{alon2016probabilistic} its fraction deviates from its expectation by more than $\epsilon/2$ with probability at most $2\exp(-\epsilon^2sQ/96)$.
There are at most $2^{3Q}$ choices of $(Y_1,Y_2,Y_3)$.
We fix $s>300/\epsilon^2$; then for all large $Q$, with probability at least $\frac34$ the box property~\ref{it:lift-box} holds for $o$ with $\epsilon/2$ in place of $\epsilon$.

\emph{Few short cycles.}
Call a cycle \emph{short} if its length is at most $2r$.
A short cycle of the new incidence multigraph passes through $j$ new triples for some $1\le j\le r$, and between two consecutive ones it follows a path of the old multigraph, of length between $0$ and $2r$.
There are at most $(6sQ)^j$ ways of choosing the $j$ new triples in cyclic order together with, for each of them, the position by which the cycle enters and the position by which it leaves.
Choose also, for each of the $j$ new triples, a walk of length at most $2r$ in the old multigraph that starts at the entry at its leaving position; there are at most $C:=1+d_{\max}+\dots+d_{\max}^{2r}$ such walks from a given vertex.
Reveal the entries at the leaving positions, which determines the walks. The cycle exists only if, for every new triple, the entry at its entering position is the endpoint of the walk chosen for the preceding triple.
Revealing the entering entries one at a time, each is uniform among at least $Q-2r$ values, so all $j$ requirements hold with probability at most $(Q-2r)^{-j}$.
Summing over the at most $(6sQ)^jC^j$ choices and over $j$, the expected number of short cycles is at most $\sum_{j\le r}(12sC)^j$ for $Q\ge4r$, a constant, and by Markov's inequality there is a constant $C_1=C_1(s,D_1,r)$ such that with probability at least $\frac34$ there are at most $C_1$ short cycles.

\emph{Repairing.}
Fix bijections for which both events occur.
We remove the short cycles one at a time.
Let $(t,x)$ be an edge of a short cycle, where $t$ is a new triple and $x$ its entry in some position.
In the same batch and position, choose another edge $(t',x')$ that lies on no short cycle and such that both $t'$ and $x'$ are at distance greater than $2r$ from both $t$ and $x$; since the degrees are bounded, there are at most $C_1$ short cycles and the batch has $Q$ triples, such an edge exists when $Q$ is large.
Exchange the two entries, that is, replace the edges $(t,x)$ and $(t',x')$ by $(t,x')$ and $(t',x)$; the bijections remain bijections.
We claim that no new short cycle is created.
A short cycle through exactly one of the two new edges would give a path of length less than $2r$ between its endpoints in the multigraph before the exchange, contradicting the distance condition.
A short cycle through both new edges decomposes into the two new edges and two paths of total length at most $2r-2$ avoiding the removed edges: either a path from $t$ to $t'$ and a path from $x$ to $x'$, which contradicts the distance condition again, or a path from $t$ to $x$ and a path from $t'$ to $x'$; the latter, together with the edge $(t',x')$, would be a short cycle through $(t',x')$ before the exchange, contrary to the choice of this edge.
Thus each exchange destroys at least one short cycle and creates none, and after at most $C_1$ exchanges property~\ref{it:lift-girth} holds.
The exchanges modify at most $2C_1$ triples, so each fraction in~\ref{it:lift-box} changes by at most $2C_1/(sQ)\le\epsilon/2$ when $Q$ is large.

This shows that suitable bijections exist for the occurrence $o$.
As $s$ and $Q$ are constants, they can be found by examining all $(Q!)^{3s}$ possibilities; checking~\ref{it:lift-box} takes constant time and checking~\ref{it:lift-girth} takes polynomial time.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:host}}\label{sec:host-proof}

Let $\zeta\in(0,1)$, $r\ge3$ and $D_0\ge2$ be given.
Choose rational numbers $\gamma,\epsilon,\epsilon_c\in(0,1)$ with $3\epsilon\le\zeta$ and $3\epsilon_c+3\gamma\le\zeta$, let $k$ and $\tau$ be given by Lemma~\ref{lem:influences} for $\gamma$ and $\epsilon$, and choose $\epsilon_s<\epsilon\tau/k$.
By the Unique Games Conjecture there is an integer $R$ for which it is NP-hard to distinguish instances with label set $[R]$ of value at least $1-\epsilon_c$ from instances of value at most $\epsilon_s/2$; vertices without edges may be deleted.
Lemma~\ref{lem:regular} with $\vartheta=\epsilon_s/2$ transforms these into biregular instances $\mathcal U$ of a constant degree $\Delta$ with value at least $1-\epsilon_c$ or at most $\epsilon_s$.

Given such an instance $\mathcal U$, form the list $\mathcal L$ of Section~\ref{sec:test}, with $m_0$ a multiple of $3^Rm_1$ so large that $3m_0/3^R\ge D_0$.
Every point of $\Omega$ appears $D_1:=3m_0/3^R$ times in $\mathcal L$.
Apply Lemma~\ref{lem:lift} to $\mathcal L$ with this $D_1$, the given $r$ and the error $\epsilon$, obtaining a lifting with parameters $(s,Q)$.
The host $\mathcal H$ has the set of sites $X:=\Omega\times[Q]$, and its triples are the three-element sets $\{x_1,x_2,x_3\}$ for the triples $(x_1,x_2,x_3)$ of the lifting.
By~\ref{it:lift-girth} the three entries of a lifted triple are distinct and different lifted triples give different sets, so the incidence graph of $\mathcal H$ is the incidence multigraph of the lifting and has girth greater than $2r$.
By~\ref{it:lift-reg}, a site in the fiber of $\omega$ lies in $s$ triples for each appearance of $\omega$ in $\mathcal L$, so $\mathcal H$ is $D$-regular with $D=sD_1\ge D_0$.
All the parameters are constants, and the construction takes polynomial time.

\emph{The \yes{} case.}
Let $\operatorname{val}(\mathcal U)\ge1-\epsilon_c$, color the points as in Lemma~\ref{lem:completeness}, and let $X_0$ be the union of the fibers of the points of color $1$; it has $N/3$ sites.
If the three points of an occurrence have three different colors, every triple lifted from it contains exactly one site of $X_0$.
Every occurrence is lifted to the same number of triples, so at least a fraction $1-3\epsilon_c-3\gamma\ge1-\zeta$ of the triples of $\mathcal H$ contain exactly one site of $X_0$.

\emph{The \no{} case.}
Let $\operatorname{val}(\mathcal U)\le\epsilon_s$ and let $Y\subseteq X$ have density $p$.
For a point $\omega$ let $f(\omega)\in[0,1]$ be the fraction of its fiber that lies in $Y$; then $\E f=p$.
By~\ref{it:lift-box}, for every occurrence $(\omega_1,\omega_2,\omega_3)$ the fraction of its lifted triples that are contained in $Y$ is at least $f(\omega_1)f(\omega_2)f(\omega_3)-\epsilon$.
Averaging over the occurrences, which amounts to drawing a triple from $\mathcal D$, and applying Lemma~\ref{lem:soundness}, we see that $Y$ contains at least a fraction $\Lambda(p)-3\epsilon\ge\Lambda(p)-\zeta$ of the triples of $\mathcal H$.
This completes the proof of Theorem~\ref{thm:host}, and hence of Theorems~\ref{thm:hardness} and~\ref{thm:hardness-intro}.

\section{Below \texorpdfstring{$4/3$}{4/3} with one positive semidefinite matrix}\label{sec:sdp}

In this section the instance $G=(V,E^+)$ has unit masses, and signs are the original signs of $G$.
As in~\eqref{eq:ell-array}, and extending the saving~\eqref{eq:saving} from marginals to arbitrary arrays, for an array $x=(x_e)$ of numbers in $[0,1]$ indexed by the pairs of vertices we write
\[
  \ell(x)=\sum_{e\in E^+}(1-x_e)+\sum_{e\in E^-}x_e,
  \qquad
  \sav(x)=\sum_{e\in E^+}(1-x_e)\bigl(x_e-\tfrac12\bigr)^2+\sum_{e\in E^-}x_e .
\]
By Corollary~\ref{cor:round}, a feasible solution of the cluster LP with marginals $y$ can be rounded to a clustering of cost at most $\frac43\ell(y)-\frac{10^{-5}}3\sav(y)$.
This beats the factor $\frac43$ by a constant unless $\sav(y)$ is tiny compared with $\ell(y)$, which forces almost all of the LP cost to come from positive pairs of value close to $\frac12$: this is the pattern of the half-star solutions of Section~\ref{sec:line-graphs}, which we call the \emph{half-integral pattern}.
The plan is to treat such solutions by a different algorithm, which uses a positive semidefinite matrix.
Since we cannot solve the cluster LP exactly, we work with a relaxation of polynomial size that carries enough information for both algorithms.

\subsection{The relaxation and the main statements}\label{sec:tables}

\paragraph{Tables.}
The linear part of the relaxation describes one cluster of a clustering through its size and through the joint distribution of the membership of any few vertices.
It follows the bounded sub-cluster LP of~\cite{Cohen-Addad+23,Cao+24arXiv}.
A \emph{partial assignment} is a map $\beta:T\to\{0,1\}$ defined on a set $T\subseteq V$; its \emph{size} is $|T|$.
We think of $\beta$ as the event that the \emph{membership bits} $\chi_v$ of the vertices $v\in T$ take the values $\beta(v)$, where $\chi_v=1$ means that $v$ belongs to the cluster.
Let $k\ge1$ be an integer, the \emph{width}.
A \emph{table} of width $k$ is a function $\mu$ that assigns a nonnegative real number $\mu(\beta)$ to every partial assignment $\beta$ of size at most $k$ and is \emph{consistent}: for every $\beta$ of size less than $k$ and every vertex $v$ outside its domain,
\[
   \mu(\beta)=\mu(\beta,\chi_v=0)+\mu(\beta,\chi_v=1),
\]
where $(\beta,\chi_v=0)$ and $(\beta,\chi_v=1)$ denote the extensions of $\beta$ that map $v$ to $0$ and to $1$.
Thus a table is a family of measures on the sets $\{0,1\}^T$, $|T|\le k$, with compatible marginals; the total mass is $\mu(\emptyset)$, the value at the empty assignment, and it need not be $1$.
We use the notation of events freely, for example $\mu(\chi_u=\chi_v=1)$.
If $v$ lies in the domain of $\beta$, we let $\mu(\beta,\chi_v=1)$ mean $\mu(\beta)$ if $\beta(v)=1$ and $0$ if $\beta(v)=0$, and similarly for $\mu(\beta,\chi_v=0)$.

\begin{definition}[The polytope $\Tab_k$]\label{def:tables}
Let $k\ge2$. A point of $\Tab_k$ is a family $(\mu_s)_{s\in[n]}$ of tables of width $k$, one for every \emph{size} $s$, such that
\begin{align}
   \sum_{v\in V}\mu_s(\beta,\chi_v=1)&=s\,\mu_s(\beta)&&\text{for all $s$ and all partial assignments $\beta$ of size less than $k$,}\label{eq:size}\\
   \sum_{s=1}^n\mu_s(\chi_v=1)&=1&&\text{for all }v\in V.\label{eq:cover}
\end{align}
Its \emph{pseudo-marginals} are the numbers $\ty_T:=\sum_s\mu_s(\chi_v=1\text{ for all }v\in T)$, for $T\subseteq V$ with $1\le|T|\le k$; we write $\ty_{uv}$ and $\ty_{uvw}$ for $\ty_{\{u,v\}}$ and $\ty_{\{u,v,w\}}$.
\end{definition}

The intended meaning of $\mu_s(\beta)$ is the number of clusters of size $s$ whose membership bits agree with $\beta$: \eqref{eq:size} says that such a cluster has $s$ members, and~\eqref{eq:cover} that every vertex lies in one cluster.
More generally, every feasible solution $z$ of the cluster LP gives a point of $\Tab_k$, namely $\mu_s(\beta)=\sum z_S$ over the sets $S$ of size $s$ that contain the vertices with $\beta(v)=1$ and none of the vertices with $\beta(v)=0$; its pseudo-marginals are the marginals~\eqref{eq:marginals} of $z$.
The polytope $\Tab_k$ is described by $n^{O(k)}$ variables and constraints, and does not depend on the signs.

\begin{lemma}[Properties of tables]\label{lem:tables}
Let $(\mu_s)\in\Tab_k$, with pseudo-marginals $\ty$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:tab-range} $0\le\ty_{uv}\le1$ for all pairs, and $\sum_{uv\in\binom V2}\ty_{uv}=\sum_s\binom s2\mu_s(\emptyset)$.
\item\label{it:tab-metric} If $k\ge3$, then $\ty_{uw}+\ty_{vw}\le1+\ty_{uv}$ for distinct $u,v,w$; that is, $1-\ty$ satisfies the triangle inequality.
\item\label{it:tab-four} If $k\ge4$, then $\ty_{ux_1}+\ty_{ux_2}+\ty_{ux_3}\le1+\ty_{x_1x_2}+\ty_{x_1x_3}+\ty_{x_2x_3}$ for distinct $u,x_1,x_2,x_3$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{it:tab-range} By consistency and~\eqref{eq:cover}, $\ty_{uv}\le\sum_s\mu_s(\chi_u=1)=1$.
Applying~\eqref{eq:size} to the assignment $\chi_u=1$ and then to the empty assignment gives $\sum_{u,v\in V}\mu_s(\chi_u=\chi_v=1)=s\sum_u\mu_s(\chi_u=1)=s^2\mu_s(\emptyset)$; the terms with $u=v$ add up to $s\mu_s(\emptyset)$, and the remaining ones count every pair twice.

\ref{it:tab-metric} and \ref{it:tab-four} In the measure that $\mu_s$ induces on the bits of the vertices involved, consider the event $\chi_w=1$, respectively $\chi_u=1$.
On it, $\chi_u+\chi_v\le1+\chi_u\chi_v$, respectively $\chi_{x_1}+\chi_{x_2}+\chi_{x_3}\le1+\chi_{x_1}\chi_{x_2}+\chi_{x_1}\chi_{x_3}+\chi_{x_2}\chi_{x_3}$, since $j\le1+\binom j2$ for $j\in\{0,1,2,3\}$.
Integrating, summing over $s$, using~\eqref{eq:cover} for the constant term and bounding $\ty_{uvw}\le\ty_{uv}$, respectively $\ty_{ux_ix_j}\le\ty_{x_ix_j}$, gives the claims.
\end{proof}

\paragraph{The semidefinite constraint.}
We add to a point of $\Tab_k$ one positive semidefinite matrix, the Gram matrix of a vector $\vo$ and of one vector $\vp_{uv}=\vp_{vu}$ for every pair of distinct vertices, and require
\begin{equation}\label{eq:gram}
  \|\vo\|^2=1,\qquad \ip{\vo}{\vp_{uv}}=\|\vp_{uv}\|^2=\ty_{uv},\qquad
  \ip{\vp_{uw}}{\vp_{vw}}\le\ty_{uv}\quad\text{for distinct }u,v,w.
\end{equation}
The inner products of vectors of disjoint pairs are not constrained.
Let $\OPT_{\mathrm{SDP}(k)}(G)$ denote the minimum of $\ell(\ty)$ over all points of $\Tab_k$ for which such a matrix exists, and $\OPT_{\Tab(k)}(G)$ the minimum of $\ell(\ty)$ over $\Tab_k$.
A clustering gives a feasible point: take the tables described above, $\vo=1$ and $\vp_{uv}=\mathbf 1[u,v\text{ in the same cluster}]$, as vectors of dimension one; the last condition of~\eqref{eq:gram} holds because being in the same cluster is a transitive relation.
Hence
\begin{equation}\label{eq:relax-chain}
   \OPT_{\Tab(k)}(G)\le\OPT_{\mathrm{SDP}(k)}(G)\le\OPT(G),\qquad\text{and also}\qquad \OPT_{\Tab(k)}(G)\le\LPopt(G).
\end{equation}
Only the objective depends on the instance.

\begin{theorem}\label{thm:sdp}
Let $k=10^{66}+2$ and $\varepsilon_0=10^{-30}$.
There is a deterministic polynomial-time algorithm that returns, for every instance $G$, a clustering of cost at most $(\frac43-\varepsilon_0)\OPT_{\mathrm{SDP}(k)}(G)$.
\end{theorem}

By~\eqref{eq:relax-chain} this implies Theorem~\ref{thm:sdp-intro}.
The proof combines the following two statements, proved in Sections~\ref{sec:recovery} and~\ref{sec:near-half}.
Only the first is needed in Section~\ref{sec:lp}.

\begin{theorem}[Recovery]\label{thm:recover}
Let $t\ge1$ and let $(\mu_s)\in\Tab_{t+2}$, with pseudo-marginals $\ty$.
There is a feasible solution $z$ of the cluster LP~\eqref{eq:cluster-primal}, with marginals $y$, such that
\begin{align}
  \sum_{S\ni v,\ |S|=s}z_S&=\mu_s(\chi_v=1)\qquad\text{for all $s\in[n]$ and $v\in V$,}\label{eq:exact}\\
  \sum_{uv\in\binom V2}y_{uv}&=\sum_{uv\in\binom V2}\ty_{uv},
  \qquad\text{and}\qquad
  \sum_{uv\in E^+}|y_{uv}-\ty_{uv}|\le\frac{2\,\ell(\ty)}{\sqrt t}.\label{eq:error}
\end{align}
The solution $z$ is constructed from the tables alone, and~\eqref{eq:error} holds for every instance $G$ on the vertex set $V$.
If the tables are rational, $z$ can be computed deterministically and explicitly in time $n^{O(t)}$ times a polynomial in their bit length.
\end{theorem}

\begin{corollary}\label{cor:recover}
In the situation of Theorem~\ref{thm:recover}, let $A=\sum_{uv\in E^+}|y_{uv}-\ty_{uv}|$. Then
\[
   \ell(y)\le\ell(\ty)+2A\le\Bigl(1+\frac4{\sqrt t}\Bigr)\ell(\ty)
   \qquad\text{and}\qquad
   \sav(y)\ge\sav(\ty)-3A .
\]
\end{corollary}
\begin{proof}
By the equality in~\eqref{eq:error}, $\sum_{E^-}(y_{uv}-\ty_{uv})=-\sum_{E^+}(y_{uv}-\ty_{uv})$, a number of absolute value at most $A$.
Hence $\ell(y)-\ell(\ty)=-2\sum_{E^+}(y_{uv}-\ty_{uv})\le2A$.
The function $\sav^+$ has derivative $(y-\frac12)(\frac52-3y)$, of absolute value at most $\frac54$ on $[0,1]$, so the positive pairs contribute at least $-\frac54A$ to $\sav(y)-\sav(\ty)$, and the negative pairs at least $-A$.
\end{proof}

\begin{lemma}[Rounding near the half-integral pattern]\label{lem:near}
Let $k\ge4$, and let $(\mu_s)\in\Tab_k$ be a point with rational pseudo-marginals $\ty$ for which a matrix satisfying~\eqref{eq:gram} exists.
If $\sav(\ty)\le10^{-24}\,\ell(\ty)$, then a clustering of cost at most $1.33\,\ell(\ty)$ can be computed from $G$ and $\ty$ deterministically in polynomial time.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:sdp} from Theorem~\ref{thm:recover} and Lemma~\ref{lem:near}]
Let $t=10^{66}$, so that $k=t+2$.
Section~\ref{sec:solving} shows how to compute in polynomial time a rational point of $\Tab_k$ satisfying~\eqref{eq:gram} with $\ell(\ty)\le\OPT_{\mathrm{SDP}(k)}(G)+10^{-33}$, and that $\OPT_{\mathrm{SDP}(k)}(G)\ge1$ unless $\OPT(G)=0$, a case that is recognized directly.
Write $\ell=\ell(\ty)$ and $\sav=\sav(\ty)$.

If $\sav\le10^{-24}\ell$, Lemma~\ref{lem:near} gives a clustering of cost at most $1.33\,\ell$.
Otherwise, compute the solution $z$ of Theorem~\ref{thm:recover} and round it by Corollary~\ref{cor:round}.
With $A\le2\cdot10^{-33}\ell$ as in Corollary~\ref{cor:recover}, the cost of the clustering obtained is at most
\[
   \frac43\ell(y)-\frac{10^{-5}}3\sav(y)\le\frac43\ell-\frac{10^{-5}}3\sav+3A\le\Bigl(\frac43-\frac{10^{-29}}3+6\cdot10^{-33}\Bigr)\ell\le\Bigl(\frac43-3\varepsilon_0\Bigr)\ell .
\]
In both cases the cost is at most $(\frac43-3\varepsilon_0)(\OPT_{\mathrm{SDP}(k)}(G)+10^{-33})\le(\frac43-\varepsilon_0)\OPT_{\mathrm{SDP}(k)}(G)$, since $\OPT_{\mathrm{SDP}(k)}(G)\ge1$.
\end{proof}

\subsection{Recovering a solution of the cluster LP}\label{sec:recovery}

We prove Theorem~\ref{thm:recover}.
The idea is to reduce the covariances of the membership bits by conditioning on the bits of a few random vertices, as in~\cite{Barak+11,RaghavendraTan12}.
The novelty is that two different ways of sampling the same vertex are mixed, which makes the loss proportional to the LP cost.

\paragraph{One layer.}
Fix a size $s$ with $\mu_s(\emptyset)>0$.
For an integer $k'\ge1$, a \emph{local distribution of size $s$ and width $k'$} is a table of width $k'$ and of total mass $1$ that satisfies~\eqref{eq:size} for all partial assignments of size less than $k'$; we write $\langle\cdot\rangle$ for expectations in it.
A local distribution of width $k'$ is also one of every smaller width.
Dividing $\mu_s$ by $\mu_s(\emptyset)$ gives a local distribution of size $s$ and width $t+2$.
For a local distribution of width at least $2$ let
\[
  p_v:=\langle\chi_v\rangle,\qquad p_{vw}:=\langle\chi_v\chi_w\rangle,\qquad
  \operatorname{var}_v:=p_v(1-p_v),\qquad\operatorname{cov}_{vw}:=p_{vw}-p_vp_w,\qquad\mathsf V:=\sum_{v\in V}\operatorname{var}_v,
\]
where $v=w$ is allowed, so that $p_{vv}=p_v$ and $\operatorname{cov}_{vv}=\operatorname{var}_v$.
By~\eqref{eq:size},
\begin{equation}\label{eq:size-moments}
  \sum_{v\in V}p_v=s\qquad\text{and}\qquad\sum_{w\in V}p_{vw}=s\,p_v\quad\text{for every }v .
\end{equation}
The \emph{cost} of the local distribution is
\begin{equation}\label{eq:layer-cost}
   c:=\sum_{uv\in E^+}\Bigl(\frac{p_u+p_v}2-p_{uv}\Bigr)+\sum_{uv\in E^-}p_{uv}
     =\frac12\sum_{v\in V}\Bigl(\sum_{w\in\Gamma^+(v)}(p_v-p_{vw})+\sum_{w\notin\Gamma^+(v)}p_{vw}\Bigr),
\end{equation}
where $\Gamma^+(v)$ is the closed positive neighborhood of $v$; the terms with $w=v$ vanish.
If $c_s$ denotes the cost of the normalized table of size $s$, then by~\eqref{eq:cover}
\begin{equation}\label{eq:layer-sum}
   \sum_s\mu_s(\emptyset)\,c_s=\ell(\ty).
\end{equation}

\paragraph{Two ways of sampling a vertex.}
Consider a local distribution of size $s$ and width $k'\ge2$, and an event $\mathcal E$ of the form $\chi_v=1$ or $\chi_v=0$ that has positive probability.
\emph{Conditioning} on $\mathcal E$ replaces the probability $\langle\beta\rangle$ of every partial assignment $\beta$ of size at most $k'-1$ by $\langle\beta,\mathcal E\rangle/\langle\mathcal E\rangle$.
The result is a local distribution of size $s$ and width $k'-1$: condition~\eqref{eq:size} is inherited, because it holds for the assignments $(\beta,\mathcal E)$ with $\beta$ of size less than $k'-1$.
We use two random operations.
\begin{itemize}
\item A \emph{member sample} chooses a vertex $v$ with probability $p_v/s$ and conditions on $\chi_v=1$.
For a distribution on actual sets of size $s$ this amounts to revealing a uniformly random member of the set.
\item A \emph{bit sample} chooses a vertex $v$ with probability $p_v/s$, and then conditions on $\chi_v=1$ with probability $p_v$ and on $\chi_v=0$ with probability $1-p_v$.
\end{itemize}
Both operations preserve in expectation the probability of every partial assignment $\beta$ whose size is smaller than the current width.
For a bit sample this is the law of total probability; for a member sample, the expected new probability is $\sum_v\frac{p_v}s\cdot\frac{\langle\beta,\chi_v=1\rangle}{p_v}=\langle\beta\rangle$ by~\eqref{eq:size}.
In particular the numbers $p_v$ and, as long as the width is at least $3$ before the operation, the numbers $p_{vw}$ are martingales.

\begin{lemma}[Drop of the variance]\label{lem:drop}
Apply to a local distribution of width at least $2$ a \emph{mixed step}: a member sample with probability $\frac12$ and a bit sample with probability $\frac12$.
The expected decrease of $\mathsf V$ is
\[
   \mathsf D:=\frac1{2s}\sum_{\substack{v,w\in V\\ \operatorname{var}_w>0}}\frac{\operatorname{cov}_{vw}^2}{\operatorname{var}_w}.
\]
\end{lemma}
\begin{proof}
Let $p'_v$ be the value of $p_v$ after the step.
Since $\E[p'_v]=p_v$, the expected decrease of $\operatorname{var}_v=p_v-p_v^2$ is the variance of $p'_v$.
A member sample at $w$ changes $p_v$ to $p_{vw}/p_w$, that is, by $\operatorname{cov}_{vw}/p_w$; weighting by the probability $p_w/s$ of choosing $w$ gives the variance $\sum_w\operatorname{cov}_{vw}^2/(s\,p_w)$.
A bit sample at $w$ replaces $p_v$ by the conditional expectation of $\chi_v$ given $\chi_w$, whose variance is $\operatorname{cov}_{vw}^2/\operatorname{var}_w$; weighting gives $\sum_w\operatorname{cov}_{vw}^2/(s(1-p_w))$.
Vertices $w$ with $\operatorname{var}_w=0$ have $\operatorname{cov}_{vw}=0$ and contribute nothing.
Since $\frac1{p_w}+\frac1{1-p_w}=\frac1{\operatorname{var}_w}$, the two expressions, summed over $v$, add up to $2\mathsf D$; the mixed step performs each of the two operations with probability $\frac12$, so its expected decrease is $\mathsf D$.
\end{proof}

\paragraph{The conditioning procedure.}
Start from the normalized table of size $s$, a local distribution of width $t+2$, and let $c$ be its cost.
First perform one member sample.
Then choose an integer $\tau$ uniformly from $\{0,1,\dots,t-1\}$ and perform $\tau$ mixed steps.
The resulting local distribution has width $t+1-\tau\ge2$; from now on $p_v$, $p_{vw}$, $\operatorname{var}_v$, $\operatorname{cov}_{vw}$, $\mathsf V$ and $\mathsf D$ refer to it, and expectations are over the random choices made.

\begin{lemma}\label{lem:cond-bounds}
At the end of the conditioning procedure,
\[
   \E[\mathsf V]\le\frac{2c}s,\qquad\E[\mathsf D]\le\frac{2c}{st},\qquad
   \E\Bigl[\sum_{v\in V}|\Gamma^+(v)|\operatorname{var}_v\Bigr]\le4c,
   \qquad
   \E\Bigl[\sum_{v\in V}\sum_{w\in\Gamma^+(v)}|\operatorname{cov}_{vw}|\Bigr]\le\frac{4c}{\sqrt t}.
\]
\end{lemma}
\begin{proof}
For $0\le i\le t$ let $\mathsf V^{(i)}$ be the value of $\mathsf V$ after the first member sample and $i$ mixed steps, and for $0\le i<t$ let $\mathsf D^{(i)}$ be the corresponding value of $\mathsf D$; the local distributions involved have width at least $1$, and at least $2$ for $i<t$.

\emph{After the first member sample.}
In this paragraph $p_u$ and $p_{uv}$ refer to the initial table.
Suppose the first sample is $u$, and let $p'_v=p_{uv}/p_u$ be the new means.
Since $\operatorname{var}'_v=p'_v(1-p'_v)\le\min\{p'_v,1-p'_v\}$, we may bound $\operatorname{var}'_v$ by $1-p'_v$ for $v\in\Gamma^+(u)$ and by $p'_v$ otherwise.
Multiplying by the probability $p_u/s$ of the sample and summing over $u$ gives, by~\eqref{eq:layer-cost},
\[
   \E[\mathsf V^{(0)}]\le\frac1s\sum_{u\in V}\Bigl(\sum_{v\in\Gamma^+(u)}(p_u-p_{uv})+\sum_{v\notin\Gamma^+(u)}p_{uv}\Bigr)=\frac{2c}s .
\]
\emph{The first two bounds.}
By Lemma~\ref{lem:drop}, $\E[\mathsf D^{(i)}]=\E[\mathsf V^{(i)}-\mathsf V^{(i+1)}]$ for $i<t$.
Hence $\E[\mathsf V^{(i)}]$ is nonincreasing in $i$, which gives the first bound, and $\sum_{i<t}\E[\mathsf D^{(i)}]\le\E[\mathsf V^{(0)}]\le2c/s$; as $\tau$ is uniform in $\{0,\dots,t-1\}$, the second bound follows.

\emph{The third bound.}
Clearly $|\Gamma^+(v)|\operatorname{var}_v\le s\operatorname{var}_v+(|\Gamma^+(v)|-s)_+\,p_v$.
By~\eqref{eq:size-moments}, $\sum_{w\in\Gamma^+(v)}(p_v-p_{vw})\ge|\Gamma^+(v)|\,p_v-s\,p_v$, and the left side is nonnegative, so $(|\Gamma^+(v)|-s)_+\,p_v\le\sum_{w\in\Gamma^+(v)}(p_v-p_{vw})$.
The expectation of the right side is its value in the initial table, because the numbers $p_v$ and $p_{vw}$ are martingales (the width is at least $3$ before every operation performed).
Summing over $v$, this value is at most $2c$ by~\eqref{eq:layer-cost}. Together with $s\,\E[\mathsf V]\le2c$ this gives the bound $4c$.

\emph{The fourth bound.}
By the Cauchy--Schwarz inequality, omitting the terms with $\operatorname{var}_w=0$, which vanish,
\[
  \sum_{v}\sum_{w\in\Gamma^+(v)}|\operatorname{cov}_{vw}|
  =\sum_{v}\sum_{w\in\Gamma^+(v)}\frac{|\operatorname{cov}_{vw}|}{\sqrt{\operatorname{var}_w}}\sqrt{\operatorname{var}_w}
  \le\sqrt{2s\,\mathsf D}\cdot\sqrt{\sum_w|\Gamma^+(w)|\operatorname{var}_w},
\]
where we used that $w\in\Gamma^+(v)$ if and only if $v\in\Gamma^+(w)$.
Taking expectations and applying the Cauchy--Schwarz inequality once more, the result is at most $\sqrt{2s\cdot\frac{2c}{st}\cdot4c}=4c/\sqrt t$.
\end{proof}

\paragraph{Rounding at fixed size.}
At the end of the conditioning procedure we have numbers $p_v\in[0,1]$ with $\sum_vp_v=s$.
We turn them into a random set of exactly $s$ vertices by \emph{pipage rounding}~\cite{AgeevSviridenko04,Srinivasan01}.
As long as some coordinate is fractional there are at least two fractional coordinates $v,w$, because the sum is an integer; move the point along the direction that increases $p_v$ and decreases $p_w$ at the same rate, in either sense, until one of the two coordinates reaches $0$ or $1$, and choose between the two endpoints at random so that the expectation of the point is preserved.
After at most $n$ moves the point is the indicator vector of a set $S$ of size $s$.
Along each move, a product $p_vp_w$ of two different coordinates is a constant, an affine or a concave function of the position, so its expectation does not increase.
Hence, for the given $p$,
\begin{equation}\label{eq:pipage}
   \Pr[v\in S]=p_v,\qquad Q_{vw}:=\Pr[v,w\in S]\le p_vp_w\ \ (v\ne w),\qquad\sum_{vw\in\binom V2}\bigl(p_vp_w-Q_{vw}\bigr)=\frac{\mathsf V}2 ;
\end{equation}
the last identity holds because $\sum_{vw}p_vp_w=\frac12(s^2-\sum_vp_v^2)$ and $\sum_{vw}Q_{vw}=\binom s2$.

\begin{proof}[Proof of Theorem~\ref{thm:recover}]
For every size $s$ with $\mu_s(\emptyset)>0$, run the conditioning procedure and the rounding at fixed size, and let $z^{(s)}_S$ be the probability that the final set is $S$.
Put $z:=\sum_s\mu_s(\emptyset)\,z^{(s)}$.

The numbers $p_v$ are martingales throughout, so by~\eqref{eq:pipage} the final set contains $v$ with probability equal to the initial value $\mu_s(\chi_v=1)/\mu_s(\emptyset)$ of $p_v$.
This proves~\eqref{eq:exact}, and with~\eqref{eq:cover} it shows that $z$ is feasible.
All sets of the layer $s$ have size $s$, so $\sum_{uv}y_{uv}=\sum_s\binom s2\mu_s(\emptyset)$, which equals $\sum_{uv}\ty_{uv}$ by Lemma~\ref{lem:tables}\ref{it:tab-range}.

For the last claim, fix $s$ and consider the local distribution at the end of the conditioning procedure.
For a positive pair $vw$, \eqref{eq:pipage} gives $|Q_{vw}-p_{vw}|\le(p_vp_w-Q_{vw})+|\operatorname{cov}_{vw}|$. Summing over the positive pairs,
\[
   \sum_{vw\in E^+}|Q_{vw}-p_{vw}|\le\frac{\mathsf V}2+\frac12\sum_{v}\sum_{w\in\Gamma^+(v)\setminus\{v\}}|\operatorname{cov}_{vw}|=\frac12\sum_{v}\sum_{w\in\Gamma^+(v)}|\operatorname{cov}_{vw}|,
\]
because the terms with $w=v$ are the variances.
By Lemma~\ref{lem:cond-bounds} the expectation of the right side is at most $2c_s/\sqrt t$.
The contribution of the layer $s$ to $y_{vw}$ is $\mu_s(\emptyset)\,\E[Q_{vw}]$, and its contribution to $\ty_{vw}$ is $\mu_s(\emptyset)$ times the initial value of $p_{vw}$, which equals $\E[p_{vw}]$ by the martingale property.
Hence $\sum_{E^+}|y_{vw}-\ty_{vw}|\le\sum_s\mu_s(\emptyset)\cdot2c_s/\sqrt t=2\ell(\ty)/\sqrt t$ by~\eqref{eq:layer-sum}.
Nothing in the construction depends on the signs.

\emph{Explicit computation.}
For rational tables we enumerate the outcomes of the conditioning procedure, of which there are at most $t\,(3n)^{t}$, with their probabilities.
For each outcome the rounding at fixed size is replaced by a deterministic computation that maintains a probability distribution on points $x\in[0,1]^V$ with $\sum_vx_v=s$, initially concentrated at $p$.
In each round, every point of the support that has a fractional coordinate is replaced by the two endpoints of a move, with the probabilities that preserve its expectation.
After the round, the distribution is replaced by one that is supported on at most $1+n+\binom n2$ of the same points and has the same total mass and the same expectations of all the functions $x_v$ and $x_vx_w$, $v\ne w$; such a distribution is a basic feasible solution of a system of $1+n+\binom n2$ linear equations in nonnegative unknowns.
The expectations of the coordinates are preserved by the rounds and those of the products do not increase, so the final distribution, which is supported on indicator vectors of sets of size $s$ after at most $n$ rounds, satisfies~\eqref{eq:pipage}.
All coordinates that occur are integer combinations of the coordinates of $p$ and of $1$, and by Cramer's rule the bit length of the probabilities grows by at most an additive polynomial in each round; so the numbers involved have polynomial bit length.
\end{proof}

\subsection{Rounding near the half-integral pattern}\label{sec:near-half}

We now prove Lemma~\ref{lem:near}.
Throughout this subsection $(\mu_s)\in\Tab_k$ with $k\ge4$, vectors $\vo$, $\vp_{uv}$ satisfying~\eqref{eq:gram} exist, and we abbreviate $\ell=\ell(\ty)$ and $\sav=\sav(\ty)$, assuming $\sav\le10^{-24}\ell$.
If $\ell=0$ then $\ty_{uv}=1$ on positive pairs and $\ty_{uv}=0$ on negative pairs, the positive pairs form an equivalence relation by Lemma~\ref{lem:tables}\ref{it:tab-metric}, and its classes are a clustering of cost $0$.
We assume $\ell>0$.

The aim is to find a graph $\mathcal Q$ whose vertices are groups of vertices of $G$, such that $\ty$ is close to $1$ inside the groups, to $\frac12$ between groups that are adjacent in $\mathcal Q$, and to $0$ between the other groups.
We cannot expect every pair to be close to one of these three values, but the total deviation will be small.

\paragraph{Step 1: grouping the vertices.}
Define the \emph{target} $\pi_{uv}$ of a pair as $0$ if it is negative, $1$ if it is positive with $\ty_{uv}>\frac34$, and $\frac12$ if it is positive with $\ty_{uv}\le\frac34$.
A pair with target $\frac12$ has LP cost at least $\frac14$ and satisfies $(\ty_{uv}-\frac12)^2\le4\,\sav^+(\ty_{uv})$; hence there are at most $4\ell$ such pairs and their squared deviations add up to at most $4\sav$.
A pair with target $0$ or $1$ has $|\ty_{uv}-\pi_{uv}|\le16\,\sav_{uv}$, where $\sav_{uv}$ is its saving, because $(\ty_{uv}-\frac12)^2\ge\frac1{16}$ when $\ty_{uv}>\frac34$; for the same reason its squared deviation is at most $4\,\sav_{uv}$.
By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:target-dev}
   \sum_{uv}|\ty_{uv}-\pi_{uv}|\le16\,\sav+4\sqrt{\ell\,\sav},\qquad\sum_{uv}(\ty_{uv}-\pi_{uv})^2\le4\,\sav .
\end{equation}
Call a pair \emph{bad} if $|\ty_{uv}-\pi_{uv}|\ge0.01$; by~\eqref{eq:target-dev} there are at most $40000\,\sav$ bad pairs.

Let $\Theta$ be the graph on $V$ whose edges are the pairs with $\ty_{uv}\ge0.99$.
We partition $V$ into \emph{groups} by repeatedly choosing a vertex $x$ among the remaining vertices $W$ and removing the group formed by $x$ and its neighbors in $\Theta[W]$.
Define the \emph{mistakes} of this choice as the pairs inside the group that are not edges of $\Theta$ and the edges of $\Theta[W]$ with exactly one endpoint in the group.
We claim that $x$ can be chosen so that the number of mistakes is at most three times the number of bad pairs contained in the group.
Indeed, the mistakes of the choice $x$ correspond to the induced paths with two edges in $\Theta[W]$ that have $x$ as their middle vertex (the pair of endpoints is a mistake) or as an endpoint (the edge not containing $x$ is a mistake), so the total number of mistakes over all choices is three times the number of such paths.
On the other hand, the endpoints $a,b$ of an induced path $a,x,b$ satisfy $0.98\le\ty_{ab}<0.99$ by Lemma~\ref{lem:tables}\ref{it:tab-metric}, so the pair $ab$ is bad whatever its target, and it is contained in the group of $x$.
Summing over $x$ proves the claim.

Every bad pair is contained in at most one group, so the total number of mistakes is at most $120000\,\sav$; in particular at most that many edges of $\Theta$ join different groups.
Two vertices of the same group are both equal or adjacent to the vertex $x$ chosen when the group was formed, so $\ty_{uv}\ge0.98$ inside every group.

\paragraph{Step 2: the graph of groups.}
Let $V_1,\dots,V_g$ be the groups and $n_i=|V_i|$.
For $i\ne j$ let $\bar y_{ij}$ be the average of $\ty_{uv}$ over $u\in V_i$, $v\in V_j$.
By the triangle inequality and the previous remark, every such $\ty_{uv}$ differs from $\bar y_{ij}$ by at most $0.04$.
The graph $\mathcal Q$ has vertex set $[g]$, and $i,j$ are adjacent if $\bar y_{ij}\ge0.4$.
It defines new targets: $\pi'_{uv}=1$ if $u,v$ are in the same group, $\pi'_{uv}=\frac12$ if their groups are adjacent in $\mathcal Q$, and $\pi'_{uv}=0$ otherwise.
A pair that is not bad has $\pi'_{uv}=\pi_{uv}$ unless it is an edge of $\Theta$ joining different groups: if $\pi_{uv}=1$ the pair is an edge of $\Theta$; if $\pi_{uv}\in\{0,\frac12\}$ then $\ty_{uv}<0.98$, the pair joins different groups, and $\bar y_{ij}$ is at most $0.05$, respectively at least $0.45$.
Call a pair a \emph{mismatch} if it is positive and $\pi'_{uv}=0$, or negative and $\pi'_{uv}>0$; every mismatch has $\pi'_{uv}\ne\pi_{uv}$.
At most $160000\,\sav$ pairs have $\pi'_{uv}\ne\pi_{uv}$, so by~\eqref{eq:target-dev} and $\sav\le10^{-24}\ell$,
\begin{equation}\label{eq:err}
   \mathrm{err}:=\sum_{uv}|\ty_{uv}-\pi'_{uv}|+\#\{\text{mismatches}\}\le4\sqrt{\ell\,\sav}+4\cdot10^5\,\sav\le4.1\cdot10^{-12}\,\ell .
\end{equation}

From now on we count \emph{ordered} pairs $(i,j)$ of distinct groups, with weight $n_in_j$.
Let $h$ be the total weight of the ordered pairs that are edges of $\mathcal Q$.
If all pairs had the values $\pi'$ and the signs suggested by them (positive when $\pi'_{uv}>0$), the LP cost would be $\frac12$ for each of the $h/2$ pairs between adjacent groups and zero for the others.
Comparing with the true values and signs,
\begin{equation}\label{eq:h-ell}
   \bigl|\ell-\tfrac h4\bigr|\le\mathrm{err},\qquad\text{and hence}\qquad3.999\,\ell\le h\le4.001\,\ell .
\end{equation}

\paragraph{Step 3: weights on open paths.}
An \emph{open path} is an ordered triple $(i,c,j)$ of distinct groups such that $ic$ and $cj$ are edges of $\mathcal Q$ and $ij$ is not; the edges $ic,cj$ are its \emph{spokes} and $c$ its \emph{center}.
Let $\mathcal B$ be the set of ordered pairs $(i,j)$ of distinct nonadjacent groups with $\bar y_{ij}\ge0.05$, and let $h_{\mathcal B}$ be their total weight; since $\pi'=0$ on these pairs, $h_{\mathcal B}\le40\,\mathrm{err}$.
For a group $i$ let $N[i]$ be its closed neighborhood in $\mathcal Q$, and
\[
    q_i:=\sum_{j\in N[i]}n_j+\sum_{j:\,(i,j)\in\mathcal B}n_j .
\]
\begin{lemma}\label{lem:degree}
For every group $i$, $\sum_{c\in N[i]}n_c/q_c\le2$.
\end{lemma}
\begin{proof}
Among any three neighbors $j_1,j_2,j_3$ of $i$ in $\mathcal Q$, two are adjacent in $\mathcal Q$ or form a pair of $\mathcal B$: averaging Lemma~\ref{lem:tables}\ref{it:tab-four} over the vertices of the four groups gives $\bar y_{ij_1}+\bar y_{ij_2}+\bar y_{ij_3}\le1+\bar y_{j_1j_2}+\bar y_{j_1j_3}+\bar y_{j_2j_3}$, the left side is at least $1.2$, and so one of the three terms on the right is at least $0.05$.
Hence the graph on $N[i]$ whose edges are the edges of $\mathcal Q$ and the pairs of $\mathcal B$ has no independent set of size $3$ (the group $i$ is adjacent to all the others).
Give each $c\in N[i]$ an independent exponential clock of rate $n_c$, and let $c$ \emph{survive} if its clock rings before those of all its neighbors in this graph.
The survivors form an independent set, so there are at most two; and $c$ survives with probability at least $n_c/q_c$, because $c$ and its neighbors have total rate at most $q_c$.
\end{proof}
Give every open path $(i,c,j)$ the weight
\[
   M_{icj}:=\frac{n_in_jn_c}{q_c},\qquad\text{and let}\qquad M:=\sum_{(i,c,j)}M_{icj} .
\]
For every ordered edge $(i,c)$ of $\mathcal Q$, the open paths with first spoke $ic$ and center $c$ have total weight at most $n_in_c$, because $\sum_{j\in N[c]}n_j\le q_c$; hence $M\le h$.
For every ordered nonadjacent pair $(i,j)$, the open paths from $i$ to $j$ have total weight at most $2n_in_j$, by Lemma~\ref{lem:degree}.

\paragraph{Step 4: coloring the edges of $\mathcal Q$.}
Consider the weighted graph $\mathcal A$ whose vertices are the edges of $\mathcal Q$, in which two edges $e,f$ are joined with weight $\mathsf w_{ef}$ equal to the total weight of the open paths whose spokes are $e$ and $f$ (each unordered pair of spokes arises from two ordered paths).
The total edge weight of $\mathcal A$ is $M$.
A coloring of the edges of $\mathcal Q$ with red and blue is a cut of $\mathcal A$, and its uncut weight
\[
   W_{\rm mono}:=\sum_{(i,c,j)\text{ open, both spokes of the same color}}M_{icj}
\]
is the weight of the \emph{monochromatic} open paths. We need a coloring with small $W_{\rm mono}$.

For unit vectors $(\mathbf a_e)$ indexed by the edges of $\mathcal Q$ let $U(\mathbf a):=\sum_{\{e,f\}}\mathsf w_{ef}\,\|\mathbf a_e+\mathbf a_f\|^2/4$, and let $U_*$ be the minimum of $U$; for vectors $\pm\mathbf a$ this is the uncut weight.
We claim that
\begin{equation}\label{eq:Ustar}
   U_*\le8\,\mathrm{err}<10^{-11}\,h .
\end{equation}
For a pair $uv$ of vertices let $\vh_{uv}:=2\vp_{uv}-\vo$, a unit vector by~\eqref{eq:gram}.
For distinct $u,v,w$, \eqref{eq:gram} gives $\ip{\vh_{uw}}{\vh_{vw}}=4\ip{\vp_{uw}}{\vp_{vw}}-2\ty_{uw}-2\ty_{vw}+1\le4\ty_{uv}-2\ty_{uw}-2\ty_{vw}+1$, hence
\begin{equation}\label{eq:antipodal}
   \tfrac14\|\vh_{uw}+\vh_{vw}\|^2\le1-\ty_{uw}-\ty_{vw}+2\,\ty_{uv}.
\end{equation}
The right side vanishes when $\ty_{uw}=\ty_{vw}=\frac12$ and $\ty_{uv}=0$: the vectors of the two spokes of an open path are then opposite.
Choose a representative $u_i\in V_i$ of every group, independently and uniformly, and give the edge $ij$ of $\mathcal Q$ the vector $\vh_{u_iu_j}$.
By~\eqref{eq:antipodal},
\[
  U_*\le\E[U]\le\sum_{(i,c,j)}M_{icj}\bigl((\tfrac12-\bar y_{ic})+(\tfrac12-\bar y_{jc})+2\,\bar y_{ij}\bigr).
\]
By the two bounds on path weights stated before Step~4, the terms $\frac12-\bar y_{ic}$ and $\frac12-\bar y_{jc}$ contribute at most $2\sum n_in_c|\frac12-\bar y_{ic}|$ over the ordered edges $(i,c)$ of $\mathcal Q$, which is at most $4\sum_{uv}|\ty_{uv}-\pi'_{uv}|$ over the pairs between adjacent groups; and the terms $2\bar y_{ij}$ contribute at most $4\sum n_in_j\bar y_{ij}$ over the ordered nonadjacent pairs, which is at most $8\sum_{uv}|\ty_{uv}-\pi'_{uv}|$ over the pairs between nonadjacent groups.
This proves $U_*\le8\,\mathrm{err}$, and the numerical bound follows from~\eqref{eq:err} and~\eqref{eq:h-ell}.

A random hyperplane through the origin gives two unit vectors the same sign with probability at most half the norm of their sum, so cutting optimal vectors by a random hyperplane gives $\E[W_{\rm mono}]\le\sqrt{M\,U_*}$ by the Cauchy--Schwarz inequality.
To obtain a deterministic algorithm that does not need the vectors, we use the recursive spectral partitioning of~\citet{trevisan}, which we now describe; it yields
\begin{equation}\label{eq:Wmono}
    W_{\rm mono}\le2\sqrt{4.4\cdot10^{-11}\,h\,M}\le1.4\cdot10^{-5}\,h .
\end{equation}
The procedure removes the vertices of $\mathcal A$ in stages and fixes their colors at the end.
Suppose that the vertices not yet removed span edges of total weight $M'>0$.
First remove those among them that have no edge to another remaining vertex; each of these \emph{isolated} vertices is regarded as a removed set by itself and receives an arbitrary color.
There is a nonzero vector $(\xi_e)$ of rational numbers, indexed by the remaining vertices of $\mathcal A$, with
\begin{equation}\label{eq:rayleigh}
   \frac{\sum_{\{e,f\}}\mathsf w_{ef}\,(\xi_e+\xi_f)^2}{\sum_{\{e,f\}}\mathsf w_{ef}\,(\xi_e^2+\xi_f^2)}<2.2\cdot10^{-11}\,\frac h{M'} .
\end{equation}
Indeed, for the optimal vectors of the whole graph, summing the numerators and the denominators over the coordinates gives a ratio of at most $4U_*/(2M')$, so some coordinate has a ratio at most $2U_*/M'<2\cdot10^{-11}h/M'$; and a vector satisfying~\eqref{eq:rayleigh} can be found in exact arithmetic, by symmetric Gaussian elimination applied to the quadratic form obtained by subtracting the right side times the denominator from the numerator, which is not positive semidefinite.
Scale so that $\max_e|\xi_e|=1$.
For a threshold $\rho\in(0,1]$, take the set $\mathcal A_\rho$ of the vertices with $\xi_e^2\ge\rho$ and color them according to the sign of $\xi_e$.
The \emph{charge} of $\mathcal A_\rho$ is twice the weight of the uncut edges inside it plus the weight of the edges that leave it.
For uniformly random $\rho$, an edge $\{e,f\}$ is charged $\mathsf w_{ef}|\xi_e^2-\xi_f^2|$ in expectation if $\xi_e,\xi_f$ have opposite signs and $\mathsf w_{ef}(\xi_e^2+\xi_f^2)$ if they have the same sign; in both cases this is at most $\mathsf w_{ef}|\xi_e+\xi_f|(|\xi_e|+|\xi_f|)$.
Define the \emph{total degree} of a set of remaining vertices as the sum, over its vertices, of the weights of their edges to remaining vertices; the expected total degree of $\mathcal A_\rho$ is the denominator of~\eqref{eq:rayleigh}.
By the Cauchy--Schwarz inequality the expected charge is at most $\sqrt{2\cdot2.2\cdot10^{-11}h/M'}$ times the expected total degree, so some threshold, found by enumeration, gives a nonempty set whose charge is at most $\sqrt{4.4\cdot10^{-11}h/M'}$ times its total degree, hence at most twice that factor times the weight of the edges that meet it.
Remove this set and repeat on the rest, until no edge remains.
Finally process the removed sets in the reverse order of their removal, and exchange the two colors of a set, as a whole, whenever this decreases the uncut weight between it and the sets removed after it, the isolated vertices included.
Attribute to each removed set the uncut weight inside it plus the uncut weight between it and the sets removed after it, so that every uncut edge is attributed to exactly one set.
An isolated vertex has no edge to the sets removed after it, so nothing is attributed to it.
For a set $\mathcal A_\rho$, the exchange ensures that the uncut weight between it and later sets is at most half the weight of the edges that leave it; hence the weight attributed to it is at most half its charge, and therefore at most $\sqrt{4.4\cdot10^{-11}h/M'}$ times the weight of the edges removed with it.
Summing over the sets and comparing with $\int_0^M\rho^{-1/2}\,d\rho=2\sqrt M$ gives~\eqref{eq:Wmono}, using $M\le h$.

\paragraph{Step 5: pivoting on a two-colored graph.}
The last step is combinatorial.
For a partition of a set of groups, its \emph{gain} is the weight of the ordered edges of $\mathcal Q$ inside its parts minus the weight of the ordered non-edges inside its parts.
A \emph{run} builds a partition of $[g]$ one part at a time: it repeatedly chooses a remaining group $i$ (the pivot) and removes either the \emph{full} part, consisting of $i$ and all its remaining neighbors, or the \emph{red} part, consisting of $i$ and its remaining neighbors along red edges.
A second run does the same with the colors exchanged.

\begin{lemma}\label{lem:pivot-colors}
For every red-blue coloring of the edges of $\mathcal Q$, one of the two runs, with suitably chosen pivots, produces a partition of gain at least
\[
     0.35\,h-2.35\sqrt{2\,W_{\rm mono}\,(h+h_{\mathcal B})} .
\]
\end{lemma}
\begin{proof}
Let $\kappa_1=0.83$, $\kappa_2=-0.13$ and $\lambda=(\kappa_1-\kappa_2)/(4+\kappa_1+\kappa_2)$.
We show that the first run can achieve a gain of at least $\kappa_1$ times the ordered weight of the red edges plus $\kappa_2$ times that of the blue edges, minus a \emph{correction} defined as follows.
For a group $i$, let $O^{\rm r}_i$ and $O^{\rm b}_i$ be the weights of the ordered pairs of nonadjacent red neighbors of $i$, respectively of nonadjacent blue neighbors of $i$; the correction is
\begin{equation}\label{eq:correction}
   \sum_in_i\Bigl((2+\kappa_1)\frac{O^{\rm r}_i}{n_i+\sqrt{O^{\rm r}_i}}+(2+\kappa_2)\frac{O^{\rm b}_i}{n_i+\sqrt{O^{\rm b}_i}}\Bigr).
\end{equation}
The term of a group can only decrease when other groups are removed.

\emph{One step.}
Consider the subgraph induced by the remaining groups; in this step all quantities, including $O^{\rm r}_i$, $O^{\rm b}_i$ and the correction, are computed in this subgraph. Let $r_i$ and $b_i$ be the total weights of the red and of the blue neighbors of $i$.
Define
\begin{gather*}
  \mathsf A=\sum_in_ir_i(r_i+n_i),\qquad\mathsf B=\sum_in_ib_i(b_i+n_i),\qquad\mathsf C=\sum_in_ir_ib_i,\qquad\mathsf S=\sum_in_i^2b_i,\\
  O_{\rm r}=\sum_in_iO^{\rm r}_i,\qquad O_{\rm b}=\sum_in_iO^{\rm b}_i,
\end{gather*}
let $\mathsf X$ be the sum of $n_in_jn_c$ over the ordered triples $(i,c,j)$ in which $ci$ and $cj$ are red edges and $ij$ is a blue edge, and let $\mathsf Y$ be the same with the colors exchanged.
For each pivot $i$ and each of the two kinds of parts we compute the gain of the part and the ordered weights of the red and of the blue edges that have at least one endpoint in the part (the edges \emph{touched}); summing over the pivots with weights $n_i$ gives the following totals.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
part & gain & red edges touched & blue edges touched\\
\midrule
red & $\mathsf A-2O_{\rm r}$ & $\mathsf A+\mathsf X+O_{\rm r}$ & $2\mathsf C+2\mathsf S-\mathsf X$\\
full & $\mathsf A+\mathsf B-2\mathsf C+4(\mathsf X+\mathsf Y)-2O_{\rm r}-2O_{\rm b}$ & $\mathsf A+2\mathsf C-\mathsf X-\mathsf Y+O_{\rm r}$ & $\mathsf B+2\mathsf C-\mathsf X-\mathsf Y+O_{\rm b}$\\
\bottomrule
\end{tabular}
\end{center}
To verify the first row, note that the ordered pairs of distinct groups inside the red parts have total weight $\sum_in_i(2n_ir_i+r_i^2)-\sum_jn_j^2r_j=\mathsf A$; the non-edges among them have weight $O_{\rm r}$ and count twice against the gain.
The red edges inside the red parts have weight $\mathsf A-\mathsf X-O_{\rm r}$, since the pairs of red neighbors of the pivot that are joined by a blue edge have weight $\mathsf X$; the red edges touched are obtained by adding the red degrees of the members of the part, which gives $2\mathsf A$, and subtracting the internal ones once.
Similarly the blue degrees add up to $2\mathsf C+2\mathsf S$, and the blue edges inside the red parts have weight $\mathsf X$.
For the second row, the pairs inside the full parts have weight $\mathsf A+\mathsf B+2\mathsf C$.
A triangle with two red edges and one blue edge contributes $2n_in_jn_c$ to $\mathsf X$ and $4n_in_jn_c$ to the weight of the adjacent pairs formed by a red and a blue neighbor of a pivot, and symmetrically for $\mathsf Y$; hence the non-edges inside the full parts have weight $O_{\rm r}+O_{\rm b}+2(\mathsf C-\mathsf X-\mathsf Y)$, the red edges inside them have weight $\mathsf A+\mathsf X+\mathsf Y-O_{\rm r}$, and the blue ones $\mathsf B+\mathsf X+\mathsf Y-O_{\rm b}$.
The degrees add up to $2\mathsf A+2\mathsf C$ and $2\mathsf B+2\mathsf C$.

Subtract from the gain $\kappa_1$ times the red edges touched and $\kappa_2$ times the blue edges touched, in each row, and add the first row to $\lambda$ times the second.
The coefficient of $\mathsf X$ is $-(\kappa_1-\kappa_2)+\lambda(4+\kappa_1+\kappa_2)=0$, the coefficient $\lambda(4+\kappa_1+\kappa_2)$ of $\mathsf Y$ is positive, and the term $-2\kappa_2\mathsf S$ is nonnegative. Dropping the last two, the result is at least
\[
  (1-\kappa_1)(1+\lambda)\,\mathsf A+\lambda(1-\kappa_2)\,\mathsf B-2\bigl(\kappa_2+(1+\kappa_1+\kappa_2)\lambda\bigr)\mathsf C
  -(1+\lambda)(2+\kappa_1)\,O_{\rm r}-\lambda(2+\kappa_2)\,O_{\rm b}.
\]
The first three terms have a nonnegative sum, because $\mathsf C^2\le\mathsf A\mathsf B$ by the Cauchy--Schwarz inequality and
\[
    (1-\kappa_1)(1+\lambda)\cdot\lambda(1-\kappa_2)-\bigl(\kappa_2+(1+\kappa_1+\kappa_2)\lambda\bigr)^2>0.00006>0 .
\]
The last two terms are compensated by the decrease of the correction~\eqref{eq:correction}: the group $i$ is removed by all red parts whose pivot is $i$ or a red neighbor of $i$, and by all full parts whose pivot is $i$ or a neighbor of $i$, of total weight at least $(1+\lambda)(n_i+r_i)$ and also at least $\lambda(n_i+b_i)$ in the weighted sum; when $i$ is removed its term of the correction disappears, and $n_i+r_i\ge n_i+\sqrt{O^{\rm r}_i}$, $n_i+b_i\ge n_i+\sqrt{O^{\rm b}_i}$.
Consequently some pivot and some kind of part have a gain at least $\kappa_1$ times the red weight touched plus $\kappa_2$ times the blue weight touched minus the decrease of the correction.
Choosing such a part at every step and adding up proves the claim for the first run, since every edge is touched exactly once.

\emph{The two runs.}
The second run achieves the same with the colors exchanged.
The average of the two guarantees is $\frac{\kappa_1+\kappa_2}2h=0.35\,h$ minus the average correction, which is $\frac{4+\kappa_1+\kappa_2}2=2.35$ times the sum over $i$ and over the two colors of $n_iO/(n_i+\sqrt O)$ with $O\in\{O^{\rm r}_i,O^{\rm b}_i\}$.
Since $\sqrt O\le q_i-n_i$, we have $O/(n_i+\sqrt O)\le\sqrt{O/q_i}\,\sqrt{q_i-n_i}$.
By the Cauchy--Schwarz inequality, and because $\sum_in_i(O^{\rm r}_i+O^{\rm b}_i)/q_i=W_{\rm mono}$ and $\sum_in_i(q_i-n_i)=h+h_{\mathcal B}$, the sum is at most $\sqrt{2\,W_{\rm mono}(h+h_{\mathcal B})}$.
The better of the two runs is at least as good as their average.
\end{proof}

The pivots in Lemma~\ref{lem:pivot-colors} can be found by enumeration.
To avoid the square roots in~\eqref{eq:correction}, fix for every group a rational upper bound on its initial term of the correction and charge it when the group is removed; the argument above uses only these charges, since the terms are monotone.
Choosing the upper bounds with total excess at most $10^{-4}h$, we obtain in polynomial time a partition of $[g]$ of gain at least $0.35\,h-2.35\sqrt{2W_{\rm mono}(h+h_{\mathcal B})}-10^{-4}h$.

\begin{proof}[Proof of Lemma~\ref{lem:near}]
Carry out Steps 1--5.
By~\eqref{eq:Wmono}, $h_{\mathcal B}\le40\,\mathrm{err}$ and~\eqref{eq:err}, the partition of $[g]$ obtained has gain at least $0.337\,h$.
Its cost with respect to $\mathcal Q$, namely the weight of the ordered edges between different parts plus that of the ordered non-edges inside parts, is $h$ minus the gain, hence at most $0.663\,h$.
Replace every group by its vertices.
If the signs were those suggested by $\pi'$, the resulting clustering of $V$ would have $0.663\,h/2$ disagreements at most; each mismatch adds at most one.
By~\eqref{eq:err} and~\eqref{eq:h-ell} its cost is therefore at most $0.3315\cdot4.001\,\ell+\mathrm{err}\le1.33\,\ell$.
All steps are deterministic and take polynomial time.
\end{proof}

\subsection{Solving the relaxation}\label{sec:solving}

It remains to justify the two facts about the relaxation used in the proof of Theorem~\ref{thm:sdp}; the width $k$ is a constant here.

\emph{Lower bound on the optimum.}
If the graph of positive pairs is a disjoint union of cliques, these cliques form a clustering of cost $0$.
Otherwise there are vertices $u,v,w$ with $uw,vw\in E^+$ and $uv\in E^-$, and every point of $\Tab_k$ has $\ell(\ty)\ge(1-\ty_{uw})+(1-\ty_{vw})+\ty_{uv}\ge1$ by Lemma~\ref{lem:tables}\ref{it:tab-metric}.

\emph{Approximate optimization.}
The feasible region is defined by rational linear equations and inequalities in polynomially many variables, together with the positive semidefiniteness of one matrix.
We may assume $n\ge3$, since otherwise the graph of positive pairs is a disjoint union of cliques.
We apply the ellipsoid method~\cite{ellipsoid}, for which it suffices to exhibit, inside the affine hull of the region, a ball of radius at least $n^{-O(k)}$ contained in it, and a ball of radius $n^{O(k)}$ containing it.
First add the equations $\mu_s(\beta)=0$ for the partial assignments $\beta$ with more than $s$ ones or more than $n-s$ zeros; they are implied by~\eqref{eq:size} and nonnegativity.
Consider the following random clustering: choose $s\in[n]$ uniformly and a uniformly random set of $s$ vertices as one cluster, and let all other vertices be singletons.
The average of the corresponding feasible points is feasible.
In it, every partial assignment of the layer $s$ that is not forced to vanish has mass at least $n^{-k-1}$; every inequality in~\eqref{eq:gram} has slack at least $1/(n\binom n2)$, the probability that the clustering consists of the cluster $\{u,v\}$ and singletons; and the matrix is positive definite with least eigenvalue at least $n^{-O(1)}$, because it dominates $1/(n\binom n2)$ times the sum of the rank-one matrices of the clustering into singletons and of the clusterings with one cluster of size two, whose vectors $(1,0)$ and $(1,\mathbf e_{uv})$ form a basis.
All variables are bounded by $n$: $s\,\mu_s(\emptyset)=\sum_v\mu_s(\chi_v=1)\le n$ by~\eqref{eq:size} and~\eqref{eq:cover}, and the entries of the Gram matrix are at most $1$ in absolute value.
After the equations have been eliminated by Gaussian elimination, which keeps the bit lengths of the two radii polynomial, the ellipsoid method applies, with a separation oracle that checks the linear constraints and, when the matrix is not positive semidefinite, finds by symmetric Gaussian elimination a vector on which its quadratic form is negative.
It yields a rational feasible point whose objective value is within any prescribed inverse-polynomial additive error of the optimum; we need the constant error $10^{-33}$.

\section{Polynomial-size linear programs stop at \texorpdfstring{$4/3$}{4/3}}\label{sec:lp}

In this section instances have unit masses and their own signs, and the vertex set of an instance on $N$ vertices is $[N]$.
For an instance $G$ and a clustering $\mathcal P$ of its vertex set we write $\cost_G(\mathcal P)$ for the number of disagreements, to make the dependence on $G$ explicit.

\subsection{The model and the result}\label{sec:lp-model}

We restate the model of the introduction.
A \emph{linear programming formulation} of \mindisagree{} on $N$ vertices consists of
\begin{itemize}
\item a nonempty polyhedron $K$ in some space $\R^{D}$, given by finitely many linear equations and inequalities;
\item a point $\phi(\mathcal P)\in K$ for every clustering $\mathcal P$ of $[N]$;
\item an affine function $f_G:\R^D\to\R$ for every instance $G$ on $[N]$, such that $f_G(\phi(\mathcal P))=\cost_G(\mathcal P)$ for all $G$ and $\mathcal P$.
\end{itemize}
Its \emph{size} is the number of inequalities in the description of $K$.
For a number $\alpha\ge1$, it \emph{certifies factor $\alpha$ on a set $\mathcal G$ of instances} if $f_G(x)\ge\OPT(G)/\alpha$ for all $x\in K$ and $G\in\mathcal G$, and it certifies factor $\alpha$ if this holds for the set of all instances on $[N]$.
Then $\OPT(G)/\alpha\le\min_Kf_G\le\OPT(G)$, so solving the linear program approximates the optimum within a factor $\alpha$.

\begin{theorem}\label{thm:lp}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item\label{it:lp-upper} For every $\varepsilon>0$ and every $N$ there is a linear programming formulation of \mindisagree{} on $N$ vertices of size $N^{O(1/\varepsilon^2)}$ that certifies factor $\frac43+\varepsilon$.
\item\label{it:lp-lower} For every $1\le\alpha<\frac43$ there is an integer $\Delta_0$ such that for every integer $a\ge1$ there is an integer $N_0$ with the following property: for every $N\ge N_0$, every linear programming formulation on $N$ vertices that certifies factor $\alpha$ on the set of instances whose graph of positive pairs has maximum degree at most $\Delta_0$ has more than $N^a$ inequalities.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:lp} implies Theorem~\ref{thm:lp-intro}.
Part~\ref{it:lp-upper} is a consequence of the results of the previous sections.

\begin{proof}[Proof of Theorem~\ref{thm:lp}\ref{it:lp-upper}]
Let $t=\lceil(16/(3\varepsilon))^2\rceil$ and $k=t+2$, and take as $K$ the polytope $\Tab_k$ of Definition~\ref{def:tables}, which has $N^{O(k)}$ variables and inequalities.
The point of a clustering is its family of tables, and $f_G$ is the affine function $\ell(\ty)$ of the pseudo-marginals, formed with the signs of $G$; it agrees with the cost on clusterings.
For a point of $\Tab_k$, Theorem~\ref{thm:recover} and Corollary~\ref{cor:recover} give a feasible solution of the cluster LP of $G$ with $\ell(y)\le(1+4/\sqrt t)\,\ell(\ty)$, and by Corollary~\ref{cor:round}
\[
   \OPT(G)\le\tfrac43\,\ell(y)\le\tfrac43\bigl(1+\tfrac4{\sqrt t}\bigr)\ell(\ty)\le\bigl(\tfrac43+\varepsilon\bigr)f_G .\qedhere
\]
\end{proof}

By Theorem~\ref{thm:sdp}, adding one positive semidefinite matrix to this formulation certifies a factor below $\frac43$.
The rest of the section proves part~\ref{it:lp-lower}.

\subsection{Signed measures on permutations and the transfer theorem}\label{sec:lp-transfer}

A clustering can be relabeled by a permutation of the vertices.
For a clustering $\mathcal P$ of $[m]$ and a permutation $h$ in the symmetric group $\Sym_m$ we write $h\mathcal P:=\{h(P):P\in\mathcal P\}$.
For an instance $G$ on $[m]$ and $\sigma\in\Sym_m$, let $\sigma G$ be the instance in which the pair $\sigma(u)\sigma(v)$ has the sign that $uv$ has in $G$; thus $\cost_{\sigma G}(\sigma\mathcal P)=\cost_G(\mathcal P)$ and $\OPT(\sigma G)=\OPT(G)$.

\begin{definition}[Locally positive measures]\label{def:local-positive}
A \emph{local event of order $k$} in $\Sym_m$ is a set of the form $\{h:h(x_1)=y_1,\dots,h(x_j)=y_j\}$ with $j\le k$.
A signed measure $\mu_0$ on $\Sym_m$ is \emph{locally positive of order $k$} if $\mu_0(\Sym_m)=1$ and $\mu_0(E)\ge0$ for every local event $E$ of order $k$.
\end{definition}

A condition on a preimage, $h^{-1}(y)=x$, is the same as the condition $h(x)=y$, so local events may also prescribe preimages.
A probability measure is locally positive of every order.
A signed measure that is locally positive behaves like a probability measure for all statistics that inspect at most $k$ values of the permutation, but the integral of a general function against it can be negative even if the function is positive.

For an instance $G_0$ on $[m]$ and an integer $L\ge1$, the instance $G_0^{(L)}$ consists of $L$ disjoint copies of $G_0$: its vertex set is $[m]\times[L]$, identified with $[mL]$, the pairs inside a \emph{block} $[m]\times\{j\}$ have the signs of $G_0$, and all pairs between different blocks are negative.
Every clustering can be refined along the blocks without increasing its cost, so $\OPT(G_0^{(L)})=L\cdot\OPT(G_0)$.

\begin{theorem}[Transfer]\label{thm:transfer}
For all integers $a\ge1$ and $d\ge1$ there is an integer $k$ with the following property.
Let $m$ be a multiple of $d$, let $G_0$ be an instance on $[m]$, let $\mathcal P_0$ be a partition of $[m]$ into parts of size $d$, and let $\mu_0$ be a signed measure on $\Sym_m$ that is locally positive of order $k$.
Let $\alpha\ge1$, and suppose that for infinitely many integers $L$ there is a linear programming formulation on $N=mL$ vertices with at most $N^a$ inequalities that certifies factor $\alpha$ on the set of all relabelings $\sigma G_0^{(L)}$, $\sigma\in\Sym_N$.
Then
\begin{equation}\label{eq:transfer}
   \OPT(G_0)\ \le\ \alpha\int\cost_{G_0}(h\mathcal P_0)\,d\mu_0(h).
\end{equation}
\end{theorem}

If $\mu_0$ is a probability measure,~\eqref{eq:transfer} holds trivially with $\alpha=1$.
The content of the theorem is that a signed measure, whose integral of the cost may be far below $\OPT(G_0)$, still gives a valid bound, provided that it cannot be told apart from a probability measure by local events.
This is immediate for the cost itself, which depends on the images of two points at a time; the difficulty is that the inequalities of an arbitrary linear program may depend on the whole clustering.
The proof is given in Sections~\ref{sec:lp-slack}--\ref{sec:lp-finish}.
We first use the theorem to prove Theorem~\ref{thm:lp}\ref{it:lp-lower}.

\subsection{The finite example}\label{sec:lp-example}

The instance $G_0$ is again a line graph, of a graph that looks locally like a tree, and the signed measure comes from distributions on cuts of that graph that cut almost every edge.

\begin{lemma}[Hosts]\label{lem:lp-host}
For every $\eta>0$ there is an even integer $d$ such that for every integer $g_0$ there is a simple $d$-regular graph $H=(X,F)$ of girth greater than $g_0$ in which every set $Y\subseteq X$ contains at least $\bigl((|Y|/|X|)^2-\eta\bigr)|F|$ edges.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:lift} to the set $\Omega=\{\omega\}$ and the list consisting of the single occurrence $(\omega,\omega,\omega)$, with $D_1=3$, $r=\max\{g_0,3\}$ and $\epsilon=\eta$.
Let $Q\ge Q_0$, where $Q_0$ is the number given by that lemma, let $X$ be the fiber of $\omega$, of size $Q$, and let the edges of $H$ be the pairs $\{x_1,x_2\}$ for the $sQ$ triples $(x_1,x_2,x_3)$ of the lifting.
By~\ref{it:lift-girth}, the first two entries of a triple are different, different triples give different pairs, and a cycle of length $j$ in $H$ would give a cycle of length $2j$ in the incidence multigraph; hence $H$ is a simple graph of girth greater than $r$.
By~\ref{it:lift-reg} every vertex is the first entry of $s$ triples and the second entry of $s$ triples, so $H$ is regular of degree $d=2s$, which depends on $\eta$ only.
By~\ref{it:lift-box}, applied with $Y_1=Y_2=Y$ and $Y_3=X$, at least a fraction $(|Y|/Q)^2-\eta$ of the edges lie inside $Y$.
\end{proof}

For a graph $H=(X,F)$, let $G_H$ be the instance whose vertex set is $F\times\{0,1\}$, the edges of two disjoint copies of $H$, in which $(e,c)$ and $(e',c')$ form a positive pair if and only if $c=c'$ and the edges $e\ne e'$ share an endpoint.
If $H$ is $d$-regular with $n_0$ vertices, then $G_H$ has $m=n_0d$ vertices, positive degree $2(d-1)$ and $|E^+|=2n_0\binom d2$ positive pairs.

\begin{lemma}[The true cost]\label{lem:lp-cost}
Let $0<\eta\le\frac16$, and let $H$ be a triangle-free $d$-regular graph in which every set $Y$ of vertices contains at least $((|Y|/|X|)^2-\eta)|F|$ edges.
Then $\OPT(G_H)\ge(\frac23-\eta)\,|E^+|$.
\end{lemma}
\begin{proof}
The pairs between the two copies are negative, so it suffices to prove that every clustering of the line graph of one copy has cost at least $(\frac23-\eta)n_0\binom d2$.
As in Lemma~\ref{lem:assign}, if a cluster $S$ contains two edges that share the endpoint $x$, and $S_x$ is the set of edges of $S$ at $x$, then every other edge of $S$ meets at most one edge of $S_x$, because $H$ has no triangle, so splitting $S$ into $S_x$ and $S\setminus S_x$ does not increase the cost.
Hence there is an optimal clustering that arises from an assignment of every edge to one of its endpoints, and its cost is $n_0\binom d2-\sum_x\binom{a_x}2$, where $a_x$ is the number of edges assigned to $x$.

Order the vertices so that $a_1\ge\dots\ge a_{n_0}$.
The edges assigned to the first $j$ vertices are not contained in the set of the other $n_0-j$ vertices, so by the hypothesis
\[
   \sum_{i\le j}a_i\le|F|\Bigl(1-\bigl(1-\tfrac j{n_0}\bigr)^2+\eta\Bigr)=\sum_{i\le j}b_i+\eta\,|F|,\qquad\text{where}\quad b_i:=d\Bigl(1-\frac{i-\frac12}{n_0}\Bigr).
\]
The sequence $a_i+b_i$ is nonnegative, nonincreasing and at most $2d$, so summation by parts, as in the proof of Theorem~\ref{thm:hardness}, gives $\sum_i(a_i^2-b_i^2)\le2d\,\eta\,|F|=\eta\,n_0d^2$.
Moreover $\sum_ib_i^2\le n_0d^2\int_0^1(1-x)^2dx=\frac13n_0d^2$, by the convexity of the integrand.
Therefore
\[
   \sum_x\binom{a_x}2=\frac12\Bigl(\sum_xa_x^2-|F|\Bigr)\le\frac{n_0d}2\Bigl(d\bigl(\tfrac13+\eta\bigr)-\tfrac12\Bigr)\le\bigl(\tfrac13+\eta\bigr)\,n_0\binom d2,
\]
where the last inequality uses $\frac13+\eta\le\frac12$.
\end{proof}

The next lemma provides distributions on the cuts of $H$ that are consistent on small sets of vertices and cut almost every edge.
The construction of~\citet{cmm} gives such distributions even when the number of vertices inspected grows with the graph; for a constant number of vertices the following direct argument suffices.

\begin{lemma}[Local distributions on cuts]\label{lem:lp-cuts}
For every $\epsilon>0$ and every integer $b_0\ge2$ there is an integer $g_0$ such that every graph $H=(X,F)$ of girth greater than $g_0$ has the following property.
There are probability distributions $\nu_T$ on $\{0,1\}^T$, one for each set $T\subseteq X$ with $|T|\le b_0$, which are consistent (the marginal of $\nu_T$ on $T'\subseteq T$ is $\nu_{T'}$), such that for every edge $xx'\in F$ the two bits are equal with probability at most $\epsilon$ under $\nu_{\{x,x'\}}$.
\end{lemma}
\begin{proof}
Choose $0<\rho<1$ and $0<\lambda<1$ such that $\arccos((1-\lambda)\rho)/\pi\le\epsilon$, an integer $h_0\ge1$ with $b_0\rho^{h_0}<\lambda$, and $g_0:=b_0^2h_0+3$.
Let $H$ have girth greater than $g_0$, and define a symmetric matrix $\mathsf R$ indexed by $X$ with ones on the diagonal and
\[
  \mathsf R_{xx'}:=(1-\lambda)(-\rho)^{\dist_H(x,x')}\ \ \text{if }1\le\dist_H(x,x')\le h_0,\qquad\mathsf R_{xx'}:=0\ \ \text{if }\dist_H(x,x')>h_0 .
\]
We claim that every principal submatrix of $\mathsf R$ indexed by a set $T$ of at most $b_0$ vertices is positive semidefinite.
Choose a shortest path between any two vertices of $T$ at distance at most $h_0$.
The union of these paths has fewer than $b_0^2h_0$ edges, so it contains no cycle; together with the vertices of $T$ that lie on none of the paths, as components with a single vertex, it is a forest $\mathcal F$.
Choose a vertex of each component of $\mathcal F$ as its \emph{root}, put an independent standard Gaussian at every root, and propagate along the edges: the value at a vertex is $-\rho$ times the value at its neighbor closer to the root plus an independent Gaussian of variance $1-\rho^2$.
The covariance of the values at two vertices is $(-\rho)^{j}$ if they are at distance $j$ in $\mathcal F$, and $0$ if they are in different components.
Let $\mathsf C$ be the covariance matrix of the values at the vertices of $T$.
Two vertices of $T$ at distance $j\le h_0$ in $H$ are at distance $j$ in $\mathcal F$ as well, so the matrix $(1-\lambda)\mathsf C+\lambda I$ agrees with the submatrix of $\mathsf R$ on the diagonal and on these pairs.
On the other pairs the entry of $\mathsf R$ is $0$ and that of $(1-\lambda)\mathsf C$ is at most $\rho^{h_0+1}$ in absolute value.
Thus the submatrix of $\mathsf R$ is $(1-\lambda)\mathsf C$ plus a symmetric matrix with diagonal entries $\lambda$ and off-diagonal absolute row sums at most $b_0\rho^{h_0}<\lambda$, which is positive semidefinite.

Let $\nu_T$ be the distribution of the signs of a centered Gaussian vector with covariance matrix $\mathsf R|_{T\times T}$, the two signs being coded by $0$ and $1$.
These distributions are consistent, because a marginal of a Gaussian vector is the Gaussian vector with the corresponding submatrix.
For an edge, the correlation is $-(1-\lambda)\rho$, and two centered Gaussians with correlation $-\varrho$ have equal signs with probability $\arccos(\varrho)/\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lp}\ref{it:lp-lower} from Theorem~\ref{thm:transfer}]
Let $1\le\alpha<\frac43$.
Choose $0<\eta<\frac16$ and $\epsilon>0$ such that $(\frac23-\eta)/\alpha>\frac12+\epsilon$, let $d$ be given by Lemma~\ref{lem:lp-host} for $\eta$, and let $\Delta_0:=2(d-1)$; these numbers depend on $\alpha$ only.
Now let $a\ge1$, let $k$ be given by Theorem~\ref{thm:transfer} for the exponent $a+1$ and the part size $d$, and let $b_0:=\max\{k,d+1\}$.
Let $g_0\ge3$ be given by Lemma~\ref{lem:lp-cuts} for $\epsilon$ and $b_0$, and let $H=(X,F)$ be a graph as in Lemma~\ref{lem:lp-host} of girth greater than $g_0$, with $n_0$ vertices.
Let $G_0:=G_H$, on $m=n_0d$ vertices; by Lemma~\ref{lem:lp-cost}, $\OPT(G_0)\ge(\frac23-\eta)|E^+|$.

\emph{The partition and the measure.}
Orient every edge of $H$ arbitrarily.
For an edge $e$ directed from $x$ to $x'$, we call $x$ the \emph{tail} of $e$ and say that $e$ \emph{leaves} $x$ and \emph{enters} $x'$; put the vertex $(e,0)$ of $G_0$ in the part $P_x$ and the vertex $(e,1)$ in the part $P_{x'}$.
This defines a partition $\mathcal P_0=\{P_x:x\in X\}$ of the vertex set of $G_0$ into parts of size $d$.
For a vector of bits $c\in\{0,1\}^X$, let $\pi_c$ be the permutation that exchanges $(e,0)$ and $(e,1)$ for every edge $e$ whose tail $x$ has $c_x=1$, and fixes the other vertices.
Let $(\nu_T)$ be the distributions of Lemma~\ref{lem:lp-cuts}, and let $\nu$ be the signed measure on $\{0,1\}^X$ given by
\[
    \nu(c):=2^{-n_0}\sum_{T\subseteq X,\ |T|\le b_0}\hat\nu(T)\,(-1)^{\sum_{x\in T}c_x},\qquad\hat\nu(T):=\E_{c\sim\nu_T}\Bigl[(-1)^{\sum_{x\in T}c_x}\Bigr].
\]
By the consistency of the $\nu_T$, the marginal of $\nu$ on every set $T$ of at most $b_0$ coordinates is $\nu_T$; in particular $\nu$ has total mass $1$.
Let $\mu_0$ be the image of $\nu$ under $c\mapsto\pi_c$, a signed measure on the permutations of the vertex set of $G_0$.
The image under $\pi_c$ of a vertex $(e,i)$ depends only on the bit of the tail of $e$.
A local event of order $k$ is therefore determined by at most $k\le b_0$ bits and has nonnegative measure: $\mu_0$ is locally positive of order $k$.

\emph{The cost under the measure.}
In the clustering $\pi_c\mathcal P_0$, the part of a vertex $x$ of $H$ contains, for every edge leaving $x$, the copy $c_x$ of that edge, and for every edge $e$ entering $x$ from $x'$, the copy $1-c_{x'}$ of $e$; this is the copy $c_x$ if the edge is cut by $c$ (that is, $c_{x'}\ne c_x$) and the other copy if it is uncut.
Let $k_x$ be the number of uncut edges entering $x$.
The part of $x$ thus consists of $d-k_x$ edges at $x$ in one copy of $H$ and $k_x$ edges at $x$ in the other copy; as $H$ is simple, it contains $k_x(d-k_x)$ negative pairs and $\binom d2-k_x(d-k_x)$ positive pairs.
Since $|E^+|=2n_0\binom d2$,
\[
  \cost_{G_0}(\pi_c\mathcal P_0)=\frac{|E^+|}2+2\sum_{x\in X}k_x(d-k_x)\ \le\ \frac{|E^+|}2+2(d-1)\sum_{x\in X}k_x .
\]
Each term $k_x(d-k_x)$ depends on the bits of $x$ and of its $d$ neighbors, at most $b_0$ bits, so its integral against $\nu$ is an expectation under a probability distribution, and the pointwise inequality $k_x(d-k_x)\le(d-1)k_x$ may be integrated.
Every edge enters exactly one vertex and is uncut with probability at most $\epsilon$, so
\[
   \int\cost_{G_0}(h\mathcal P_0)\,d\mu_0(h)\le\frac{|E^+|}2+2(d-1)\,\epsilon\,|F|=\bigl(\tfrac12+\epsilon\bigr)|E^+| .
\]

\emph{Conclusion.}
If for infinitely many $L$ there were formulations on $mL$ vertices with at most $(mL)^{a+1}$ inequalities certifying factor $\alpha$ on the relabelings of $G_0^{(L)}$, Theorem~\ref{thm:transfer} would give $(\frac23-\eta)|E^+|\le\OPT(G_0)\le\alpha(\frac12+\epsilon)|E^+|$, contradicting the choice of $\eta$ and $\epsilon$.
Hence there is $L_0$ such that for $L\ge L_0$ every such formulation has more than $(mL)^{a+1}$ inequalities.
The instances $\sigma G_0^{(L)}$ have positive degree $2(d-1)=\Delta_0$.

Finally let $N\ge N_0:=\max\{mL_0,\,2^{a+1}m\}$ be arbitrary, let $L=\lfloor N/m\rfloor\ge L_0$ and $N'=mL$, so that $N'\le N<2N'$ and $N'\ge N/2\ge2^a$.
A formulation on $N$ vertices yields a formulation on $N'$ vertices with the same polyhedron: extend a clustering of $[N']$ by singletons, and an instance on $[N']$ by vertices all of whose pairs are negative; this changes neither the cost nor the optimum, nor the maximum positive degree.
If the former certifies factor $\alpha$ on the instances of maximum positive degree at most $\Delta_0$ with at most $N^a$ inequalities, the latter does so on the relabelings of $G_0^{(L)}$ with at most $N^a<(2N')^a\le N'^{\,a+1}$ inequalities; this contradicts the previous paragraph.
\end{proof}

\subsection{The slack matrix and the plan of the proof}\label{sec:lp-slack}

We now turn to the proof of Theorem~\ref{thm:transfer}.
Fix $a,d$, the instance $G_0$ on $[m]$, the partition $\mathcal P_0$ and the signed measure $\mu_0$, locally positive of order $k$; the value of $k$ will be fixed in Section~\ref{sec:lp-block}, and we assume $k\ge2$.
All averages and norms of functions on the groups $\Sym_m$ and $\Sym_N$ are with respect to the uniform probability measure: $\E f$ is the average of $f$ and $\|f\|_q=(\E|f|^q)^{1/q}$.

\paragraph{Preparing the measure.}
Let $V_k$ be the linear span of the indicators of the local events of order $k$ in $\Sym_m$.
Let $\varrho_0=m!\,\mu_0$ be the density of $\mu_0$ with respect to the uniform probability measure, let $\varrho_1$ be its orthogonal projection onto $V_k$, and for a number $0<\gamma<1$ let $\mu$ be the signed measure with density $(1-\gamma)\varrho_1+\gamma$.
For every $f\in V_k$,
\begin{equation}\label{eq:mu-Vk}
   \int f\,d\mu=(1-\gamma)\int f\,d\mu_0+\gamma\,\E f .
\end{equation}
In particular $\mu$ has total mass $1$, and $\mu(E)\ge\gamma\Pr[E]>0$ for every nonempty local event $E$ of order $k$.
The function $h\mapsto\cost_{G_0}(h\mathcal P_0)$ belongs to $V_2\subseteq V_k$: two vertices $u,v$ lie in the same cluster of $h\mathcal P_0$ if and only if $h(x)=u$ and $h(x')=v$ for two points $x,x'$ in the same part of $\mathcal P_0$.
So~\eqref{eq:mu-Vk} applies to it, and it suffices to prove~\eqref{eq:transfer} with $\mu$ in place of $\mu_0$ and then let $\gamma\to0$.

For a function $f$ on $\Sym_m$ let
\[
   (\mathsf Kf)(g):=\sum_{h\in\Sym_m}\mu(h)\,f(gh)
\]
be its right convolution with $\mu$.

\begin{lemma}[The operator $\mathsf K$]\label{lem:operator}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\mathsf K$ maps constants to themselves and preserves averages: $\E[\mathsf Kf]=\E f$.
\item $\|\mathsf Kf\|_2\le(1-\gamma)\|f\|_2$ for every $f$ with $\E f=0$.
\item There is $q\in(2,3)$ such that $\|\mathsf Kf\|_q\le\|f\|_q$ for every real function $f$ on $\Sym_m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) holds because $\mu$ has total mass $1$ and the uniform measure is invariant under right translations.

(b) Let $\mathsf K'$ be the convolution with the measure of density $\varrho_1$, so that $\mathsf K=(1-\gamma)\mathsf K'+\gamma\,\E$.
It suffices to show that $\|\mathsf K'f\|_2\le\|f\|_2$ for all $f$.
We have $(\mathsf K'f)(g)=\E_{h}[\varrho_1(g^{-1}h)f(h)]$.
The space $V_k$ is invariant under left and right translations, since these map local events to local events.
Hence the function $h\mapsto\varrho_1(g^{-1}h)$ lies in $V_k$ and is the projection of $h\mapsto\varrho_0(g^{-1}h)$; it follows that $\mathsf K'f=0$ for $f$ orthogonal to $V_k$, and that $\mathsf K'f$ is the convolution of $f$ with $\mu_0$ for $f\in V_k$.
It remains to bound the convolution with $\mu_0$ on $V_k$.
Let $\Xi$ be the set of the sequences of $k'=\min\{k,m\}$ distinct points of $[m]$.
For $\mathbf x,\mathbf y\in\Xi$ let $e_{\mathbf x,\mathbf y}$ be the indicator of the event $h(\mathbf x)=\mathbf y$; these functions span $V_k$, and right translation by $h$, which maps a function $f$ to $g\mapsto f(gh)$, maps $e_{\mathbf x,\mathbf y}$ to $e_{h(\mathbf x),\mathbf y}$.
Thus $V_k$ is the image, under a linear map $\Theta$ that commutes with the right action of $\Sym_m$, of a direct sum of copies of the permutation representation $\R^\Xi$, one for each $\mathbf y$; and $\Theta^*(\Theta\Theta^*)^{-1/2}$ embeds $V_k$ isometrically into this direct sum, again commuting with the action.
On $\R^\Xi$ the signed measure $\mu_0$ acts by the matrix with entries $\mu_0(\{h:h(\mathbf x)=\mathbf x'\})$, which are nonnegative because $\mu_0$ is locally positive of order $k$, and whose rows and columns sum to $1$.
A doubly stochastic matrix is a contraction in the Euclidean norm, which proves the claim.

(c) By homogeneity we may restrict attention to functions with $\|f\|_2=1$.
By (a) and (b), $\|\mathsf Kf\|_2^2=(\E f)^2+\|\mathsf K(f-\E f)\|_2^2\le(\E f)^2+(1-\gamma)^2\|f-\E f\|_2^2$, which is smaller than $1$ unless $f$ is one of the constants $\pm1$.
Fix a small neighborhood $\mathcal N$ of these two constants, to be chosen.
On the compact set of unit vectors outside $\mathcal N$ the ratio $\|\mathsf Kf\|_2/\|f\|_2$ is bounded away from $1$, and since the space is finite-dimensional, $\|\mathsf Kf\|_q/\|f\|_q$ converges uniformly to it as $q\to2$; so there is $q_0>2$ with $\|\mathsf Kf\|_q\le\|f\|_q$ for all such $f$ and all $q\in[2,q_0]$.
For $f\in\mathcal N$ write $f=\bar f+g$ with $\bar f=\E f$ and $\E g=0$, so that $\mathsf Kf=\bar f+\mathsf Kg$.
Expanding $|x|^q$ to second order around $\bar f$, the linear terms have zero average, and
\[
   \E|f|^q\ge|\bar f|^q+\tfrac12\,c_-\,\E[g^2],\qquad\E|\mathsf Kf|^q\le|\bar f|^q+\tfrac12\,c_+\,\E[(\mathsf Kg)^2]\le|\bar f|^q+\tfrac12\,c_+(1-\gamma)^2\,\E[g^2],
\]
where $c_-$ and $c_+$ are the minimum and the maximum of the second derivative $q(q-1)|x|^{q-2}$ over the values taken by the functions involved.
If $\mathcal N$ is small enough, all these values are close to $\pm1$, because the group is finite, and $c_+/c_-<(1-\gamma)^{-2}$ for all $q\in[2,3]$.
Then $\E|\mathsf Kf|^q\le\E|f|^q$ on $\mathcal N$ as well, and any $q$ with $2<q\le q_0$ and $q<3$ will do.
\end{proof}

\paragraph{The slack matrix.}
Let $N=mL$ and let $I:=G_0^{(L)}$.
Let $\mathcal P_*$ be the partition of $[N]=[m]\times[L]$ that consists of a copy of $\mathcal P_0$ in every block; its parts have size $d$.

\begin{lemma}[Factorization]\label{lem:factorization}
Suppose that a linear programming formulation on $N$ vertices with at most $S$ inequalities certifies factor $\alpha$ on the instances $\sigma I$, $\sigma\in\Sym_N$.
Then there are functions $\mathsf A_0,\dots,\mathsf A_S:\Sym_N\to[0,N^2]$ and $\mathsf B_0,\dots,\mathsf B_S:\Sym_N\to[0,1]$ such that for all $\sigma,\pi\in\Sym_N$
\begin{equation}\label{eq:slack}
   \cost_{\sigma I}(\pi\mathcal P_*)-\frac{L\cdot\OPT(G_0)}\alpha=\sum_{i=0}^S\mathsf A_i(\sigma)\,\mathsf B_i(\pi),
\end{equation}
and such that $\mathsf B_i(\pi\tau)=\mathsf B_i(\pi)$ whenever $\tau\in\Sym_N$ satisfies $\tau\mathcal P_*=\mathcal P_*$.
\end{lemma}
\begin{proof}
Let $s_1,\dots,s_S$ be the affine functions such that $K$ is the set of the points of an affine subspace that satisfy $s_i\ge0$ for all $i$.
For every $\sigma$, the affine function $f_{\sigma I}-\OPT(\sigma I)/\alpha$ is nonnegative on the nonempty polyhedron $K$, so by the affine form of Farkas' lemma~\cite{Schrijver86} it coincides on that subspace with $\lambda_0(\sigma)+\sum_{i\ge1}\lambda_i(\sigma)\,s_i$ for some numbers $\lambda_i(\sigma)\ge0$.
Evaluate this identity at the point $\phi(\pi\mathcal P_*)$, and recall that $\OPT(\sigma I)=L\cdot\OPT(G_0)$.
We obtain~\eqref{eq:slack} with $\mathsf A_i=\lambda_i$, $\mathsf B_0=1$ and $\mathsf B_i(\pi)=s_i(\phi(\pi\mathcal P_*))\ge0$.
If some $\mathsf B_i$ vanishes identically, we replace $\mathsf A_i$ by $0$.
Dividing each of the other $\mathsf B_i$ by its maximum and multiplying $\mathsf A_i$ by the same number, we may assume $\max\mathsf B_i=1$; evaluating~\eqref{eq:slack} at a point $\pi$ where $\mathsf B_i(\pi)=1$ then gives $\mathsf A_i(\sigma)\le\binom N2$, since all the terms are nonnegative and $\alpha>0$.
Finally $\mathsf B_i(\pi)$ depends on $\pi$ only through the clustering $\pi\mathcal P_*$, and $\pi\tau\mathcal P_*=\pi\mathcal P_*$ when $\tau$ preserves $\mathcal P_*$.
\end{proof}

\paragraph{Operators on $\Sym_N$.}
For $h\in\Sym_m$ and $j\in[L]$ let $h^{(j)}\in\Sym_N$ act as $h$ on the block $j$ and as the identity elsewhere.
For a function $\mathsf F$ on $\Sym_N$ define
\[
   (\mathsf K_j\mathsf F)(\pi):=\sum_{h\in\Sym_m}\mu(h)\,\mathsf F(\pi h^{(j)}),
\]
the convolution with $\mu$ in the block $j$; on each coset of the subgroup $\Sym_m^{(j)}:=\{h^{(j)}:h\in\Sym_m\}$ it acts as the operator $\mathsf K$.
For $0<\kappa<1$, a \emph{shuffle} is the random permutation of $[N]$ obtained by marking each point independently with probability $\kappa$ and then applying a uniformly random permutation of the set of marked points; let
\[
  (\mathsf T_\kappa\mathsf F)(\pi):=\E_\rho\bigl[\mathsf F(\pi\rho)\bigr],\qquad\rho\text{ a shuffle}.
\]
The operators $\mathsf K_j$ for different blocks commute, and $\mathsf T_\kappa$ commutes with every $\mathsf K_j$, because the distribution of a shuffle is invariant under conjugation.
All these operators map constants to themselves and preserve averages.

\begin{proposition}[The negative part]\label{prop:main}
For all integers $a,d\ge1$ there is an integer $k\ge2$ such that the following holds for every multiple $m$ of $d$, every partition $\mathcal P_0$ of $[m]$ into parts of size $d$, every signed measure $\mu_0$ on $\Sym_m$ that is locally positive of order $k$, and all $\gamma,\delta\in(0,1)$, with $\mu$ defined as above.
There is an integer $t_0\ge1$ such that for every $\kappa\in(0,1)$ there is a constant $C$ with the following property.
Let $L\ge1$, $N=mL$ and $J=\lfloor(1-\delta)L\rfloor$, and let $\mathsf B:\Sym_N\to[0,1]$ satisfy $\mathsf B(\pi\tau)=\mathsf B(\pi)$ whenever $\tau\mathcal P_*=\mathcal P_*$. Then the function
\[
   \mathsf F:=\mathsf K_1\mathsf K_2\cdots\mathsf K_J\,\mathsf T_\kappa^{\,t_0}\,\mathsf B
   \qquad\text{satisfies}\qquad\E[\mathsf F_-]\le C\,N^{-a-6},
\]
where $x_-=\max\{-x,0\}$ denotes the negative part.
\end{proposition}

Thus, although integrating a nonnegative function against the signed measure $\mu$ in many blocks may produce negative values, their average is negligible once the function has been smoothed by a bounded number of shuffles, and the number $t_0$ of shuffles does not depend on their intensity $\kappa$.

\begin{proof}[Proof of Theorem~\ref{thm:transfer} from Proposition~\ref{prop:main}]
Let $k$ be given by Proposition~\ref{prop:main} for $a$ and $d$, fix $\gamma,\delta,\kappa\in(0,1)$, and let $L$ be one of the infinitely many integers of the hypothesis.
Apply Lemma~\ref{lem:factorization} with $S=N^a$, and apply the operator $\mathsf O:=\mathsf K_1\cdots\mathsf K_J\mathsf T_\kappa^{t_0}$ to both sides of~\eqref{eq:slack} as functions of $\pi$.
Writing $c_\sigma(\pi):=\cost_{\sigma I}(\pi\mathcal P_*)$, we get, for all $\sigma$ and $\pi$,
\[
   (\mathsf Oc_\sigma)(\pi)-\frac{L\cdot\OPT(G_0)}\alpha=\sum_{i=0}^{S}\mathsf A_i(\sigma)\,(\mathsf O\mathsf B_i)(\pi).
\]
Put $\pi=\sigma$ and average over a uniformly random $\sigma$.
By Proposition~\ref{prop:main} and $0\le\mathsf A_i\le N^2$, the right side is at least $-(N^a+1)\,N^2\cdot CN^{-a-6}\ge-2C\,N^{-4}$.

We compute the left side.
Since the shuffles commute with the operators $\mathsf K_j$,
\[
   (\mathsf Oc_\sigma)(\sigma)=\E_\rho\int c_\sigma(\sigma\rho\,\mathbf h)\,d\mu^{\otimes J}(\mathbf h),\qquad\text{where }\mathbf h:=h_1^{(1)}h_2^{(2)}\cdots h_J^{(J)}\text{ for }(h_1,\dots,h_J)\in\Sym_m^J
\]
and $\rho$ is the product of $t_0$ independent shuffles; moreover $c_\sigma(\sigma\rho\,\mathbf h)=\cost_I(\rho\,\mathbf h\mathcal P_*)$.
The clustering $\mathbf h\mathcal P_*$ consists of the clusterings $h_j\mathcal P_0$ in the blocks $j\le J$ and of $\mathcal P_0$ in the other blocks.
For a clustering $\mathcal P$ of $[N]$ and a pair $uv$ let $\mathsf e_{uv}(\mathcal P)$ be $1$ if $u,v$ lie in the same cluster and $0$ otherwise, and let $\bar{\mathsf e}_{uv}:=\int\mathsf e_{uv}(\mathbf h\mathcal P_*)\,d\mu^{\otimes J}(\mathbf h)$.
Then $\bar{\mathsf e}_{uv}=0$ for pairs in different blocks, $\bar{\mathsf e}_{uv}\in\{0,1\}$ in the blocks $j>J$, and $\bar{\mathsf e}_{uv}\in[0,1]$ in the blocks $j\le J$, where it is the $\mu$-measure of a union of disjoint local events of order $2$.
The cost of a clustering is an affine function of the numbers $\mathsf e_{uv}$ with coefficients $\pm1$, and $\mathsf e_{uv}(\rho\mathcal P)=\mathsf e_{\rho^{-1}(u)\rho^{-1}(v)}(\mathcal P)$.
For $\rho$ equal to the identity we therefore obtain
\[
  \int\cost_I(\mathbf h\mathcal P_*)\,d\mu^{\otimes J}(\mathbf h)=J\int\cost_{G_0}(h\mathcal P_0)\,d\mu(h)+(L-J)\cost_{G_0}(\mathcal P_0),
\]
and for general $\rho$ the integral differs from this by at most $\sum_{uv}|\bar{\mathsf e}_{\rho^{-1}(u)\rho^{-1}(v)}-\bar{\mathsf e}_{uv}|$.
A term of this sum vanishes unless $\rho$ moves $u$ or $v$, and it is at most $\bar{\mathsf e}_{uv}+\bar{\mathsf e}_{\rho^{-1}(u)\rho^{-1}(v)}$.
A given point is moved by $\rho$ with probability at most $t_0\kappa$, so the terms $\bar{\mathsf e}_{uv}$ of the pairs with a moved point have expected sum at most $2t_0\kappa\sum_{uv}\bar{\mathsf e}_{uv}$.
The same bound holds for the terms $\bar{\mathsf e}_{\rho^{-1}(u)\rho^{-1}(v)}$: re-index the pairs by $u'=\rho^{-1}(u)$ and $v'=\rho^{-1}(v)$, and note that $\rho$ moves $u$ if and only if it moves $u'$.
As $\sum_{uv}\bar{\mathsf e}_{uv}\le L\binom m2$, the expectation of the sum over $\rho$ is at most $4t_0\kappa L\binom m2\le2t_0\kappa Lm^2$.

Combining the two sides, dividing by $L$ and letting $L$ tend to infinity along the given sequence, we obtain, since $J/L\to1-\delta$,
\[
   (1-\delta)\int\cost_{G_0}(h\mathcal P_0)\,d\mu(h)+\delta\cost_{G_0}(\mathcal P_0)+2t_0\kappa\,m^2\ \ge\ \frac{\OPT(G_0)}\alpha .
\]
The number $t_0$ does not depend on $\kappa$, so we may let $\kappa\to0$, then $\delta\to0$, and finally $\gamma\to0$ using~\eqref{eq:mu-Vk}. This gives~\eqref{eq:transfer}.
\end{proof}

\paragraph{Proof strategy for Proposition~\ref{prop:main}.}
Consider the passage from $\mathsf K_1\cdots\mathsf K_j\mathsf T_\kappa^l\mathsf B$ to $\mathsf K_1\cdots\mathsf K_{j+1}\mathsf T_\kappa^l\mathsf B$, which applies $\mathsf K$ in one block to the restrictions of the function to the cosets of $\Sym_m$.
On a function of $h\in\Sym_m$ that depends on few values of $h$, the operator $\mathsf K$ acts like the integration against a probability measure, and convex functionals such as the negative part can only decrease (Section~\ref{sec:lp-block}).
A function for which this fails must change under many disjoint modifications of $h$.
After a shuffle, the size of such changes can be estimated through a Fourier expansion with respect to the independent random choices of which points are marked, and it is small because the block is one of many equivalent ones (Section~\ref{sec:lp-shuffle}).
Two estimates of this kind, an absolute one that controls large values and a relative one that controls small negative values, are combined in Section~\ref{sec:lp-finish}.

\subsection{A single block}\label{sec:lp-block}

Throughout Sections~\ref{sec:lp-block}--\ref{sec:lp-finish}, the letter $C$ denotes a positive constant that may change from one occurrence to the next.
It may depend on $a,d,m,\mathcal P_0,\mu,\gamma,\delta,\kappa$ and on the exponent $q$ of Lemma~\ref{lem:operator}, but not on $L$ or $N$, on the functions considered, or on the scales $\Lambda$ of the potentials introduced below. We assume $N\ge3$, so that $\log N\ge1$.

\paragraph{Parameters.}
Let
\begin{equation}\label{eq:lp-parameters}
   a':=8(a+6),\qquad p:=8a',\qquad s:=p,\qquad r:=s\,2^s,\qquad b:=d\,r^2(d+1)^2,\qquad k:=4b^2 .
\end{equation}
This is the value of $k$ in Theorem~\ref{thm:transfer} and Proposition~\ref{prop:main}.

\paragraph{Sensitivity.}
Permutations $\tau_1,\dots,\tau_r\in\Sym_m$ are \emph{disjoint} if there are pairwise disjoint sets $\mathcal C_1,\dots,\mathcal C_r$ of parts of $\mathcal P_0$ such that $\tau_i$ fixes every point outside the parts of $\mathcal C_i$; inside these parts $\tau_i$ is arbitrary, and it may be the identity.
The \emph{sensitivity} of a function $f:\Sym_m\to\R$ is
\[
   \sens(f):=\max_{h,\ \tau_1,\dots,\tau_r}\ \min_{1\le i\le r}\bigl|f(h\tau_i)-f(h)\bigr| ,
\]
the maximum being over $h\in\Sym_m$ and disjoint $\tau_1,\dots,\tau_r$.
Thus $\sens(f)=0$ means that among any $r$ disjoint modifications of a permutation at least one does not change the value of $f$.

\begin{lemma}[Decision trees]\label{lem:tree}
If $\sens(f)=0$, then $f$ is computed by a decision tree of depth at most $k$ whose queries are of the form ``what is $h(x)$?'' or ``what is $h^{-1}(y)$?''.
\end{lemma}
\begin{proof}
\emph{Small sensitive sets.}
Fix $h$. Call a set $\mathcal C$ of parts \emph{sensitive} at $h$ if $f(h\tau)\ne f(h)$ for some $\tau$ that fixes every point outside the parts of $\mathcal C$.
Let $\mathcal C$ be an inclusion-minimal sensitive set, with a corresponding $\tau$, and let $h'=h\tau$.
For a part $A\in\mathcal C$, let $\rho_A$ be a permutation that agrees with $\tau^{-1}$ on $A$ and fixes every point outside $A\cup\tau^{-1}(A)$.
Then $\tau\rho_A$ fixes the points of $A$ and the points outside the parts of $\mathcal C$, so by the minimality of $\mathcal C$ we have $f(h'\rho_A)=f(h\tau\rho_A)=f(h)\ne f(h')$.
The permutation $\rho_A$ moves points of at most $d+1$ parts, namely $A$ and the parts that meet $\tau^{-1}(A)$, and every part is among these for at most $d+1$ choices of $A$.
Hence one can choose at least $|\mathcal C|/(d+1)^2$ parts $A$ for which the permutations $\rho_A$ are disjoint.
Each of them changes the value of $f$ at $h'$, and $\sens(f)=0$, so $|\mathcal C|<r(d+1)^2$.

\emph{Certificates.}
Let $\mathcal C_1,\dots,\mathcal C_j$ be a maximal family of pairwise disjoint inclusion-minimal sensitive sets at $h$.
Then $j<r$, again because $\sens(f)=0$.
Let $Y_h$ be the set of the points of the parts of $\mathcal C_1\cup\dots\cup\mathcal C_j$; it has fewer than $b$ points.
If $g\in\Sym_m$ agrees with $h$ on $Y_h$, then $g=h\tau$ for some $\tau$ fixing $Y_h$ pointwise, and $f(g)=f(h)$, for otherwise the set of the parts disjoint from $Y_h$ would be sensitive and would contain a minimal sensitive set disjoint from the family.
Thus the restriction of $h$ to $Y_h$, which we call the \emph{certificate} of $h$, determines $f(h)$.

\emph{The tree.}
The tree proceeds in rounds.
If all permutations consistent with the answers received so far have the same value of $f$, it stops.
Otherwise it picks two consistent permutations $g_1,g_2$ with $f(g_1)\ne f(g_2)$ and, for every pair $(x,y)$ with $g_i(x)=y$ in the certificate of $g_1$ or of $g_2$, queries $h(x)$ and $h^{-1}(y)$; this takes fewer than $4b$ queries.
Let $h$ be the unknown permutation.
Its certificate cannot be compatible with the certificates of both $g_1$ and $g_2$: two compatible partial injections have a common extension to a permutation, which would have both the value $f(h)$ and the value $f(g_i)$.
So some pair $(x,y)$ of the certificate of $h$ conflicts with a pair $(x',y')$ of the certificate of some $g_i$: either $x=x'$ and $y\ne y'$, or $x\ne x'$ and $y=y'$.
In the first case the query of $h(x')$ reveals the pair $(x,y)$, and in the second case the query of $h^{-1}(y')$ does.
The pair was not known before the round, because $g_i$ is consistent with the earlier answers.
Hence every round reveals a new pair of the certificate of $h$, and after fewer than $b$ rounds the whole certificate is known and the tree stops.
Its depth is less than $4b^2=k$.
\end{proof}

\paragraph{Potentials.}
Let $q\in(2,3)$ be the exponent of Lemma~\ref{lem:operator}.
For an exponent $w\in\{8,p\}$ and a \emph{scale} $\Lambda>0$ define, for real $x$,
\begin{equation}\label{eq:potentials}
   \Phi_{w,\Lambda}(x):=|x|^w\Bigl(1+\frac{|x|}\Lambda\Bigr)^{q-w},\qquad\qquad\Psi_{w,\Lambda}(x):=\Phi_{w,\Lambda}(x_-).
\end{equation}
We call $\Phi_{w,\Lambda}$ a potential \emph{of the first kind} and $\Psi_{w,\Lambda}$ a potential \emph{of the second kind}. The function $\Phi_{w,\Lambda}$ behaves like $|x|^w$ for $|x|\ll\Lambda$ and like $\Lambda^{w-q}|x|^q$ for $|x|\gg\Lambda$, and $\Psi_{w,\Lambda}$ measures the negative part in the same way.

\begin{lemma}[Properties of the potentials]\label{lem:potentials}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item\label{it:pot-convex} The function $u\mapsto\Phi_{w,\Lambda}(\sqrt u)$ is convex and increasing on $[0,\infty)$. Consequently $\Phi_{w,\Lambda}$ and $\Psi_{w,\Lambda}$ are convex.
\item\label{it:pot-scale} For $x\ne0$ and $0\le\zeta\le1$ we have $\zeta^w\Phi_{w,\Lambda}(x)\le\Phi_{w,\Lambda}(\zeta x)\le\zeta^q\Phi_{w,\Lambda}(x)$; for $\zeta\ge1$ the two inequalities are reversed.
\item\label{it:pot-mono} $\Phi_{w,\Lambda}(x)$ is nondecreasing in $\Lambda$, and $\Phi_{w,\Lambda}(x)\le\min\{|x|^w,\ \Lambda^{w-q}|x|^q\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{it:pot-scale} and~\ref{it:pot-mono} follow from the fact that $(1+|x|/\Lambda)^{q-w}$ is a decreasing function of $|x|/\Lambda$ that is at most $\min\{1,(|x|/\Lambda)^{q-w}\}$, together with $\zeta\le(1+\zeta|x|/\Lambda)/(1+|x|/\Lambda)\le1$ for $\zeta\le1$.
For~\ref{it:pot-convex}, let $x=\sqrt u>0$ and $\theta=\Lambda/(\Lambda+x)\in(0,1)$.
The logarithmic derivative of $\Phi_{w,\Lambda}(x)$ with respect to $\log x$ is $\lambda:=q+(w-q)\theta>2$, so the function is increasing, and a direct computation shows that its second derivative with respect to $u$ has the sign of $\lambda(\lambda-2)-(w-q)\theta(1-\theta)$.
This is positive, because $\lambda-2\ge(w-q)\theta$ and $\lambda>1$.
The convexity of $\Phi_{w,\Lambda}$ and of $\Psi_{w,\Lambda}$ follows by composition with the convex functions $x\mapsto x^2$ and $x\mapsto x_-$.
\end{proof}

\begin{lemma}[One block]\label{lem:local}
Let $\mathsf W$ be one of the functions $\Phi_{w,\Lambda}$, $\Psi_{w,\Lambda}$, with $w\in\{8,p\}$ and $\Lambda>0$, and let $f:\Sym_m\to\R$.
If $\E[\mathsf W(\mathsf Kf)]>\E[\mathsf W(f)]$, then $\|f\|_\infty\le C\sens(f)$.
Consequently, for every $f$,
\begin{equation}\label{eq:local}
   \E\bigl[\mathsf W(\mathsf Kf)\bigr]\le\E\bigl[\mathsf W(f)\bigr]+C\,\Phi_{w,\Lambda}\bigl(\sens(f)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Suppose that the first assertion fails for every constant.
Then, for one of the two kinds and one exponent $w\in\{8,p\}$, there are functions $f_n$ and scales $\Lambda_n$ with $\E[\mathsf W_n(\mathsf Kf_n)]>\E[\mathsf W_n(f_n)]$ and $\|f_n\|_\infty>n\sens(f_n)$, where $\mathsf W_n$ is the potential of that kind with exponent $w$ and scale $\Lambda_n$.
Replacing $f_n$ and $\Lambda_n$ by their multiples by $1/\|f_n\|_\infty$, which multiplies both sides of the first inequality by the same number, we may assume $\|f_n\|_\infty=1$, and then $\sens(f_n)\to0$.
Dividing the potential by $\Phi_{w,\Lambda_n}(1)$ does not affect the inequality either; on nonnegative arguments the normalized potential is
\[
    x\mapsto x^w\bigl(\theta_n+(1-\theta_n)x\bigr)^{q-w},\qquad\theta_n:=\frac{\Lambda_n}{\Lambda_n+1}\in(0,1).
\]
These functions depend continuously on $\theta\in[0,1]$, the extreme cases being $x^q$ and $x^w$; all of them are strictly convex on $(0,\infty)$, with second derivative bounded and bounded away from zero near $x=1$, uniformly in $\theta$.
Passing to a subsequence, $f_n\to f_*$ and $\theta_n\to\theta_*$.
The limit satisfies $\|f_*\|_\infty=1$, $\sens(f_*)=0$ and $\E[\mathsf W_*(\mathsf Kf_*)]\ge\E[\mathsf W_*(f_*)]$ for the limiting normalized potential $\mathsf W_*$.

By Lemma~\ref{lem:tree}, $f_*$ is computed by a decision tree of depth at most $k$.
For every fixed $g$, the same is true of the function $h\mapsto f_*(gh)$, since a query about $gh$ is a query about $h$.
The set of the permutations $h$ that reach a given leaf of the tree is a local event of order $k$, and $\mu$ gives positive measure to every nonempty such event.
Hence the numbers $\mu(\{h:f_*(gh)=x\})$, for the values $x$ of $f_*$, are positive and add up to $1$: the value $(\mathsf Kf_*)(g)$ is the mean of a probability distribution on the set of values of $f_*$ that charges every value.

Suppose first that $f_*$ is not constant.
If $\mathsf W_*$ is of the first kind, or of the second kind and $f_*$ has a negative value, then $\mathsf W_*$ is not affine on the interval spanned by the values of $f_*$, and Jensen's inequality gives $\mathsf W_*((\mathsf Kf_*)(g))<(\mathsf K[\mathsf W_*\circ f_*])(g)$ for every $g$.
Averaging over $g$ gives $\E[\mathsf W_*(\mathsf Kf_*)]<\E[\mathsf W_*(f_*)]$, a contradiction.
If $\mathsf W_*$ is of the second kind and $f_*\ge0$, then $\mathsf Kf_*>0$ everywhere, hence $\mathsf Kf_n>0$ and $\mathsf W_n(\mathsf Kf_n)=0$ for large $n$, contradicting the strict inequality assumed for $f_n$.
The same argument applies if $f_*$ is the constant $1$ and $\mathsf W_*$ is of the second kind.
In the remaining cases $f_*$ is a constant $\pm1$ at which $\mathsf W_*$ is strictly convex.
Writing $f_n=\bar f_n+g_n$ with $\bar f_n=\E f_n$ and expanding to second order as in the proof of Lemma~\ref{lem:operator}(c), using $\|\mathsf Kg_n\|_2\le(1-\gamma)\|g_n\|_2$ and the uniform control of the second derivatives near $\pm1$, we get $\E[\mathsf W_n(\mathsf Kf_n)]\le\E[\mathsf W_n(f_n)]$ for large $n$, again a contradiction.

For~\eqref{eq:local}, there is nothing to prove unless $\E[\mathsf W(\mathsf Kf)]>\E[\mathsf W(f)]$.
In that case $\|\mathsf Kf\|_\infty\le C\|f\|_\infty\le C\sens(f)$, because $\mathsf K$ is a fixed linear operator on a finite-dimensional space, and $\E[\mathsf W(\mathsf Kf)]\le\Phi_{w,\Lambda}(C\sens(f))\le C\,\Phi_{w,\Lambda}(\sens(f))$ by Lemma~\ref{lem:potentials}\ref{it:pot-scale}.
\end{proof}

\subsection{The effect of a shuffle on the sensitivity}\label{sec:lp-shuffle}

We now work in $\Sym_N$.
Let $\mathcal C$ be a set of parts of $\mathcal P_*$.
A \emph{part permutation} of $\mathcal C$ is a permutation of $[N]$ that maps every part of $\mathcal C$ onto a part of $\mathcal C$ by the order-preserving bijection and fixes all the other points; it preserves $\mathcal P_*$.
In this subsection $\mathsf U$ is a real function on $\Sym_N$ and $\mathcal C$ is a set of parts such that
\begin{equation}\label{eq:invariance}
\begin{gathered}
   \mathsf U(\pi\tau)=\mathsf U(\pi)\quad\text{for every $\pi\in\Sym_N$ and every part permutation $\tau$ of $\mathcal C$, and}\\
   \mathcal C\text{ contains all the parts of at least $\delta L$ blocks.}
\end{gathered}
\end{equation}
We fix a block $j_0$ all of whose parts belong to $\mathcal C$, and we let
\[
   \mathsf F:=\mathsf T_\kappa\mathsf U,\qquad\mathsf U^{(1)}:=\mathsf T_\kappa|\mathsf U|,\qquad\mathsf U^{(2)}:=\bigl(\mathsf T_\kappa\mathsf U^2\bigr)^{1/2},\qquad f_\sigma(h):=\mathsf F\bigl(\sigma h^{(j_0)}\bigr)\quad(\sigma\in\Sym_N,\ h\in\Sym_m).
\]
Thus $f_\sigma$ is the restriction of $\mathsf F$ to a coset of the copy of $\Sym_m$ that acts on the block $j_0$.
We write $\sigma h$ for $\sigma h^{(j_0)}$, and $\E_\sigma$ for the average over a uniformly random $\sigma\in\Sym_N$.

\begin{lemma}[Shuffles]\label{lem:shuffle}
In this situation, for every scale $\Lambda>0$,
\begin{equation}\label{eq:absolute}
   \E_\sigma\Bigl[\Phi_{p,\Lambda}\bigl(\sens(f_\sigma)\bigr)\Bigr]\ \le\ C\,\E_\sigma\Bigl[\Phi_{p,\Lambda}\bigl(\mathsf U(\sigma)/\sqrt N\bigr)\Bigr],
\end{equation}
and, for all $\sigma$ outside a set of probability at most $C\,N^{-s/2}(\log N)^C$,
\begin{equation}\label{eq:relative}
   \sens(f_\sigma)\ \le\ C\,N^{-1/4}\max_{h\in\Sym_m}\bigl(\mathsf U^{(1)}+N^{-a'}\,\mathsf U^{(2)}\bigr)(\sigma h).
\end{equation}
\end{lemma}

The first bound says that the sensitivity is smaller than the typical size of $\mathsf U$ by a factor $\sqrt N$; the second compares it with the local average of $|\mathsf U|$, which may be much smaller than its global size.

\paragraph{The marking bits.}
For $\sigma\in\Sym_N$ and a set $S\subseteq[N]$ of marked points, let $\mathsf b_\sigma(S)$ be the average of $\mathsf U(\sigma\rho)$ over the permutations $\rho$ of $[N]$ that fix every point outside $S$.
Let $S$ be random, containing each point independently with probability $\kappa$; all expectations $\E_S$ and norms of functions of $S$ refer to this distribution.
Then
\begin{equation}\label{eq:b-moments}
   \E_S\,\mathsf b_\sigma=\mathsf F(\sigma),\qquad\E_S|\mathsf b_\sigma|\le\mathsf U^{(1)}(\sigma),\qquad\bigl(\E_S\,\mathsf b_\sigma^2\bigr)^{1/2}\le\mathsf U^{(2)}(\sigma).
\end{equation}
For pairwise disjoint nonempty sets $A_1,\dots,A_t\subseteq[N]$ define
\begin{equation}\label{eq:c-coeff}
   \mathsf c_{A_1,\dots,A_t}(\sigma):=\E_S\Bigl[\mathsf b_\sigma(S)\prod_{i=1}^t\Bigl(1-\frac{\mathbf 1[A_i\subseteq S]}{\kappa^{|A_i|}}\Bigr)\Bigr].
\end{equation}
For $t=1$ this is $\mathsf F(\sigma)$ minus the conditional expectation of $\mathsf b_\sigma(S)$ given that all points of $A_1$ are marked.
This conditional expectation does not change when $\sigma$ is replaced by $\sigma\tau$ for a permutation $\tau$ that fixes every point outside $A_1$, because $\tau\rho$ is uniformly distributed when $\rho$ is.
Hence
\begin{equation}\label{eq:one-axis}
   \mathsf F(\sigma)-\mathsf F(\sigma\tau)=\mathsf c_{A}(\sigma)-\mathsf c_{A}(\sigma\tau)\qquad\text{if $\tau$ fixes every point outside $A$.}
\end{equation}
More generally, let $\tau_1,\dots,\tau_t$ fix every point outside $A_1,\dots,A_t$ respectively.
Expanding the product in~\eqref{eq:c-coeff}, every term other than $\mathsf F(\sigma)$ is a conditional expectation given that some of the sets $A_i$ are marked, and is unchanged when $\sigma$ is multiplied by the corresponding $\tau_i$.
Therefore the alternating sums of $\mathsf F$ and of $\mathsf c_{A_1,\dots,A_t}$ over the $2^t$ points $\sigma\prod_i\tau_i^{x_i}$, $x\in\{0,1\}^t$, coincide:
\begin{equation}\label{eq:cube-identity}
   \sum_{x\in\{0,1\}^t}(-1)^{|x|}\,\mathsf F\Bigl(\sigma\prod_i\tau_i^{x_i}\Bigr)=\sum_{x\in\{0,1\}^t}(-1)^{|x|}\,\mathsf c_{A_1,\dots,A_t}\Bigl(\sigma\prod_i\tau_i^{x_i}\Bigr).
\end{equation}

Expand $\mathsf b_\sigma$ in the orthonormal basis of the functions $\prod_{x\in W}(\mathbf 1[x\in S]-\kappa)/\sqrt{\kappa(1-\kappa)}$, $W\subseteq[N]$, with coefficients $\hat{\mathsf b}_\sigma(W)$, and let
\[
    \mathsf Y(\sigma):=\Bigl(\sum_{|W|\le m}\hat{\mathsf b}_\sigma(W)^2\Bigr)^{1/2}.
\]
\begin{lemma}\label{lem:lowdegree}
$\mathsf Y\le\mathsf U^{(2)}$, and $\mathsf Y\le C(\log N)^C\bigl(\mathsf U^{(1)}+N^{-a'}\mathsf U^{(2)}\bigr)$.
\end{lemma}
\begin{proof}
The first bound is Parseval's identity and~\eqref{eq:b-moments}.
The second is a low-degree estimate of the kind used in~\cite{clrs}.
Let $\xi$ be one of the basis functions of a single marking bit; it has mean zero, variance one and $|\xi|\le C$.
For real numbers $\beta_0,\beta$ and $u\ge2$ we have $\|\beta_0+\beta\xi\|_u^2\le\beta_0^2+C^2u^2\beta^2$: if $u\,C|\beta|\ge|\beta_0|/2$ this follows from the triangle inequality, and otherwise from Taylor's formula for $|1+x|^u$ on $|x|\le1/(2u)$, where the second derivative is at most $2u^2$, the linear term having mean zero.
Applying this to one bit at a time, with the triangle inequality in $L^{u/2}$ for the other bits, shows that every polynomial $\mathsf Q$ of degree at most $m$ in the marking bits satisfies $\|\mathsf Q\|_u\le(Cu)^m\|\mathsf Q\|_2$.
Now $\mathsf Y$ is the supremum of $\E_S[\mathsf b_\sigma\mathsf Q]$ over such polynomials with $\|\mathsf Q\|_2=1$.
By H\"older's inequality and interpolation between $L^1$ and $L^2$,
\[
   \mathsf Y\le(Cu)^m\,\|\mathsf b_\sigma\|_{u/(u-1)}\le(Cu)^m\,\|\mathsf b_\sigma\|_1^{1-2/u}\,\|\mathsf b_\sigma\|_2^{2/u}\le(Cu)^m\bigl(\mathsf U^{(1)}\bigr)^{1-2/u}\bigl(\mathsf U^{(2)}\bigr)^{2/u}.
\]
Take $u=\max\{2,\log N\}$, so that $N^{2a'/u}\le C$.
If $\mathsf U^{(1)}\ge N^{-a'}\mathsf U^{(2)}$, the right side is at most $C(\log N)^m\,\mathsf U^{(1)}$; otherwise it is at most $C(\log N)^m N^{-a'}\mathsf U^{(2)}$.
\end{proof}

\paragraph{Random placement of disjoint moves.}
Let $A_1,\dots,A_t$ be the sets of points of pairwise disjoint nonempty sets of parts of the block $j_0$, with $t\le s$, and keep $\sigma$ fixed.
Let $\tau$ be a uniformly random part permutation of $\mathcal C$, and let $\mathcal A_i:=\tau(A_i)$.
Thus the sets $\mathcal A_i$ are obtained by placing the parts of the $A_i$ uniformly at random among the parts of $\mathcal C$, which are at least $\delta Lm/d$ in number.
The product in~\eqref{eq:c-coeff}, for the sets $\mathcal A_i$, is a function of $S$ of squared norm at most $C$ whose expansion in the basis involves only sets $W\subseteq\bigcup_i\mathcal A_i$ that meet every $\mathcal A_i$; these have at most $m$ elements.
A fixed set $W$ with $|W|\le m$ meets all the sets $\mathcal A_1,\dots,\mathcal A_t$ with probability at most $C\,N^{-t}$, since $t$ specified parts must be placed on $t$ of the parts that meet $W$.
By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:mixed}
  \E_\tau\bigl[\mathsf c_{\mathcal A_1,\dots,\mathcal A_t}(\sigma)^2\bigr]\le C\,N^{-t}\,\mathsf Y(\sigma)^2,\qquad\bigl|\mathsf c_{\mathcal A_1,\dots,\mathcal A_t}(\sigma)\bigr|\le C\,\mathsf Y(\sigma).
\end{equation}
For a single set, the first bound holds, with $t=1$, also conditionally on the placement of boundedly many other parts. Applying it successively,
\begin{equation}\label{eq:product}
   \E_\tau\Bigl[\prod_{i=1}^t\mathsf c_{\mathcal A_i}(\sigma)^2\Bigr]\le C\,N^{-t}\,\mathsf Y(\sigma)^{2t}.
\end{equation}
Now let $t=s$, and let $\mathsf Z_0$ denote either $|\mathsf c_{\mathcal A_1,\dots,\mathcal A_s}(\sigma)|$ or $\min_{i\le s}|\mathsf c_{\mathcal A_i}(\sigma)|$.
For every $2\le u\le p$,
\begin{equation}\label{eq:B0-moments}
   \E_\tau\bigl[\mathsf Z_0^u\bigr]\le C\,N^{-u/2}\,\mathsf Y(\sigma)^u :
\end{equation}
for the first quantity this follows from the two bounds in~\eqref{eq:mixed} and $s\ge u/2$, and for the second from~\eqref{eq:product}, which bounds the moment of order $2s$ of the minimum, and the monotonicity of the norms.
By Lemma~\ref{lem:potentials}\ref{it:pot-scale}, $\Phi_{p,\Lambda}(\zeta x)\le(\zeta^q+\zeta^p)\Phi_{p,\Lambda}(x)$ for all $\zeta\ge0$; with $x=\mathsf U^{(2)}(\sigma)/\sqrt N$, the bound $\mathsf Y\le\mathsf U^{(2)}$ and~\eqref{eq:B0-moments} for $u=q$ and $u=p$ we get
\begin{equation}\label{eq:B0-potential}
   \E_\tau\bigl[\Phi_{p,\Lambda}(\mathsf Z_0)\bigr]\le C\,\Phi_{p,\Lambda}\bigl(\mathsf U^{(2)}(\sigma)/\sqrt N\bigr).
\end{equation}
Also, by Markov's inequality, \eqref{eq:mixed}, \eqref{eq:product} and the second bound of Lemma~\ref{lem:lowdegree},
\begin{equation}\label{eq:B0-tail}
   \Pr_\tau\Bigl[\mathsf Z_0>N^{-1/4}\bigl(\mathsf U^{(1)}+N^{-a'}\mathsf U^{(2)}\bigr)(\sigma)\Bigr]\le C\,N^{-s/2}(\log N)^C .
\end{equation}

\paragraph{From random to fixed placements.}
For a part permutation $\tau$ of $\mathcal C$ we have $\mathsf b_{\sigma\tau}(S)=\mathsf b_\sigma(\tau(S))$: the average of $\mathsf U(\sigma\tau\rho)$ over the permutations $\rho$ of $S$ is the average of $\mathsf U(\sigma\rho'\tau)=\mathsf U(\sigma\rho')$ over the permutations $\rho'=\tau\rho\tau^{-1}$ of $\tau(S)$, by~\eqref{eq:invariance}.
Hence $\mathsf c_{A_1,\dots,A_t}(\sigma\tau)=\mathsf c_{\tau(A_1),\dots,\tau(A_t)}(\sigma)$, and similarly $\mathsf U^{(1)}(\sigma\tau)=\mathsf U^{(1)}(\sigma)$ and $\mathsf U^{(2)}(\sigma\tau)=\mathsf U^{(2)}(\sigma)$.
Since $\sigma\tau$ is uniformly distributed when $\sigma$ is, the bounds~\eqref{eq:B0-potential} and~\eqref{eq:B0-tail}, averaged over $\sigma$, hold for the original sets $A_1,\dots,A_s$ in place of the random sets $\mathcal A_i$; they also hold with $\sigma h$ in place of $\sigma$, for every fixed $h\in\Sym_m$.
Finally, by Lemma~\ref{lem:potentials}\ref{it:pot-convex} and Jensen's inequality, $\Phi_{p,\Lambda}(\mathsf U^{(2)}/\sqrt N)\le\mathsf T_\kappa\bigl[\Phi_{p,\Lambda}(\mathsf U/\sqrt N)\bigr]$ pointwise, and $\mathsf T_\kappa$ preserves averages.

For a fixed $\sigma$, let $\mathsf Z_*(\sigma)$ be the maximum of the quantities $|\mathsf c_{A_1,\dots,A_s}(\sigma h)|$ and $\min_{i\le s}|\mathsf c_{A_i}(\sigma h)|$ over all $h\in\Sym_m$ and all choices of the sets of points $A_1,\dots,A_s$ of pairwise disjoint nonempty sets of parts of the block $j_0$ (the maximum of an empty family being $0$).
The number of terms in this maximum is bounded by a constant, so the conclusions above give
\begin{equation}\label{eq:Bstar}
\begin{gathered}
   \E_\sigma\bigl[\Phi_{p,\Lambda}(\mathsf Z_*)\bigr]\le C\,\E_\sigma\bigl[\Phi_{p,\Lambda}(\mathsf U/\sqrt N)\bigr],\\
   \Pr_\sigma\Bigl[\mathsf Z_*>N^{-1/4}\max_{h}\bigl(\mathsf U^{(1)}+N^{-a'}\mathsf U^{(2)}\bigr)(\sigma h)\Bigr]\le C\,N^{-s/2}(\log N)^C .
\end{gathered}
\end{equation}

\paragraph{From the coefficients to the sensitivity.}
Lemma~\ref{lem:shuffle} follows from~\eqref{eq:Bstar}, Lemma~\ref{lem:potentials}\ref{it:pot-scale} and the following inequality, valid for every $\sigma$:
\begin{equation}\label{eq:cube}
    \sens(f_\sigma)\le C\,\mathsf Z_*(\sigma).
\end{equation}
To prove it, let $h\in\Sym_m$ and let $\tau_1,\dots,\tau_r$ be disjoint permutations, none of them the identity, with $\min_i|f_\sigma(h\tau_i)-f_\sigma(h)|=\sens(f_\sigma)=:\theta$; if no such family exists then $\theta=0$.
Let $A_i$ be the set of points of the parts in which $\tau_i$ acts, and consider the function $\mathsf g(x):=\mathsf F(\sigma h\prod_i\tau_i^{x_i})$ on the cube $\{0,1\}^r$.
By~\eqref{eq:cube-identity}, every alternating sum of $\mathsf g$ over a subcube of dimension $s$ is an alternating sum of $2^s$ values of a function $\mathsf c_{A_{i_1},\dots,A_{i_s}}$, so its absolute value is at most $2^s\mathsf Z_*$.
In the expansion $\mathsf g(x)=\sum_{T\subseteq[r]}\hat{\mathsf g}_T\prod_{i\in T}x_i$, the coefficient $\hat{\mathsf g}_T$ is the alternating sum over the subcube spanned by $T$ at the origin; for $|T|\ge s$ it is a signed sum of $2^{|T|-s}$ alternating sums over subcubes of dimension $s$, so $|\hat{\mathsf g}_T|\le2^r\mathsf Z_*$.
Hence $\mathsf g$ differs by at most $4^r\mathsf Z_*$, at every point, from a polynomial $\mathsf g_0$ of degree less than $s$.

Suppose that $\theta>C_0\mathsf Z_*$ for a large constant $C_0$.
Fix an axis $i$.
The difference of $\mathsf g_0$ in the direction $i$ is a polynomial of degree at most $s-2$ on the cube $\{0,1\}^{r-1}$, whose value at the origin has absolute value at least $\theta-2\cdot4^r\mathsf Z_*\ge\theta/2$.
A nonzero polynomial of degree $j$ on a cube is nonzero on at least a fraction $2^{-j}$ of its points (by induction on the dimension, taking a difference along an axis on which the polynomial depends); by compactness there is a constant $c_{r,s}>0$ such that a polynomial of degree at most $s-2$ on $\{0,1\}^{r-1}$ has absolute value at least $c_{r,s}$ times its maximum on at least a fraction $2^{-(s-2)}$ of the points.
Hence, if $C_0$ is large enough, on at least a fraction $2^{-(s-2)}$ of the edges of the cube in the direction $i$ the function $\mathsf g$ changes by more than $2\mathsf Z_*$.
By~\eqref{eq:one-axis}, at one of the two endpoints of such an edge the function $|\mathsf c_{A_i}|$ exceeds $\mathsf Z_*$; charge the edge to that endpoint.
A vertex of the cube cannot be charged along $s$ different axes $i_1,\dots,i_s$, for then $\min_{l\le s}|\mathsf c_{A_{i_l}}|$ would exceed $\mathsf Z_*$ at that vertex, contrary to the definition of $\mathsf Z_*$.
So there are fewer than $s\,2^r$ charges, whereas their number is at least $r\cdot2^{-(s-2)}\,2^{r-1}=2s\,2^r$ by the choice $r=s2^s$.
This contradiction proves~\eqref{eq:cube}, and with it Lemma~\ref{lem:shuffle}.

\subsection{Proof of Proposition~\ref{prop:main}}\label{sec:lp-finish}

Let $q$ be the exponent of Lemma~\ref{lem:operator}, fix an integer $l_0>2(p-q)/(q-2)$, and let
\[
   t_0:=l_0+1+a' ;
\]
this number does not depend on $\kappa$.
For $0\le j\le J$ and $l\ge0$ let
\[
    \mathsf F_{j,l}:=\mathsf K_1\cdots\mathsf K_j\,\mathsf T_\kappa^{\,l}\,\mathsf B,\qquad\text{so that}\qquad\mathsf F_{j,l}=\mathsf T_\kappa\mathsf F_{j,l-1}\quad\text{and}\quad\mathsf F_{j+1,l}=\mathsf K_{j+1}\mathsf F_{j,l}.
\]
We record three properties of these functions.
\begin{enumerate}[label=(\roman*)]
\item $\|\mathsf F_{j,l}\|_q\le1$: this holds for $\mathsf B$, the shuffles are averages of translations, and each $\mathsf K_j$ is a contraction in $L^q$ on every coset by Lemma~\ref{lem:operator}.
\item $\mathsf F_{0,l}$ takes values in $[0,1]$.
\item $\mathsf F_{j,l}$ satisfies~\eqref{eq:invariance} for the set $\mathcal C$ of the parts of the blocks $j+1,\dots,L$, because the part permutations of $\mathcal C$ preserve $\mathcal P_*$ and commute with $\mathsf K_1,\dots,\mathsf K_j$ and with the shuffles; and $L-j\ge\delta L$.
\end{enumerate}
Hence, for $j<J$ and $l\ge1$, Lemma~\ref{lem:shuffle} applies to $\mathsf U=\mathsf F_{j,l-1}$, $\mathsf F=\mathsf F_{j,l}$ and the block $j_0=j+1$.
With $f_\sigma(h)=\mathsf F_{j,l}(\sigma h)$ we have $(\mathsf Kf_\sigma)(h)=\mathsf F_{j+1,l}(\sigma h)$, so for every potential $\mathsf W$ the averages over $\sigma$ of $\E[\mathsf W(f_\sigma)]$ and $\E[\mathsf W(\mathsf Kf_\sigma)]$ are $\E[\mathsf W(\mathsf F_{j,l})]$ and $\E[\mathsf W(\mathsf F_{j+1,l})]$.

\paragraph{Step 1: large values.}
Let $\mathsf a_{j,l}:=\E[\Phi_{p,N}(\mathsf F_{j,l})]$.
By~\eqref{eq:local} with scale $N$, by~\eqref{eq:absolute} and by Lemma~\ref{lem:potentials}\ref{it:pot-scale},
\[
   \mathsf a_{j+1,l}\le\mathsf a_{j,l}+C\,\E\bigl[\Phi_{p,N}(\mathsf F_{j,l-1}/\sqrt N)\bigr]\le\mathsf a_{j,l}+C\,N^{-q/2}\,\mathsf a_{j,l-1}.
\]
Moreover $\mathsf a_{0,l}\le1$ by (ii), and $\mathsf a_{j,0}\le N^{p-q}$ by (i) and Lemma~\ref{lem:potentials}\ref{it:pot-mono}.
Summing over the at most $N$ values of $j$, the numbers $\bar{\mathsf a}_l:=\max_{j\le J}\mathsf a_{j,l}$ satisfy $\bar{\mathsf a}_l\le1+C\,N^{1-q/2}\,\bar{\mathsf a}_{l-1}$, and since $l_0(q/2-1)>p-q$,
\begin{equation}\label{eq:large-values}
    \bar{\mathsf a}_l\le C\qquad\text{for every fixed }l\ge l_0 .
\end{equation}
Next let $l\ge l_0+1$ and apply the same argument to the potential $\Psi_{p,\sqrt N}$, which vanishes on $\mathsf F_{0,l}$.
Now the error term is $C\,\E[\Phi_{p,\sqrt N}(\mathsf F_{j,l-1}/\sqrt N)]=C\,N^{-p/2}\,\E[\Phi_{p,N}(\mathsf F_{j,l-1})]\le C\,N^{-p/2}$, by the identity $\Phi_{p,\sqrt N}(x/\sqrt N)=N^{-p/2}\Phi_{p,N}(x)$ and~\eqref{eq:large-values}.
Summing over $j$ and using $\Psi_{p,1}\le\Psi_{p,\sqrt N}$,
\begin{equation}\label{eq:tail}
    \max_{j\le J}\E\bigl[\Psi_{p,1}(\mathsf F_{j,l})\bigr]\le C\,N^{1-p/2}\qquad\text{for every fixed }l\ge l_0+1 .
\end{equation}
This controls the negative values that are large in absolute value.
It does not suffice: a bound on a moment of order $p$ still allows negative values of order $N^{-1/2}$ on a set of constant measure.

\paragraph{Step 2: small negative values.}
Let $\mathsf d_{j,l}:=\E[\Psi_{8,1}(\mathsf F_{j,l})]$.
We claim that for every fixed $l\ge l_0+2$ and all $j<J$,
\begin{equation}\label{eq:last}
    \mathsf d_{j+1,l}\le\mathsf d_{j,l}+C\,N^{-2}\,\mathsf d_{j,l-1}+C\,N^{-2a'}.
\end{equation}
Call $\sigma$ \emph{violating} if $\E[\Psi_{8,1}(\mathsf Kf_\sigma)]>\E[\Psi_{8,1}(f_\sigma)]$.
Only violating $\sigma$ contribute to an increase, and for them Lemma~\ref{lem:local} gives $\|f_\sigma\|_\infty\le C\sens(f_\sigma)$ and an increase of at most $C\,\Phi_{8,1}(\|f_\sigma\|_\infty)$.
We distinguish three cases.

If $\|f_\sigma\|_\infty>N$, we use that $\Phi_{8,1}(x)\le|x|^q\le2^{p-q}N^{q-p}\Phi_{p,N}(x)$ for $|x|\ge N$; summing over the $m!$ points $h$, the contribution of these $\sigma$ is at most $C\,N^{q-p}\,\mathsf a_{j,l}\le C\,N^{q-p}$.
If $\|f_\sigma\|_\infty\le N$ and $\sigma$ belongs to the exceptional set of~\eqref{eq:relative}, the contribution is at most $C\,N^{8}\cdot N^{-s/2}(\log N)^C$.
Both bounds are at most $C\,N^{-2a'}$, by~\eqref{eq:lp-parameters}.

In the remaining case~\eqref{eq:relative} holds.
Since $\mathsf U^{(1)}=\mathsf T_\kappa|\mathsf U|=\mathsf F+2\,\mathsf T_\kappa\mathsf U_-$, where $\mathsf U=\mathsf F_{j,l-1}$, we get
\[
   \|f_\sigma\|_\infty\le C\,N^{-1/4}\Bigl(\|f_\sigma\|_\infty+\max_{h}\bigl(2\,\mathsf T_\kappa\mathsf U_-+N^{-a'}\mathsf U^{(2)}\bigr)(\sigma h)\Bigr).
\]
For large $N$ the first term on the right can be absorbed in the left side.
Summing over $h$ and averaging over $\sigma$, the contribution of this case to the increase is at most
\[
    C\,\E\bigl[\Phi_{8,1}\bigl(N^{-1/4}\,\mathsf T_\kappa\mathsf U_-\bigr)\bigr]+C\,N^{-a'q}\,\E\bigl[(\mathsf U^{(2)})^q\bigr].
\]
Here $\E[(\mathsf U^{(2)})^q]\le\E|\mathsf U|^q\le1$ by Jensen's inequality and (i).
For the first term, note that $\Phi_{8,1}(N^{-1/4}y)\le C\,N^{-2}\,\Phi_{8,1}(y)$ for $0\le y\le1$ and $\Phi_{8,1}(N^{-1/4}y)\le\Phi_{8,1}(y)\le C\,\Phi_{p,1}(y)$ for $y\ge1$.
Taking $y=\mathsf T_\kappa\mathsf U_-$ and applying Jensen's inequality to the convex functions $\Phi_{8,1}$ and $\Phi_{p,1}$,
\[
   \E\bigl[\Phi_{8,1}\bigl(N^{-1/4}\,\mathsf T_\kappa\mathsf U_-\bigr)\bigr]\le C\,N^{-2}\,\E[\Psi_{8,1}(\mathsf U)]+C\,\E[\Psi_{p,1}(\mathsf U)]\le C\,N^{-2}\,\mathsf d_{j,l-1}+C\,N^{1-p/2},
\]
by~\eqref{eq:tail} for $l-1\ge l_0+1$.
Since $N^{1-p/2}\le N^{-2a'}$, this proves~\eqref{eq:last}.

\paragraph{Step 3: conclusion.}
We have $\mathsf d_{0,l}=0$ by (ii), and $\mathsf d_{j,l}\le1$ by (i), because $\Psi_{8,1}(x)\le|x|^q$.
Summing~\eqref{eq:last} over $j$, the numbers $\bar{\mathsf d}_l:=\max_{j\le J}\mathsf d_{j,l}$ satisfy $\bar{\mathsf d}_l\le C\,N^{-1}\,\bar{\mathsf d}_{l-1}+C\,N^{1-2a'}$ for $l\ge l_0+2$.
Starting from $\bar{\mathsf d}_{l_0+1}\le1$ and iterating $a'$ times, we obtain $\bar{\mathsf d}_{t_0}\le C\,N^{-a'}$.
Finally, $\Psi_{8,1}(x)\ge2^{q-8}x_-^8$ when $x_-\le1$ and $\Psi_{8,1}(x)\ge2^{q-8}x_-^q\ge2^{q-8}x_-$ when $x_-\ge1$.
By H\"older's inequality,
\[
   \E\bigl[(\mathsf F_{J,t_0})_-\bigr]\le C\,\bar{\mathsf d}_{t_0}^{\,1/8}+C\,\bar{\mathsf d}_{t_0}\le C\,N^{-a'/8}=C\,N^{-a-6}.
\]
This holds for all sufficiently large $N$; for the finitely many remaining values of $N$ the left side is bounded, and the bound holds after increasing $C$.
This completes the proof of Proposition~\ref{prop:main}, and hence of Theorems~\ref{thm:transfer}, \ref{thm:lp} and~\ref{thm:lp-intro}.

\section{Open questions}\label{sec:open}

We close with some questions that our results leave open.

\begin{enumerate}
\item \emph{The approximation threshold.}
By Theorems~\ref{thm:hardness} and~\ref{thm:sdp}, the best approximation factor achievable in polynomial time for \mindisagree{} on complete graphs lies between $c_3=1.0950\ldots$, assuming the Unique Games Conjecture, and $\frac43-10^{-30}$.
The margin by which Theorem~\ref{thm:sdp} improves on $\frac43$ reflects the method of proof and not, as far as we know, the power of the relaxation: what is the integrality gap of the relaxation of Section~\ref{sec:tables} for a small width $k$?

\item \emph{A proof without a computer.}
The inequality~\eqref{eq:cyclic} of Lemma~\ref{lem:certificate} is verified by a program.
Is there a rule for choosing the first cluster whose analysis can be carried out by hand, even if only for the inequality $3d_V(C)\le4\ell_V(C)$, without the saving term of Theorem~\ref{thm:first}?

\item \emph{The size of linear programs.}
Theorem~\ref{thm:lp}\ref{it:lp-lower} shows that linear programming formulations certifying a factor below $\frac43$ have superpolynomial size.
Our argument does not give an explicit growth rate.
Do such formulations require size $2^{N^{\Omega(1)}}$, as is the case for constraint satisfaction problems~\cite{Kothari+17}?

\end{enumerate}

\section*{Acknowledgments}
DGS is supported by the grant PID2024-155946NB-I00 funded by Ministerio de Ciencia, Innovaci\'on y Universidades (MICIU), Agencia Estatal de Investigaci\'on (AEI/10.13039/501100011033) and the European Social Fund Plus (ESF+).

\setlength{\bibsep}{3.5pt plus 1pt minus .5pt}
\bibliographystyle{abbrvnat}
\bibliography{refs}

\appendix
\section{The triangle certificate}\label{app:certificate}

This appendix proves Lemma~\ref{lem:certificate}.
Section~\ref{app:data} describes the membership table and certificate stored in the verifier's \file{coefficients.txt}.
The paper's source archive includes the same rows of integers in \file{anc/coefficients.json}.
Sections~\ref{app:bernstein}--\ref{app:nn} describe how to verify inequality~\eqref{eq:cyclic}, and Section~\ref{app:execution} gives the link to the programs and instructions for running them.
All computations use integer arithmetic, with exact rational numbers for configurations with three positive pairs and intervals rounded outwards for the others.

\paragraph{Conventions.}
We use the notions and the notation of Section~\ref{sec:rule}: normalized signs, types, the coefficients $b_e,c_e$ of~\eqref{eq:coef-pos} and~\eqref{eq:coef-neg}, the functions $s$, $s^\star$, $\omega$, $\vartheta_y$, $\xi_y$, states, and the quantities $\bit$, $\Bit$, $\Tri$ of Section~\ref{sec:triangle}.
Since no LP solution appears in this appendix, we use single letters for the numbers that describe a triangle configuration: $t$ for the triple value $y_{uvw}$ and, except in Section~\ref{app:nn}, $x$ for the value of a negative pair and $y$, $y'$ for values of positive pairs.
We write $\mathrm P$ and $\mathrm N$ for positive and negative pairs, so that the configurations fall into the four classes $\mathrm{PPP}$, $\mathrm{PPN}$, $\mathrm{PNN}$ and $\mathrm{NNN}$ according to the signs of their three pairs.
For a positive pair of value $y$ we write $b_y=4y-1+10^{-5}\hat\sav^+(y)$ and $c_y=b_y+3$.
When a quantity ranges over an interval, the subscripts $-$ and $+$ denote the lower and the upper end of the interval, as in $x_-\le x\le x_+$; more generally, they denote a lower and an upper bound for the quantity.

\subsection{The data}\label{app:data}

The certificate uses the Hilbert spaces
\[
   \mathcal H_{\vf}=\R^{24}\oplus L^2[0,1]\oplus L^2[0,1],\qquad\mathcal H_{\vg}=\R^4,\qquad\mathcal H_{\vpsi}=\R^3 .
\]
We call the first $24$ coordinates of a vector $\vf_h$ its \emph{ordinary part} and the other two its \emph{function components}.

\paragraph{Header and knots.}
The first line of the file lists the scale $10^{10}$, the numbers of knots for positive spokes ($21$), for negative spokes ($46$), for rates ($6$), the number of bins of the seed ($7$), and the dimensions $24,4,3$.
Every integer after the first line is to be divided by the scale.
Line~2 gives the constants $0.45$ and $0.5$ of $\omega(\tau)=\tau(1+2\cdot0.45\,\tau)+0.5\,(\tau-0.4)_+$.
Line~3 gives the $21$ knots for the distance $\tau=|y-\frac12|$ of a positive value from $\frac12$, in increasing order from $0$ to $\frac12$.
Line~4 gives, in increasing order, the six distances that define the bins of the seed (Section~\ref{sec:membership}), and line~5 the rate knots $0,\frac15,\dots,1$.

\paragraph{Positive spokes.}
For every state $h$ of a positive spoke, $\vg_h=0$ and $\lambda_h=0$; if its value is $y\le\frac16$, also $\vf_h=0$ and $\vpsi_{(+,y)}=0$.
For $y>\frac16$ the data are in lines 6--25 if $y\le\frac12$ and in lines 26--45 if $y>\frac12$.
Each of these two blocks has one row for each nonzero distance knot, and a row of zeros is to be inserted at distance zero.
A row is split as
\[
   (\mathsf c,\ \mathsf C_\perp,\ \mathsf N,\ \vpsi)\in\R\times\R^{23}\times\R^{24}\times\R^3 .
\]
The entries $\mathsf c$ and $\vpsi$ are interpolated linearly in $\tau$ between consecutive knots, except that $\mathsf c$ is constant on the first interval, equal to its value at the first nonzero knot.
The entries $\mathsf C_\perp$ and $\mathsf N$ are interpolated linearly in $\omega(\tau)$ between the images under $\omega$ of consecutive knots.
With the interpolated values at $\tau=|y-\frac12|$, let
\begin{equation}\label{eq:CyBy}
   \mathsf C_y:=\Bigl(2\vartheta_y+\bigl(y-\tfrac12\bigr)+\bigl(y-\tfrac12\bigr)^2\mathsf c,\ \ \mathsf C_\perp\Bigr)\in\R^{24},\qquad\mathsf B_y:=(\xi_y-y)\,\mathsf N\in\R^{24}.
\end{equation}
For the state $h=(+,y,\alpha,0)$ the ordinary part of $\vf_h$ is $(\alpha-y)\,\mathsf C_y+\mathsf B_y$, and $\vpsi_{(+,y)}$ is the interpolated $\vpsi$.

The function components deal with the position of the common seed $Z$ inside an interval between consecutive knots.
We regard the elements of $L^2[0,1]$ as functions of the variable $1-Z$; recall that, for $y>\frac16$, a vertex whose spoke is positive of value $y$ follows its bit when $Z\le\vartheta_y$, that is, when $1-Z\ge\omega(|y-\frac12|)$.
Let $[\tau_-,\tau_+]$ be the interval between consecutive distance knots that contains $\tau=|y-\frac12|$, let $\mathsf l=\omega(\tau_-)$, $\mathsf r=\omega(\tau_+)$ and $\mathsf z=\omega(\tau)$, and let
\begin{equation}\label{eq:bridge-fn}
   \varphi_y:=2\Bigl(\mathbf 1_{[\mathsf l,\mathsf z]}-\frac{\mathsf z-\mathsf l}{\mathsf r-\mathsf l}\,\mathbf 1_{[\mathsf l,\mathsf r]}\Bigr)\in L^2[0,1].
\end{equation}
The two function components of $\vf_h$ are $(\alpha-y)\,\varphi_y$ and $(y-\xi_y)\,\varphi_y$; the same two copies of $L^2[0,1]$ are used on both sides of $\frac12$.
On the event that $1-Z$ lies in $[\mathsf l,\mathsf r]$, the function $\varphi_y$ is twice the indicator of the event $1-Z\le\mathsf z$, in which the vertex does not follow its bit, minus twice the conditional probability of this event; elsewhere $\varphi_y$ vanishes.
For two values $y,y'$ whose distances lie in different intervals, $\ip{\varphi_y}{\varphi_{y'}}=0$; if they lie in the same interval, with $\mathsf l,\mathsf r$ as above, $\mathsf z=\omega(|y-\frac12|)$ and $\mathsf z'=\omega(|y'-\frac12|)$, then
\begin{equation}\label{eq:bridge}
   \mathsf H_{yy'}:=\ip{\varphi_y}{\varphi_{y'}}=\frac{4\,(\min\{\mathsf z,\mathsf z'\}-\mathsf l)\,(\mathsf r-\max\{\mathsf z,\mathsf z'\})}{\mathsf r-\mathsf l}.
\end{equation}
At a knot the function $\varphi_y$ vanishes, so either adjacent interval gives the same result.
Moreover $\|\varphi_y\|^2=\mathsf H_{yy}\le\mathsf r-\mathsf l\le1$.

\paragraph{Negative spokes.}
Line~46 gives the $46$ knots for the value $x$ of a negative spoke, from $0$ to $\frac78$; the values $0.013$ and $0.03$ occur twice.
At a repeated knot the first copy specifies the value at the knot and the limit from the left, and the second copy the limit from the right.
For each knot the file gives seven rows.
\begin{itemize}
\item The first row gives $(\vpsi,\ \vf,\ \mathsf p^0)$ for the bit $\alpha=0$, with $3+24+7$ entries. This $\vpsi$ is used for both bits. For the bit $0$ we set $\vg=0$, $\lambda=0$ and $\mathsf p^1=\mathsf p^0$.
\item The next six rows give $(\vf,\ \vg,\ \lambda,\ \mathsf p^0,\ \mathsf p^1)$ for the bit $\alpha=1$ and the six rate knots in increasing order, with $24+4+1+7+7$ entries.
\end{itemize}
Each vector $\mathsf p^0$, $\mathsf p^1$ lists the seven bins in increasing order of the seed; the vectors $\vf$ have zero function components.
All quantities are interpolated linearly in $x$ between consecutive knots and, for the bit $1$, linearly in the rate between consecutive rate knots; that is, by the tensor product of the two linear interpolations.
For the bit $1$ and $x>0.55$, where the spoke is not active, the row of rate zero is used for all rates, with $\lambda=0$ and $\mathsf p^1:=\mathsf p^0$.
This defines a membership table in the sense of Definition~\ref{def:table} and a certificate in the sense of Definition~\ref{def:certificate}, provided that the entries $\mathsf p^0,\mathsf p^1$ lie in $[0,1]$ and that $\lambda\le0$ at rate zero for $x\le0.03$; the program checks these conditions at the knots, which suffices because of the interpolation.
The vectors and the multipliers defined in this way are bounded, because they are interpolated from finitely many rows and $\|\varphi_y\|\le1$.
The program also checks that $\vpsi$, $\vf$ and $\mathsf p^0$ vanish for $x=0$ and bit $0$.

\paragraph{Why the value $\frac12$ is delicate.}
For a positive spoke of value $\frac12$ the rule follows the bit, the vector $\vf$ has the single nonzero coordinate $2(\alpha-\frac12)$, and $\vpsi=0$.
In a configuration with three positive pairs of value $\frac12$, the terms $b_{vw}(\overline{M_{h_v}}+\overline{M_{h_w}})-c_{vw}J$ of~\eqref{eq:bit}, averaged over the bits, contribute $1-4t$ at each pivot, and the terms $\ip{\vf_{h_v}}{\vf_{h_w}}$ contribute $4t-1$.
In a configuration with two positive pairs of value $\frac12$ and a negative pair of value $0$, the three pivots contribute $-1$, $\frac12$ and $\frac12$.
Thus~\eqref{eq:cyclic} holds with equality on both configurations, and both occur in the half-star solutions of Section~\ref{sec:line-graphs}.
No finite grid near these configurations can therefore replace an argument that is exact in the values.

The leading terms of $\omega$ and of the first coordinate of $\mathsf C_y$ are forced by this tightness.
Perturb one value of the all-positive configuration to $y=\frac12+\epsilon$, write $\mu_y:=\xi_y+(y-\xi_y)\vartheta_y$ for the probability that a vertex whose spoke is positive of value $y$ joins, and let $\mathsf C^{1}_y$ be the first coordinate of $\mathsf C_y$.
The left side of~\eqref{eq:cyclic} becomes
\[
   \bigl(4\epsilon+10^{-5}\hat\sav^+(y)\bigr)(1-t)+1-2\mu_y+4\,(\mathsf C^{1}_y-2\vartheta_y)\bigl(t-\tfrac y2\bigr).
\]
If $\omega(|\epsilon|)=\beta_1|\epsilon|+O(\epsilon^2)$ and $\mathsf C^{1}_y=2\vartheta_y+\beta_2\,\epsilon+O(\epsilon^2)$, then $\mu_y=\frac12+(1+\frac{\beta_1}2)\epsilon+O(\epsilon^2)$ and the coefficient of $\epsilon$ in this expression is $2-\beta_1-\beta_2+4(\beta_2-1)t$.
Every fixed $t\in(0,\frac12)$ is feasible for both signs of a small $\epsilon$, so this coefficient must vanish identically, which forces $\beta_1=\beta_2=1$.

\paragraph{How the certificate was found.}
For a fixed rule one can ask for~\eqref{eq:cyclic} on a finite sample of configurations and rates.
The unknown vectors enter only through their Gram matrices, so this is a semidefinite feasibility problem in these matrices, the multipliers and upper bounds for the quantities $\Bit$.
In the numerical search we worked directly with the coordinates of the vectors and adjusted the rule and the certificate together, using the quasi-Newton method L-BFGS-B~\cite{lbfgsb} to decrease a penalty for the violated inequalities, alternating with searches for new violated configurations.
The resulting table consists of rational numbers.
The proof below verifies the inequality for the interpolated data independently of the search and makes no assumption on where the worst configurations lie.

\subsection{Polynomial bounds}\label{app:bernstein}

On $[0,1]$ the Bernstein basis of degree $n$ consists of the polynomials $\mathsf b^n_i(x)=\binom nix^i(1-x)^{n-i}$, $0\le i\le n$; on a box we rescale each coordinate to $[0,1]$ and use products of these polynomials~\cite{bernstein_basis}.
The basis polynomials are nonnegative and sum to one.
We call \emph{controls} of a polynomial on a box any numbers that are upper bounds for its coefficients in this basis.
The polynomial whose coefficients are the controls dominates the given polynomial on the box, and the largest control is an upper bound for it.
We use two consequences.
\begin{enumerate}
\item If $P(x,r)=\sum_\nu\mathsf b_\nu(x)\,P_\nu(r)$, where $r$ ranges over a set $\mathcal R$, then
\[
   \sup_{r\in\mathcal R}P(x,r)\le\sum_\nu\mathsf b_\nu(x)\,\sup_{r\in\mathcal R}P_\nu(r).
\]
Here $\mathcal R$ may be any set containing the values of $r$ that are admissible for some $x$ in the box; in particular different coefficients may be maximized at different $r$.
Once an upper polynomial for a quantity $\Bit$ has been obtained, it may be multiplied by the probability of the corresponding bits, which is nonnegative on the feasible region.
\item To prove that $P\le0$ wherever $P'\ge0$, it suffices to find a number $\lambda\ge0$ for which $P+\lambda P'$ has nonpositive controls.
If $\mathsf k_\nu$ and $\mathsf k'_\nu$ are controls of $P$ and of $P'$ in the same basis, the numbers $\mathsf k_\nu+\lambda\mathsf k'_\nu$ are controls of $P+\lambda P'$; the program decides with integer arithmetic whether the sets $\{\lambda\ge0:\mathsf k_\nu+\lambda\mathsf k'_\nu\le0\}$, which are intervals, have a common point.
\end{enumerate}
Products are expanded by the identity
\begin{equation}\label{eq:bern}
    \mathsf b^n_i\,\mathsf b^{n'}_j=\frac{\binom ni\binom{n'}j}{\binom{n+n'}{i+j}}\,\mathsf b^{n+n'}_{i+j},
\end{equation}
applied in each variable; multiplying by the constant $1$ raises the degree.
\emph{Subdivision} replaces a box by smaller boxes that cover it and repeats the test on each of them.

\subsection{Two positive spokes}\label{app:pp}

Consider a pivot with two positive spokes of values $y$ and $y'$, and triple value $t$.
The rates vanish, and averaging over the bits gives closed formulas.
For a value $y\le\frac16$ all the data $\mathsf C_y,\mathsf B_y,\vpsi,\varphi_y$ are zero.
Recall $\mu_y=\xi_y+(y-\xi_y)\vartheta_y$, and let $\vartheta_\wedge:=\min\{\vartheta_y,\vartheta_{y'}\}$ and $\mathsf H:=\mathsf H_{yy'}$ as in~\eqref{eq:bridge}.
The average over the bits of the quantity $J$ of~\eqref{eq:J} is
\begin{equation}\label{eq:jointpos}
   \mathsf J_{yy'}(t)=\mu_y\mu_{y'}+(\vartheta_\wedge-\vartheta_y\vartheta_{y'})(y-\xi_y)(y'-\xi_{y'})+\vartheta_\wedge\,(t-yy').
\end{equation}
Indeed, both vertices follow their bits when the seed is at most $\vartheta_\wedge$; the middle term is the covariance of the conditional means given the seed, and the last one comes from the covariance of the bits.
Similarly, the average of $\ip{\vf_{h_v}}{\vf_{h_w}}$ is
\begin{equation}\label{eq:Fpos}
   \mathsf f_{yy'}(t)=\ip{\mathsf B_y}{\mathsf B_{y'}}+\mathsf H\,(y-\xi_y)(y'-\xi_{y'})+\bigl(\ip{\mathsf C_y}{\mathsf C_{y'}}+\mathsf H\bigr)(t-yy').
\end{equation}
If the pair opposite to the pivot is $e$, of value $y_e$, the triangle term~\eqref{eq:Tri} of the pivot is therefore
\begin{equation}\label{eq:Ppos}
   \mathsf P_e(y,y',t):=b_e(\mu_y+\mu_{y'})-c_e\,\mathsf J_{yy'}(t)+\mathsf f_{yy'}(t)+(y_e-yy')\,\ip{\vpsi_{(+,y)}}{\vpsi_{(+,y')}},
\end{equation}
plus the debit $\Db$ when it applies.

These formulas explain the function components.
In~\eqref{eq:jointpos}, the covariance $\vartheta_\wedge-\vartheta_y\vartheta_{y'}$ of the events that the two vertices follow their bits has the total coefficient $(y-\xi_y)(y'-\xi_{y'})+t-yy'$, which is also the coefficient of $\mathsf H$ in~\eqref{eq:Fpos}.
Divide $[0,1]$ at the images under $\omega$ of the distance knots, and condition on the interval that contains $1-Z$; the expected conditional covariance of the two events is exactly $\mathsf H/4$.
Thus, when $c_e=4$, the function components cancel the part of the joint term that comes from the position of the seed within an interval; $c_e=4$ is the coefficient of a positive pair of value $\frac12$.

\subsection{Three positive pairs, and the face with a negative pair of value zero}\label{app:ppp}

For a configuration with three positive pairs, the left side of~\eqref{eq:cyclic} is the sum of three terms~\eqref{eq:Ppos}; no debit applies.
The program \file{positive.py} orders the three distances $\tau_i=|y_i-\frac12|$ increasingly and writes $y_i=\frac12+\epsilon_i\tau_i$ with signs $\epsilon_i\in\{-1,1\}$, trying all choices of the signs.
The domain of each $\tau_i$ is divided at the distance knots of the data and at $\frac13$ and $\frac38$, the distances at which the rule for values at most $\frac16$ and the sign normalization take effect.
On each product of three intervals, with a given order of the distances, all the quantities in~\eqref{eq:jointpos} and~\eqref{eq:Fpos} are given by fixed polynomials; in particular, for two values that exceed $\frac16$, the smaller of the two thresholds is that of the value at the larger distance (a value of at most $\frac16$ has threshold $0$).

Let the three values be indexed so that $y_{(1)}\le y_{(2)}\le y_{(3)}$; this order is determined by the signs and by the order of the distances.
The feasible region~\eqref{eq:local-feas} is $y_{(2)}+y_{(3)}-1\le y_{(1)}$, and the left side of~\eqref{eq:cyclic} is affine in $t$, so it suffices to consider $t=\max\{0,y_{(2)}+y_{(3)}-1\}$ and $t=y_{(1)}$; the sign of $y_{(2)}+y_{(3)}-1$ is determined by the larger of the two distances.
After the substitution the expression is a polynomial of total degree at most nine in the distances.

For each choice of intervals, the box is triangulated by sorting the coordinates rescaled to $[0,1]$, respecting the order of the distances inside equal intervals.
Each simplex is then intersected with the half-space $y_{(2)}+y_{(3)}-1\le y_{(1)}$.
A simplex contained in the half-space is kept.
A simplex with vertices strictly on both sides of the bounding plane is split along the edge that joins the two vertices at which the affine function $y_{(2)}+y_{(3)}-1-y_{(1)}$ is smallest and largest, at the point of this edge in the plane; each of the two parts that has a vertex strictly inside the half-space is treated in the same way, and a part without such a vertex is discarded.
A simplex of the triangulation that has no point strictly inside the half-space but touches the bounding plane is replaced by its face in that plane, because the feasible part of a box may be contained in the plane; a simplex that does not meet the half-space is discarded.
For each resulting simplex with vertices $\mathsf v_0,\dots,\mathsf v_j$, the \emph{negative} of the expression is homogenized to a form $\mathsf F$, and the program checks that the polynomial
\[
    \mathsf F\Bigl(\sum_{i=0}^j\chi_i\,\mathsf n_i\,(\mathsf v_i,1)\Bigr)
\]
in the variables $\chi_0,\dots,\chi_j$ has nonnegative coefficients, where the integers $\mathsf n_i>0$ clear the denominators of the vertices.
This proves the inequality on the simplex, because the cone generated by the vectors $(\mathsf v_i,1)$ contains $(\mathsf v,1)$ for every point $\mathsf v$ of the simplex.
If the test fails, an edge of the simplex is bisected and the test is repeated on both halves.

The same program treats the following auxiliary case, which is used in Section~\ref{app:ppn}: two positive pairs of values $y,y'$ and a negative pair of value $x=0$, so that $t=0$.
The spoke of value $0$ has bit $0$ almost surely, its state has zero vectors and its vertex never joins.
The left side of~\eqref{eq:cyclic} then reduces to
\begin{equation}\label{eq:Q0}
   \mathsf Q_0(y,y'):=3\,\mathsf J_{yy'}(0)+\mathsf f_{yy'}(0)-yy'\,\ip{\vpsi_{(+,y)}}{\vpsi_{(+,y')}}+b_y\,\mu_{y'}+b_{y'}\,\mu_y ,
\end{equation}
and the program proves $\mathsf Q_0(y,y')\le0$ for $y+y'\le1$.
We also need a bound for the polynomial extension of $\mathsf Q_0$ beyond this face, near the tight configuration: the same test on two small triangles gives
\begin{equation}\label{eq:corner}
   \mathsf Q_0(y,y')\le3.5002\,(y+y'-1)\qquad\text{if}\quad y+y'\ge1\quad\text{and}\quad\max\bigl\{|y-\tfrac12|,|y'-\tfrac12|\bigr\}\le2^{-15}.
\end{equation}
After sorting the two distances, the possible signs of the deviations are $(+,+)$ and $(-,+)$, up to ties; these are the two additional calls in the routine \texttt{corner}.

\subsection{Controls for configurations with both signs}\label{app:controls}

The configurations with at least one negative pair are treated by the C++ program \file{check.cpp}.
It starts from a division of the range of each value into intervals on which every formula that depends on one value is given by a fixed expression.
The range of a negative value is divided at the knots of the data and at the points $0.003$, $0.01$, $0.013$, $0.03$, $0.183$, $0.33$, $0.345$ and $0.55$, at which the parameters of Table~\ref{tab:parameters}, the activity of the spoke, or the functions $\beta$ of~\eqref{eq:trunc} and $s^\star$ of~\eqref{eq:sstar} change.
The functions $K_x$ and $\rho_x$ are bounded directly, so their other breakpoints need not be included.
The range of a positive value is divided at the points $\frac12\pm\tau$, where $\tau$ runs over the distance knots (which include the distances $0.005$ and $0.04$ of~\eqref{eq:norm-saving}) and over the six bin distances; at $\frac16$ and at $\frac12$; at the point $\frac{77}{114}$ where the two decreasing pieces of $s$ meet; at the ends $0.338$, $0.765$ and $0.795$ of the intervals $\mathcal J_x$; and at $0.692$ in the class $\mathrm{PPN}$, where a debit may occur, or at $0.183$ and $0.345$ in the other two classes, where $s^\star$ may be evaluated at a positive value.
The programs use some further division points, which is harmless.
Every piece is evaluated on its closure with its own formulas, so at a discontinuity the actual value belongs to one of the pieces tested.
The comparison in the gate~\eqref{eq:gate} is treated separately: whenever the bounds do not decide it, both outcomes are allowed.

For fixed rates, the quantities attached to a negative spoke are affine in its value, before multiplication by the probabilities of the bits.
For a positive spoke, the ordinary part of $\vf$ has degree at most four in its value.
For a positive and a negative spoke, the quantity~\eqref{eq:J} involves only the average of the decision of the positive spoke over each bin of the seed; for a bin $[Z_-,Z_+]$ and the bit $\alpha$ this average is
\[
   \xi_y+(\alpha-\xi_y)\,\min\Bigl\{1,\ \max\Bigl\{0,\ \frac{\vartheta_y-Z_-}{Z_+-Z_-}\Bigr\}\Bigr\},
\]
a polynomial on each of the chosen intervals.
The program converts the data of a positive spoke, including the cubic terms of $b_y$ and $c_y$, into controls of degree four by inverting the evaluation at the points $0,\frac14,\frac12,\frac34,1$ of the rescaled interval.
For two positive spokes it converts in the same way the combined expressions~\eqref{eq:jointpos} and~\eqref{eq:Fpos}, for both possible orders of the distances when necessary.

On each interval between consecutive rate knots, $\vf$, $\vg$, $\lambda$, $\mathsf p^0$ and $\mathsf p^1$ are affine in the rate $r$, so the products $r\lambda$, $r\vg$, $rP_h$ and $M_h$ have degree at most two.
If two affine functions take the values $\mathsf U_0,\mathsf U_1$ and $\mathsf V_0,\mathsf V_1$ at the two ends of an interval, their product has the Bernstein coefficients $\mathsf U_0\mathsf V_0$, $(\mathsf U_0\mathsf V_1+\mathsf U_1\mathsf V_0)/2$ and $\mathsf U_1\mathsf V_1$.
Hence a quantity $\bit$ with one varying rate is bounded on each of the five rate intervals by the maximum of a quadratic polynomial; for a quadratic with controls $\mathsf k_0,\mathsf k_1,\mathsf k_2$, this maximum is at most
\begin{equation}\label{eq:quadratic}
  \max\{\mathsf k_0,\mathsf k_2\}\quad\text{if }\mathsf k_1\le\max\{\mathsf k_0,\mathsf k_2\},\qquad\text{and}\qquad\mathsf k_0+\frac{(\mathsf k_1-\mathsf k_0)^2}{2\mathsf k_1-\mathsf k_0-\mathsf k_2}\quad\text{otherwise.}
\end{equation}
The correction term with $s^\star$ in~\eqref{eq:Lag}, which is present only at rate zero, is tested separately whenever it applies.

\subsection{One negative pair}\label{app:ppn}

Let $x$ be the value of the negative pair and $y\le y'$ the values of the positive pairs; the program (\file{pp.hpp}) also fixes which of $y,y'$ is closer to $\frac12$.

\paragraph{Boxes.}
Let $\mathsf T$ be one of $x$ and $y$, fixed in each initial box, and let $\mathsf o$ be the other.
The triple value is written as $t=\zeta\,\mathsf T$ with $0\le\zeta\le1$; this parametrization includes the case $\mathsf T=t=0$.
A \emph{box} consists of intervals for $x$, $y$, $y'$ and $\zeta$.
Since $y\le y'$, at a point $(x,y,y')$ the values of $t$ that are feasible in the sense of~\eqref{eq:local-feas} and have $\zeta\in[\zeta_-,\zeta_+]$ are those with
\begin{equation}\label{eq:endpp}
    \max\{\zeta_-\mathsf T,\ x+y'-1,\ y+y'-1\}\le t\le\min\{\zeta_+\mathsf T,\ \mathsf o\}.
\end{equation}
Consequently $t_-\le t\le t_+$ on the whole box, where
\[
   t_-:=\max\{0,\ y'_-+\max\{x_-,y_-\}-1,\ \zeta_-\mathsf T_-\},\qquad t_+:=\min\{\mathsf o_+,\ \zeta_+\mathsf T_+\}.
\]
The parameters $K_x$, $\rho_x$ and $\kappa_x$ are always evaluated with the formulas of the piece that contains the interval of $x$; on a piece, $K_x$ and $\rho_x$ are nonincreasing in $x$.

\paragraph{The pivot with two positive spokes.}
By~\eqref{eq:Ppos}, with $b_e=-(4-10^{-5})x$ and $c_e=b_e-3$, the triangle term of this pivot without the debit, plus the two terms $b_y\mu_{y'}+b_{y'}\mu_y$ that belong to the other two pivots, equals
\begin{equation}\label{eq:expand}
   \mathsf Q_0(y,y')+x\,\mathsf Q_1(y,y')+t\,\mathsf Q_2(y,y')+xt\,\mathsf Q_3(y,y'),
\end{equation}
where $\mathsf Q_0$ is the function~\eqref{eq:Q0} and
\begin{gather*}
  \mathsf Q_1=(4-10^{-5})\bigl(\mathsf J_{yy'}(0)-\mu_y-\mu_{y'}\bigr)+\ip{\vpsi_{(+,y)}}{\vpsi_{(+,y')}},\\
  \mathsf Q_2=3\vartheta_\wedge+\ip{\mathsf C_y}{\mathsf C_{y'}}+\mathsf H,\qquad
  \mathsf Q_3=(4-10^{-5})\vartheta_\wedge .
\end{gather*}
The four functions have degree at most four in each of $y,y'$.
In a box that meets $x=0$ and in which $|y-\frac12|$ and $|y'-\frac12|$ are at most $2^{-15}$, the term $\mathsf Q_0$ is replaced by $0$ if $y+y'\le1$ and by $3.5002\,t$ otherwise; this is justified by Section~\ref{app:ppp}, \eqref{eq:corner} and $y+y'-1\le t$, and it avoids any loss from the rounding of the controls at the tight configuration.

When the debit~\eqref{eq:debit} applies at this pivot, its denominator is $\varrho=\max\{0.45,\ y'-\delta\}$, because $y\le y'$; the program replaces it by its lower bound $\max\{0.45,\ y'_--\delta\}$, which gives an upper bound for the debit.
Up to the point where the minimum with $1$ in~\eqref{eq:debit} takes effect, the resulting function of $t$ is convex and increasing.
The program uses a constant upper bound, or the chord between $t_-$ and the smaller of $t_+$ and the saturation point, continued beyond that point; if the function is already saturated it uses the constant.

\paragraph{The remaining rate.}
Consider now the pivot whose spokes are the negative pair, of value $x$, and the positive pair of value $y$; the opposite pair is positive of value $y'$.
The other pivot is treated in the same way with $y$ and $y'$ exchanged.
In $\bit$ we omit the term $b_{y'}\overline{M}$ of the positive spoke, which is already included in~\eqref{eq:expand} after averaging over the bits.
The joint rate vanishes, since only one spoke can be active.
The multiplier term~\eqref{eq:Lag} is present only when both bits are $1$, where it equals $\lambda\,s(y)\,(g-r)$; here $r$ is the rate of the negative spoke, $\lambda$ its multiplier and $g$ the number~\eqref{eq:g} for the positive vertex as witness.
The correction with $s^\star$ does not occur, because the opposite pair is positive.

The program first forms controls of degrees $(1,4,4)$ in $(x,y,y')$, treating $g$ as an independent argument.
For each control, the maximum over the rate is a convex function of $g$, being a supremum of affine functions.
Given bounds $g_-\le g\le g_+$, it evaluates upper bounds at $g_-$ and $g_+$ by~\eqref{eq:quadratic}; the larger of the two is a valid bound.
If the bound at $g_+$ is the smaller one, one may instead use the chord through the two bounds and substitute an affine \emph{lower} bound for $g$; the slope of the chord may be made less negative while its value at $g_-$ is kept.

\paragraph{Bounds for $g$.}
Let $\mathsf d:=\max\{1-y,\rho_x\}$ be the denominator in~\eqref{eq:g}, and let
\begin{gather*}
   \mathsf w_-:=\max\{0,\ y'_--t_+\},\qquad\mathsf w_+:=\min\{y'_+-t_-,\ 1-y_-,\ 1-x_-\},\\
   \mathsf d_-:=\max\{1-y_+,\rho_{x_+}\},\qquad\mathsf d_+:=\max\{1-y_-,\rho_{x_-}\}.
\end{gather*}
Then $\mathsf w_-\le y'-t\le\mathsf w_+$ by~\eqref{eq:local-feas}, and $\mathsf d_-\le\mathsf d\le\mathsf d_+$.
If the signal is possible, let $K^+:=K_{x_-}$ and $K^-:=K_{x_+}$, for the current one-sided piece.
Since $f_K(p)$ is nondecreasing in $p$ and nonincreasing in $K$, when conditions~\ref{it:sign}--\ref{it:gate} certainly hold on the box we may take
\[
   g_-=f_{K^+}(\mathsf w_-/\mathsf d_+),\qquad g_+=f_{K^-}\bigl(\min\{1,\ \mathsf w_+/\mathsf d_-\}\bigr).
\]
If it is not certain that these conditions hold, the lower bound is $0$, and if they certainly fail both bounds are $0$.
When $s(y)$ vanishes identically on the interval, the value of $g$ is immaterial.
In the small box of~\eqref{eq:corner}, if $y+y'\ge1$ and $\mathsf d=1-y$ throughout the box, we also have $(y'-t)/\mathsf d\ge1-t_+/\mathsf d_-$; when conditions~\ref{it:sign}--\ref{it:gate} certainly hold, $g_-$ may then be replaced by the larger of $g_-$ and $f_{K^+}(1-t_+/\mathsf d_-)$.

The affine lower bound for $g$ is used only on boxes on which conditions~\ref{it:sign}--\ref{it:gate} certainly hold.
To obtain it, write $\mathsf a:=(y'-t)/\mathsf d$ for the argument of $f_{K_x}$ in~\eqref{eq:g}, and start from $\mathsf a\ge(y'-t)/\mathsf d_+$.
If $\rho_{x_-}\le1-y_+$, so that $\mathsf d=1-y$, one may add $\mathsf w_-(y-y_-)/\mathsf d_+^2$ to this lower bound.
Alternatively, with $\mathsf e:=\max\{0,\rho_{x_-}-(1-y_+)\}$, one may use
\[
    \mathsf a\ \ge\ 1-\frac{1-y+\mathsf e-y'+t}{\mathsf d_-},
\]
because $1-y+\mathsf e\ge\mathsf d\ge y'-t$.
In each case the coefficient of $t$ is nonpositive.
The lower bound for $\mathsf a$ is composed with a tangent of the increasing convex polynomial $f_{K^+}$ on $[0,1]$.

There is one optional refinement for $0.03<x\le0.22$ on a single piece, where $K_x=0.5+0.11/x$ and hence $K^+-K_x\ge0.11\,(x-x_-)/x_+^2$.
With $n=\lfloor K^+\rfloor$, the slope of $f_K(\mathsf a)$ with respect to $K\le K^+$ has absolute value at least $\mathsf a^n(1-\mathsf a)$, a function whose minimum over the range $[\mathsf w_-/\mathsf d_+,\min\{1,\mathsf w_+/\mathsf d_-\}]$ is attained at an endpoint.
This minimum times $0.11\,(x-x_-)/x_+^2$ may be added to the tangent bound.
Throughout, the program rounds $K^+$ up and $K^-$ down, which preserves all the inequalities.

\paragraph{Checking the resulting polynomial.}
Form the left side of~\eqref{eq:cyclic} with the upper bounds above, the probabilities of the bits and the terms with $\vpsi$.
For fixed values of $x,y,y'$ this upper polynomial is convex in $t$: its only quadratic terms come from the probability $t$ of the bits $(1,1)$ multiplying the chords in $g$, the slopes of the chords and the coefficients of $t$ in the affine lower bounds for $g$ are nonpositive, and the Bernstein basis is nonnegative.
It therefore suffices to check the five possible endpoints in~\eqref{eq:endpp}, each subject to the other bounds and to the two chosen orders.
In the small box where $\mathsf Q_0$ is replaced, it suffices to check $t=\zeta_-\mathsf T$ and $t=\zeta_+\mathsf T$ on the whole box, since the upper polynomial need only dominate the true expression at feasible points.
After the substitution the degrees are at most $(2,5,5)$ with constant bounds for $g$, and $(3,6,6)$ with the affine bounds.
The program forms the controls by~\eqref{eq:bern}; if a control is positive it tries each applicable affine restriction with the multiplier test of Section~\ref{app:bernstein}, and if this fails it subdivides.

\subsection{At least two negative pairs}\label{app:nn}

In this subsection the values of the three pairs are denoted by $x_0,x_1,x_2$.
The program (\file{nn.hpp}) orders the values of the negative pairs: $x_0\le x_1$ are the two smallest, and $x_2$ is the largest negative value in the class $\mathrm{NNN}$ and the positive value in the class $\mathrm{PNN}$.
As in Section~\ref{app:ppn}, the triple value is written as $t=\zeta\,\mathsf T$ with $0\le\zeta\le1$, where now $\mathsf T$ is either $x_0$ or $x_2$; if this choice changes during the subdivision, the program restarts with the whole interval of $\zeta$.
A box consists of intervals for $x_0$, $x_1$, $x_2$ and an interval $[\zeta_-,\zeta_+]$ for $\zeta$.

No term with $g$ occurs, since a nonzero product $s_{uv}\,g_w(v)$ requires two positive pairs; for the same reason there is no debit.
There may be a credit~\eqref{eq:credit}.
The program starts with controls of degrees $(1,1,n)$ in $(x_0,x_1,x_2)$, with $n=1$ for $\mathrm{NNN}$ and $n=4$ for $\mathrm{PNN}$.
For each control, the only case with two varying rates is that of the bits $(1,1)$ at a pivot with two active negative spokes.

\paragraph{Two rates.}
Consider such a pivot $u$, with spokes $uv,uw$ and opposite pair $vw$; as in Section~\ref{sec:rule} we write $y_{uv},y_{uw},y_{vw}$ for the values of the three pairs, which are $x_0,x_1,x_2$ in some order.
We write $\mathsf q$ for the joint rate $r_{vw}$.
The program takes a constant upper bound $\bar{\mathsf q}$ for $\mathsf q$ on the current box, from~\eqref{eq:cap} and~\eqref{eq:cutcap}: in~\eqref{eq:cap} it uses an upper bound for $y_{vw}-t$ on the box, which takes into account that $t\ge\zeta_-\mathsf T$ and that $y_{vw}-t\le\min\{1-y_{uv},1-y_{uw}\}$, and lower bounds for the two exponents and denominators; and $\bar{\mathsf q}=0$ if the upper bound for $y_{vw}-t$ is smaller than the sum of the two gate offsets.

The routine in \file{rates.hpp} works on a rectangle $[r_-,r_+]\times[r'_-,r'_+]$ of the two rates $r=r_v$ and $r'=r_w$, initially one of the $5\times5$ products of rate intervals.
The two axes $r=0$ and $r'=0$ are checked separately by~\eqref{eq:quadratic}, including the correction terms of~\eqref{eq:Lag}.
Off the axes, the expression to be bounded has the form
\begin{equation}\label{eq:rect}
   \mathsf A(r,r')+\mathsf q\,\mathsf D(r,r')-\lambda_0\,(\mathsf q-\tau_0)_+,\qquad\max\{0,\ r+r'-1\}\le\mathsf q\le\min\{r,\ r',\ \bar{\mathsf q}\},
\end{equation}
where $\mathsf A$ is a polynomial of degree at most two in each rate and $\mathsf D$ is bilinear, with controls computed from~\eqref{eq:J}--\eqref{eq:bit}; the coefficient of $\mathsf q$ is $\ip{\vg_{h_v}}{\vg_{h_w}}-c_{vw}\,\overline{P_{h_v}P_{h_w}}$.
The last term of~\eqref{eq:rect} bounds the credit from below: with $K$ as in~\eqref{eq:credit}, the program uses $\tau_0\ge a_0^K$ and a number $\lambda_0\ge0$ that is at most
\[
   \frac{\theta\,\beta(y_{vw})}{(1-a_0^K)\cdot\max\{0.001,\ \min\{\bar y_{uv},\bar y_{uw}\}\}\cdot\min\{r_+,r'_+\}},
\]
where $\bar y_{uv},\bar y_{uw}$ are the upper ends of the intervals of the values of the two spokes; this weakens the subtraction of the credit.
If no credit applies, $\lambda_0=0$.
All the bounds below also allow an additional constraint $\mathsf q\ge\mathsf q_*$ with $0\le\mathsf q_*\le\bar{\mathsf q}$, which is used in the last paragraph of this section.

An upper bound for~\eqref{eq:rect} is obtained from a short dual certificate.
Use the polynomials defined by the controls of $\mathsf A$ and $\mathsf D$, which is legitimate since $\mathsf q\ge0$.
Throughout the rectangle,
\[
   \mathsf q_{\min}:=\max\{\mathsf q_*,\ r_-+r'_--1\}\ \le\ \mathsf q\ \le\ \mathsf q_{\max}:=\min\{r_+,\ r'_+,\ \bar{\mathsf q}\},
\]
and the rectangle is discarded if $\mathsf q_{\min}>\mathsf q_{\max}$.
Write $\mathsf D=\sum_{i,j\in\{0,1\}}\mathsf b_{ij}\,\mathsf D_{ij}$, where $\mathsf b_{ij}$ are the four bilinear Bernstein polynomials of the rectangle.
For each of the four controls $\mathsf D_{ij}$ independently, choose numbers $\gamma_1,\gamma_2,\gamma_3\ge0$ and $0\le\gamma_4\le\lambda_0$, and put $\mathsf z:=\mathsf D_{ij}-\gamma_1-\gamma_2+\gamma_3-\gamma_4$. Then
\begin{equation}\label{eq:planerate}
   \mathsf D_{ij}\,\mathsf q-\lambda_0\,(\mathsf q-\tau_0)_+\ \le\ \mathsf P_{ij}(r,r'):=\gamma_1r+\gamma_2r'+\gamma_3\,(1-r-r')+\gamma_4\tau_0+\max\{\mathsf q_{\min}\,\mathsf z,\ \mathsf q_{\max}\,\mathsf z\}.
\end{equation}
Indeed, add the nonnegative quantities $\gamma_1(r-\mathsf q)$, $\gamma_2(r'-\mathsf q)$ and $\gamma_3(1+\mathsf q-r-r')$, bound $-\lambda_0(\mathsf q-\tau_0)_+$ by $\gamma_4(\tau_0-\mathsf q)$, and maximize the resulting affine function of $\mathsf q$ over $[\mathsf q_{\min},\mathsf q_{\max}]$.
Since $\sum\mathsf b_{ij}=1$, this gives the upper bound $\mathsf A+\sum_{i,j}\mathsf b_{ij}\mathsf P_{ij}$, a polynomial of degree at most two in each rate, whose largest control is computed by~\eqref{eq:bern}.
The routine \texttt{suggest} chooses the multipliers from slopes near the center of the rectangle; only their signs and ranges matter, and these are verified explicitly.
When $\bar{\mathsf q}=0$, the largest control of $\mathsf A$ suffices.
The program may bisect either rate interval and bound both halves in the same way.
Numerical probes and tolerances are used only to decide whether to refine; when the routine stops, it returns a valid upper bound, and no tolerance enters the final test of signs.

\paragraph{Combining the bits.}
Let $x_j,x_k$ denote the two values other than $\mathsf T$.
The bounds for the quantities $\Bit$ obtained above do not depend on $t$, so the expression obtained from~\eqref{eq:Tri} is affine in $t$.
The program tests the upper endpoint $t=\zeta_+\mathsf T$ and one of the lower bounds $t=\zeta_-\mathsf T$ and $t=x_j+x_k-1$; either lower bound together with the upper bound encloses every feasible point, even if they extend beyond the feasible range.
After the substitution the controls have degrees $(2,2,n+1)$, by~\eqref{eq:bern}.
The restriction $1+\zeta_+\mathsf T-x_j-x_k\ge0$ is always available for the multiplier test.
When the intervals of the first two, or of all three, negative values coincide, the program may first restrict their tensor product to the simplex of sorted coordinates.
The vertices of the rescaled simplex have coordinates that are zeros followed by ones; substituting barycentric coordinates in the Bernstein basis and collecting equal monomials gives the conversion of the controls in the routine \texttt{Order}.
Equivalently, for a coordinate of degree $j$ one chooses a vertex of the simplex for each of its $j$ factors, the number of ones among the choices being the index in the original tensor basis; the new control for given multiplicities of the vertices is the average of the old controls over all choices with these multiplicities.

\paragraph{A sharper bound on the joint rate.}
Some boxes require the dependence of~\eqref{eq:cap} on $y_{vw}-t$.
When $\mathsf T=x_0$, the program can also construct an affine upper bound
\begin{equation}\label{eq:H}
    \mathsf q\ \le\ \mathsf h:=\mathsf h_0+\mathsf h_1\,(y_{vw}-t)+\mathsf h_2\,y_{uv}+\mathsf h_3\,y_{uw},\qquad\mathsf h_1,\mathsf h_2,\mathsf h_3\ge0,
\end{equation}
where $uv,uw$ are the two active spokes, with $y_{uv}\le y_{uw}$.
Put $\mathsf w=y_{vw}-t$.
The smaller of the two exponents in~\eqref{eq:cap} is $K_{y_{uw}}$, because $K_x$ is nonincreasing in $x$.
For it the program uses a constant lower bound or, when the interval of $y_{uw}$ is contained in $(0.03,0.22]$, where $K_{y_{uw}}=0.5+0.11/y_{uw}$, the tangent to this convex function at the midpoint of the interval, provided that the tangent is at least $1$ on the interval.
For the denominator it uses a positive affine minorant of one of $\rho_{y_{uv}},\rho_{y_{uw}}$, or a constant.
Call the two minorants $\mathsf K$ and $\mathsf R$, and treat $\mathsf w$ and the arguments of $\mathsf K$ and $\mathsf R$ as three independent variables.
The function
\[
   \Bigl(\frac{\mathsf w}{\mathsf R}\Bigr)^{\lfloor\mathsf K\rfloor}\Bigl(1+(\mathsf K-\lfloor\mathsf K\rfloor)\Bigl(\frac{\mathsf w}{\mathsf R}-1\Bigr)\Bigr)
\]
is an upper bound for the right side of~\eqref{eq:cap}: for $\mathsf w/\mathsf R\le1$ by monotonicity, and for $\mathsf w/\mathsf R\ge1$ because it is then at least $1$.
It is convex in each of the three variables separately: for fixed $\mathsf K$ it is a convex combination of two consecutive powers of $\mathsf w/\mathsf R$, and for fixed $\mathsf w/\mathsf R$ the sequence of the powers is convex in the integer exponent and is interpolated linearly.
Consequently an affine function that dominates it at the eight corners of a box dominates it on the whole box.
It suffices to consider $\mathsf w$ up to the maximum of $\mathsf R$ on the box, since at that value the majorant is at least $1$ and its slopes are nonnegative.
The program chooses the slopes by finite differences, adjusts the constant term so that the eight comparisons hold, and computes a lower bound $\mathsf q_*\ge0$ for $\mathsf h$ over the feasible region; this is possible because $\mathsf h\ge0$ there.
Note that $\mathsf q_*$ need not be a lower bound for the joint rate itself.

For each control in the values, choose a number $\gamma\ge0$, and let $\mathsf S$ stand for the quantity $\bit$ to be bounded.
For $\mathsf q\ge\mathsf q_*$, use~\eqref{eq:rect} with $\mathsf D$ replaced by $\mathsf D-\gamma$ to bound $\mathsf S-\gamma\mathsf q$ by a number $\mathsf M_1$; for $\mathsf q\le\mathsf q_*$, bound $\mathsf S$ by a number $\mathsf M_0$ using $\mathsf q_*$ as the cap. Then
\begin{equation}\label{eq:support}
    \mathsf S\ \le\ \max\{\mathsf M_1,\ \mathsf M_0-\gamma\mathsf q_*\}+\gamma\,\mathsf h
\end{equation}
in both ranges, since $\mathsf h\ge\mathsf q$ and $\mathsf h\ge\mathsf q_*$.
The number $\gamma$ is chosen as a difference quotient of two upper bounds; only its nonnegativity matters.
This refinement occurs only in a term that is multiplied by the probability $t$ of the bits $(1,1)$.
After the substitution $t=\zeta x_0$ the resulting polynomial has degrees at most $(3,2,n+1,2)$ in $(x_0,x_1,x_2,\zeta)$; the program tests all three quadratic controls in $\zeta$, with the same order and affine restrictions as before, and subdivides if the test fails.

\subsection{Arithmetic and execution}\label{app:execution}

The computations for three positive pairs and for the face with a negative pair of value zero use rational polynomials and integer homogeneous forms (\file{positive.py}, \file{simplex.py}).
After clearing denominators, a form is expanded by multiplying successively by the linear forms that describe the simplex; monomials are indexed by the decimal digits of their exponents, which are at most nine.
The program for the other classes represents intervals of numbers by pairs of integers divided by $5\cdot2^{47}$, rounding each endpoint outwards; the endpoints of the intervals of the values use the separate scale $228000000\cdot2^{25}$, and the five rate intervals have the exact width $\frac15$.
Products and sums are held in signed $128$-bit integers before the directed division; the code checks the ranges, and it is compiled so that a signed overflow aborts the execution.
No floating-point comparison and no numerical optimizer is used to establish a sign.

Download the \href{https://www.dropbox.com/scl/fi/qkffxptpfar3pe8fh1y8z/correlation_clustering_verifier.zip?rlkey=5p4zvgri78n82uwfbj1k05y4d&dl=1}{verifier and numerical data} (ZIP).
Extract the archive and run the following command in \file{certificate/}.
\begin{center}
  \verb|python3 -B verify.py --ubsan|
\end{center}
Use Python~3.10 or later and a C++20 compiler supporting signed $128$-bit integers and the undefined-behavior sanitizer.
The driver checks the data digest, compiles the C++ program in a temporary directory and tests all initial regions. The expected counts are given below.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
class & initial regions & tests, including refinements\\
\midrule
$\mathrm{PPP}$, and the face $x=t=0$ & $9{,}631+379$ & $112{,}956$\\
the bound~\eqref{eq:corner} & $2$ & $2$\\
$\mathrm{PPN}$ & $51{,}328$ & $164{,}450$\\
$\mathrm{PNN}$ & $45{,}832$ & $49{,}630$\\
$\mathrm{NNN}$ & $16{,}806$ & $95{,}392$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows count simplex tests. The others count each box of values and of $\zeta$ that is not discarded, together with its bounds over the rates.
If a sign test fails, the program must prove the claim by a stronger bound or on every box of a subdivision. Reaching the subdivision limit without a proof fails the run.
All cases pass. This proves Lemma~\ref{lem:certificate} and completes the proof of Theorem~\ref{thm:first}.

\end{document}